\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{microtype,booktabs,array,enumitem,xcolor,fancyhdr,titlesec}
\usepackage[hmargin=25mm,top=26mm,bottom=26mm,headheight=15pt,headsep=13pt,footskip=19pt]{geometry}
\definecolor{ink}{HTML}{184C60}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,pdfencoding=auto]{hyperref}
\usepackage{bookmark}

\title{Nonlinearizable torus actions of complexity two and three}
\author{Aleksei Rutkovskii}
\date{}

\hypersetup{
  pdftitle={Nonlinearizable torus actions of complexity two and three},
  pdfauthor={Aleksei Rutkovskii},
  pdflang={en-US},
  pdfdisplaydoctitle,
  pdfsubject={Nonlinearizable algebraic torus actions on complex affine space and stable coordinates},
  pdfkeywords={torus actions, linearization problem, affine space, stable coordinates, Zariski cancellation}
}

\newcommand{\ShortTitle}{Torus actions of complexity two and three}
\titleformat{\section}{\large\bfseries}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.55em}{}
\titleformat{\subsubsection}{\normalsize\itshape}{\thesubsubsection.}{.55em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .6ex minus .4ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2.1ex plus .4ex minus .2ex}{.8ex}
\titlespacing*{\subsubsection}{0pt}{1.5ex plus .3ex minus .2ex}{.5ex}

\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \noindent\begin{minipage}{\linewidth}%
  \centering
  {\LARGE\bfseries\upshape Nonlinearizable torus actions\\of complexity two and three\par}
  \vspace{9pt}
  {\large\@author\par}
  \vspace{3pt}
  {\normalsize Faculty of Computer Science, HSE University, Moscow, Russia\par}
  \vspace{5pt}
  {\small\href{https://github.com/rualss/nonlinearizable-torus-actions/issues}{Contact on GitHub}%
  \enspace\textperiodcentered\enspace
  \href{https://github.com/rualss/nonlinearizable-torus-actions/tree/806fc34333aaaf40219375e74cc44c003ad94978}{Project and Lean~4 sources}\par}
  \end{minipage}\par\medskip}
\makeatother

\renewenvironment{abstract}{%
  \begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\rightmargin}{1.8em}%
    \setlength{\listparindent}{1.2em}\setlength{\parsep}{0pt}}\item[]\small
  \noindent\textbf{Abstract.}\enspace}{\end{list}}

\setlist{itemsep=.25em,topsep=.45em,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\numberwithin{equation}{section}

\newcommand{\A}{\mathbb{A}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\G}{\mathbb{G}_m}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\MatOp}{Mat}

\newcommand{\Mat}[4]{\begin{pmatrix}#1 & #2 \\ #3 & #4\end{pmatrix}}
\newcommand{\smallmat}[4]{\left(\begin{smallmatrix}#1 & #2 \\ #3 & #4\end{smallmatrix}\right)}
\newcommand{\smallcol}[2]{\left(\begin{smallmatrix}#1 \\ #2\end{smallmatrix}\right)}
\newcommand{\col}[2]{\begin{pmatrix}#1 \\ #2\end{pmatrix}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\WW}{\mathcal{W}}
\newcommand{\EE}{\mathrm{E}}
\newcommand{\aaone}{\mathbf{a}}
\newcommand{\bbone}{\mathbf{b}}
\newcommand{\ccpair}{\mathbf{c}}
\newcommand{\zzpair}{\mathbf{Z}}
\newcommand{\ppair}{\mathbf{P}}
\newcommand{\source}[3]{\href{https://github.com/rualss/nonlinearizable-torus-actions/blob/d93cbcde7266ea4421261533e1e294cb7cafc758/#1\#L#2}{#3}}

\begin{document}
\maketitle

\begin{abstract}
We construct infinitely many pairwise nonconjugate effective algebraic torus actions on complex affine space $\A^n_{\CC}$ of complexity three for every $n \ge 4$ and of complexity two for every $n \ge 5$. Each torus acts freely on a nonempty principal open set, has a single reduced fixed point, and admits no polynomial linearization. In complexity three we construct polynomial coordinates on a family of double covers of $\A^4$ by explicit shears and rule out linearization via locally nilpotent derivations; a companion triple cover yields a fourfold $X \not\simeq \A^4$ with $X \times \A^1 \simeq \A^5$ arising as the fixed scheme of a subtorus. In complexity two we stabilize a family of Koras--Russell threefolds using a two-variable stabilization established in a companion paper. A separate fourfold construction over $\ZZ$, based on comparing unimodular rows in $\SL_2$, supplies a second infinite complexity-two family on $\A^n_{\CC}$ ($n \ge 8$), isomorphic hypersurfaces in $\A^8$ whose complements remain nonisomorphic after arbitrary stabilization, and a polynomial retract of $\A^4$ that is not $\A^3$. An appendix investigates whether the fourfold stabilization can be reduced from four to three added variables via three-argument matrix corrections, proving sharp obstructions for fixed triples alongside a positive factorization theorem for varying triples.
\end{abstract}

{\noindent\small\textbf{MSC 2020:} 14R20, 14L30, 14R10.\enspace
\textbf{Keywords:} torus actions, linearization problem, affine space, stable coordinates, Zariski cancellation.\par}
\medskip

\section{Introduction, main results, and the fixed-point obstruction}\label{sec:intro}

The linearization problem asks whether every regular action of a reductive algebraic group on complex affine space $\A^n_{\CC}$ is conjugate in the polynomial automorphism group $\operatorname{Aut}(\A^n_{\CC})$ to a linear representation. For an effective regular action of an algebraic torus $T = \G^r$ on $\A^n_{\CC}$, the \emph{complexity} of the action is the codimension $c = n - r$ of a general orbit. When $c = 0$ (toric actions) or $c = 1$, every effective torus action on $\A^n_{\CC}$ is linearizable. In complexity two, Kaliman, Koras, Makar-Limanov, and Russell~\cite{KKMLR} proved the landmark theorem that every $\G$-action on $\A^3_{\CC}$ is linearizable; for the structure and linearization problem of complexity-two torus actions in higher dimensions, see Liendo and Petitjean~\cite{LP}.

To see how a torus action can look deceptively linear yet fail to be linearizable, consider the Russell cubic threefold
\[
  X_3 : x + x^2 y + z^2 + t^3 = 0 \quad \text{in } \A^4_{\CC}.
\]
The $\G$-action with integer weights $(6, -6, 3, 2)$ on $(x, y, z, t)$ preserves the equation and has just one fixed point, the origin. Yet look at the cyclic subgroup $\mu_6 \subset \G$ of sixth roots of unity: it fixes $x$ and $y$, scales $z$ and $t$ nontrivially, and therefore fixes the locus $z = t = 0$, $x(1 + xy) = 0$. That fixed locus is the disjoint union of two curves, a line and a hyperbola. In linear coordinates on an affine space, the fixed locus of every subgroup is a linear subspace, hence connected and irreducible. Thus a small finite subgroup detects nonlinearity immediately. The genuine mathematical difficulty is putting such an action onto an affine space.

Our main theorem realizes infinitely many such nonlinearizable actions in both complexity two and complexity three.

\begin{theorem}\label{thm:actions}
For $c = 3$ and every integer $n \ge 4$, or for $c = 2$ and every integer $n \ge 5$, there exist infinitely many regular effective actions of $\G^{n-c}$ on $\A^n_{\CC}$ whose images in $\operatorname{Aut}(\A^n_{\CC})$ are pairwise nonconjugate. Each action is free on a nonempty principal open subset, has a single reduced fixed point, has general orbits of codimension $c$, and admits no polynomial linearization.
\end{theorem}

The proof splits into two geometric constructions, each paired with an algebraic obstruction:
\begin{itemize}
\item For \textbf{complexity two ($n \ge 5$)}, we place the Koras--Russell threefolds $X_{q,d} : x + x^d y + z^2 + t^q = 0$ ($q \ge 3$ odd, $d \ge 2$) onto $\A^5_{\CC}$ by adjoining two free variables, invoking the two-variable stabilization proved in the companion paper~\cite[Theorem~1.1 and Corollary~1.2]{Russell}, and then taking products with $\A^{n-5}_{\CC}$.
\item For \textbf{complexity three ($n \ge 4$)}, we construct an explicit family of double covers $Y_e : t^2 = F_e(x, y, z, u)$ ($e = 3, 6, 9, \ldots$) of $\A^4_{\CC}$. In Section~\ref{sec:shears} we construct polynomial coordinates showing $Y_e \simeq \A^4_{\CC}$ by a sequence of elementary shears (worked out completely in eighteen explicit shears for $e = 3$). In Section~\ref{sec:derivations} we prove via locally nilpotent derivations that $F_e$ is not a polynomial coordinate, which prevents the covering involution from being linearizable.
\end{itemize}

The same locally nilpotent derivation technique applies to a triple cover $X : t^3 = y + M^2$ in Section~\ref{subsec:triple}, yielding a complexity-three torus action on $\A^n_{\CC}$ ($n \ge 5$) in which a subtorus of rank $n - 4$ has fixed scheme $X$ satisfying $X \times \A^1 \simeq \A^5$ and $X \not\simeq \A^4$ (Theorem~\ref{thm:triple}; compare~\cite[Theorem~1.1]{OpenAI}).

In Section~\ref{sec:fourfold}, we present a second, independent complexity-two family built over $\ZZ$ from the fourfold $x + w t^q + y z^p + w y x^d = 0$ with coprime $p, q \ge 2$ and $d \ge 2$. Here we stabilize by four variables using the extension criterion~\cite[Lemma~2.3 and Corollary~2.5]{Russell} together with a comparison of unimodular rows in $\SL_2$ that avoids extracting roots (Theorem~\ref{thm:fourfold}). This fourfold also yields two further geometric consequences: isomorphic hypersurfaces in $\A^8_{\CC}$ whose complements remain nonisomorphic after arbitrary further stabilization (Theorem~\ref{thm:nodominance}), and a family of non-$\A^3$ hypersurfaces that are polynomial retracts of $\A^4$ whenever $pq$ is invertible (Corollary~\ref{cor:retract}).

Throughout Sections~\ref{sec:derivations} and~\ref{sec:fourfold} and the appendix, our method for controlling poles along an exceptional fibre draws inspiration from Mou Lin~\cite[\S\S3--4]{Lin}. Finally, Appendix~\ref{app:intro} investigates whether the four-variable stabilization of Section~\ref{sec:fourfold} can be sharpened to three variables by evaluating $\SL_2$-matrices on just three arguments $(H, z, t)$, establishing two sharp obstruction theorems (Theorems~\ref{thm:app-right} and~\ref{thm:app-both}) alongside a positive factorization result when the argument triple is allowed to vary (Theorem~\ref{thm:app-conjugates}).

\subsection{A common test for freeness, fixed points, and conjugacy}\label{subsec:test}

All of our torus actions arise from a common pattern: we start with an affine variety $X \subset \A^m_{\CC}$ defined by a weighted homogeneous equation for a diagonal action of $\G^r$, add $s \ge 0$ free coordinates on which an extra torus $\G^s$ acts independently by scaling, and then transport the resulting $\G^{r+s}$-action to $\A^n_{\CC}$ via a polynomial isomorphism $j : X \times \A^s_{\CC} \simeq \A^n_{\CC}$. The next lemma collects the standard checks we will apply to every family.

\begin{lemma}\label{lem:test}
Let $T = \G^r$ act diagonally on $\A^m_{\CC}$ with nonzero integer character weights $\chi_1, \ldots, \chi_m \in X^*(T) \simeq \ZZ^r$, preserving an affine subvariety $X \subseteq \A^m_{\CC}$ defined by weighted homogeneous equations. Extend the action to $T \times \G^s$ on $X \times \A^s_{\CC}$ by letting $\G^s$ act by independent unit weights on the $s$ added coordinates.
\begin{enumerate}
\item Suppose $X$ contains a point $p_0$ at which a subset of coordinates whose weights generate $X^*(T)$ is nonzero, and let $U \subseteq X \times \A^s_{\CC}$ be the principal open locus where those coordinates and all $s$ added coordinates are invertible. Then $T \times \G^s$ acts freely on $U$ (over every commutative test $\CC$-algebra), every orbit in $U$ is closed in $U$ of dimension $r + s$, and the action is effective with general orbits of codimension $\dim X - r$.
\item The scheme-theoretic fixed locus $(X \times \A^s_{\CC})^{T \times \G^s}$ is the single reduced point at the origin.
\item Let $j : X \times \A^s_{\CC} \simeq \A^n_{\CC}$ be an isomorphism, transporting the action to $\A^n_{\CC}$ via $g \mapsto j \circ g \circ j^{-1}$. If two such transported torus images in $\operatorname{Aut}(\A^n_{\CC})$ are conjugate, then the conjugating automorphism preserves the unique fixed point, induces an isomorphism between the two tori (preserving the multiset of finite stabilizer orders on the tangent space at the fixed point), and identifies the two character lattices together with their multisets of tangent weights.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), because the weights of the chosen coordinates on $X$ together with the $s$ added coordinates generate the character lattice $X^*(T \times \G^s)$, every coordinate function of the torus $T \times \G^s$ is a Laurent monomial in those chosen coordinates. On $U$, taking ratios of the translated coordinates to the original coordinates produces a regular morphism $\rho : (T \times \G^s) \times U \to T \times \G^s$ satisfying $\rho(g \cdot x, x) = g$ over every commutative $\CC$-algebra. Thus the action is free on $U$. For a fixed point $x \in U$, its orbit map $\alpha_x : T \times \G^s \to U$ has the regular left inverse $y \mapsto \rho(y, x)$, so its image is the equalizer in $U$ of the identity map and $\alpha_x \circ \rho(-, x)$, hence closed in $U$ and isomorphic to $T \times \G^s$. In particular, the action is effective and general orbits have dimension $r + s$, hence codimension $(\dim X + s) - (r + s) = \dim X - r$.

For~(2), since every coordinate weight on $X \times \A^s_{\CC}$ is nonzero, for each coordinate we may choose a torus element on which its character differs from $1$. Consequently, the fixed ideal of $T \times \G^s$ contains every coordinate, so it is the maximal ideal of the origin.

For~(3), conjugation by $\varphi \in \operatorname{Aut}(\A^n_{\CC})$ identifies the two torus images as algebraic subgroups of $\operatorname{Aut}(\A^n_{\CC})$, and hence identifies the parameter groups via effectiveness. Because the origin is the unique fixed point of each action, $\varphi$ maps one fixed point to the other. Its derivative $d\varphi$ at the fixed point is a linear isomorphism intertwining the two tangent representations (up to the induced automorphism of the torus). It therefore carries common eigenspaces to common eigenspaces, matching the multisets of tangent characters and, in particular, the multiset of orders of finite tangent stabilizers. When the tangent characters generate the character lattice, matching them identifies the integral character lattices in both directions.
\end{proof}

\subsection{The threefold family in complexity two}\label{subsec:threefolds}

For every odd integer $q \ge 3$ and every integer $d \ge 2$, define the Koras--Russell threefold
\[
  X_{q,d} : x + x^d y + z^2 + t^q = 0 \quad \text{in } \A^4_{\CC}.
\]
Equip $(x, y, z, t)$ with the $\G$-weights
\[
  \wt(x, y, z, t) = (2q,\; -N,\; q,\; 2), \qquad \text{where } N = 2q(d - 1).
\]
Every monomial in the defining equation has weight $2q$, so $\G$ preserves $X_{q,d}$. Adjoin $s = n - 3 \ge 2$ free variables to form $X_{q,d} \times \A^s_{\CC}$ with the extended action of $\G^{1+s} = \G^{n-2}$ (of complexity $2$).

Let us verify every hypothesis of Lemma~\ref{lem:test} and the obstruction to linearization:
\begin{itemize}
\item \textbf{Freeness and unique fixed point.} Because $q$ is odd, $\gcd(q, 2) = 1$, so the weights of $z$ and $t$ generate $\ZZ$. The point $(x, y, z, t) = (1, -3, 1, 1)$ lies on $X_{q,d}$ and has $z = t = 1 \ne 0$. (In every model we set all added free coordinates equal to $1$ at the test point.) All weights are nonzero, so Lemma~\ref{lem:test} yields freeness on a nonempty principal open set and a unique reduced fixed point at the origin.
\item \textbf{Nonlinearity.} Restrict the first $\G$-factor to the cyclic subgroup $\mu_{2q}$ of $2q$-th roots of unity (acting trivially on the $s$ added variables). Because $2q$ divides both $2q$ and $-N = -2q(d - 1)$, while $q$ and $2$ are nonzero modulo $2q$ (since $q \ge 3$), the $\mu_{2q}$-fixed locus is cut out by $z = t = 0$ inside $X_{q,d} \times \A^s_{\CC}$, leaving
\[
  x(1 + x^{d-1} y) = 0 \quad \text{in } \A^2_{x,y} \times \A^s_{\CC}.
\]
The ideals $(x)$ and $(1 + x^{d-1} y)$ are comaximal, so this fixed locus is the disjoint union of two nonempty smooth components, isomorphic to $\A^1 \times \A^s$ and $\G \times \A^s$. Since a linear subgroup action on $\A^n_{\CC}$ fixes an irreducible linear subspace, no polynomial linearization exists.
\item \textbf{Distinguishing parameters up to conjugacy.} On the tangent space at the origin of $X_{q,d} \times \A^s_{\CC}$, the linear term of the defining equation eliminates $x$, leaving the three weights $(-N, q, 2)$ on the first $\G$-factor and independent unit weights on the remaining $s$ factors. Consider a point in this tangent space whose stabilizer in $\G^{1+s}$ is finite. Every one of the $s$ added coordinates must be nonzero (otherwise the corresponding $\G$-factor acts freely on that coordinate and contributes a positive-dimensional stabilizer), so the stabilizer embeds into the first $\G$-factor, where its order equals the greatest common divisor of the active weights among $\{N, q, 2\}$. Because $N = 2q(d - 1)$ is divisible by both $2$ and $q$, while $\gcd(q, 2) = 1$, the possible finite stabilizer orders are precisely
\[
  1, \quad 2, \quad q, \quad N.
\]
Notice that $N = 2q(d - 1) \ge 2q > q > 2 > 1$. Therefore the two largest finite tangent stabilizer orders are $N$ and $q$, which uniquely recover $q$ and $d = 1 + N/(2q)$. (For identical parameters $(q, d)$, different polynomial charts yield conjugate torus images.)
\end{itemize}

It is worth noting why the full set of stabilizer orders is finer than cruder invariants such as the sum of absolute maximal minors of the tangent weight matrix. For example, $(q, d) = (3, 3)$ gives $(N, q, 2) = (12, 3, 2)$ and $(q, d) = (5, 2)$ gives $(N, q, 2) = (10, 5, 2)$; both pairs share the same minor sum $N + q + 2 = 17$, yet their stabilizer orders $\{1, 2, 3, 12\}$ and $\{1, 2, 5, 10\}$ separate them immediately.

By~\cite[Corollary~1.2]{Russell}, we have $X_{q,d} \times \A^2_{\CC} \simeq \A^5_{\CC}$, and hence $X_{q,d} \times \A^{n-3}_{\CC} \simeq \A^n_{\CC}$ for every $n \ge 5$. This proves the complexity-two half of Theorem~\ref{thm:actions}.

\subsection{The double-cover family in complexity three}\label{subsec:double-covers}

Put $B = \CC[x, y, z, u]$. For every positive multiple of three, $e \in \{3, 6, 9, \ldots\}$, define three polynomials in $B$ and a double cover $Y_e$ of $\A^4_{\CC}$ by
\begin{equation}\label{eq:double-family}
  p = yu + z^2, \qquad
  v = x^e z + y^2 p, \qquad
  F_e = y + x v, \qquad
  Y_e : t^2 = F_e.
\end{equation}
Assign the $\G$-weights
\[
  \wt(x, y, z, u, t) = \bigl(6,\; 4e + 2,\; -2(e + 2),\; -2(4e + 5),\; 2e + 1\bigr).
\]
Let us check homogeneity: $\wt(z^2) = -4e - 8 = \wt(yu)$, so $\wt(p) = -4e - 8$; then $\wt(x^e z) = 6e - 2e - 4 = 4e - 4$ and $\wt(y^2 p) = 2(4e + 2) - 4e - 8 = 4e - 4$, so $\wt(v) = 4e - 4$; thus $\wt(xv) = 4e + 2 = \wt(y) = \wt(t^2)$. Every monomial in $t^2 - F_e$ has weight $4e + 2$.

Adjoin $s = n - 4 \ge 0$ free variables to form $Y_e \times \A^s_{\CC}$ with the action of $\G^{1+s} = \G^{n-3}$ (complexity $3$):
\begin{itemize}
\item \textbf{Freeness and unique fixed point.} Because $3 \mid e$, we have $2e + 1 \equiv 1 \pmod 6$, so $\gcd(6, 2e + 1) = 1$, and the weights of $x$ and $t$ generate $\ZZ$. The point $(x, y, z, u, t) = (1, 1, 0, 0, 1)$ lies on $Y_e$ (since $p = 0$, $v = 0$, $F_e = 1 = t^2$) and has $x = t = 1 \ne 0$. All weights are nonzero, so Lemma~\ref{lem:test} gives freeness on a nonempty principal open set and a unique reduced fixed point at the origin.
\item \textbf{Distinguishing parameters up to conjugacy.} On the tangent space at the origin of $Y_e \times \A^s_{\CC}$, the linear term $y$ in $t^2 - y - xv$ eliminates $y$, leaving the weights $(6, -2(e + 2), -2(4e + 5), 2e + 1)$ on the first $\G$-factor. Just as in Section~\ref{subsec:threefolds}, every finite stabilizer order is the greatest common divisor of a nonempty subset of these weights, hence is bounded above by the largest absolute weight $8e + 10$. That maximum is attained on the $u$-axis (with all $s$ added coordinates equal to $1$). Therefore distinct values of $e$ produce pairwise nonconjugate torus images.
\item \textbf{Obstruction via the covering involution.} Suppose the action of $\G^{1+s}$ on $Y_e \times \A^s_{\CC} \simeq \A^n_{\CC}$ were linearizable. The extra torus $\G^s$ fixes precisely the subvariety $Y_e = Y_e \times \{0\}$ (including the case $s = 0$, where the extra torus is trivial). In linear coordinates, the fixed locus $Y_e$ would be a linear subspace $\A^4_{\CC}$, and the element $-1$ in the first $\G$-factor---which fixes $x, y, z, u$ (all of even weight) and negates $t$ (of odd weight $2e + 1$)---would restrict to a linear involution on $Y_e \simeq \A^4_{\CC}$.
\end{itemize}

The next lemma translates linearizability of this covering involution directly into a purely polynomial question about $F_e$.

\begin{lemma}\label{lem:reflection}
Let $F \in B = \CC[x, y, z, u]$ be a nonunit such that the double cover $Y : t^2 = F$ is isomorphic to $\A^4_{\CC}$. Then the covering involution $(x, y, z, u, t) \mapsto (x, y, z, u, -t)$ is linearizable on $Y \simeq \A^4_{\CC}$ if and only if $F$ is a polynomial coordinate of $B$.
\end{lemma}

\begin{proof}
If $F$ is a coordinate of $B$, write $B = \CC[F, a_1, a_2, a_3]$; then the coordinate ring of $Y$ is $\CC[t, a_1, a_2, a_3]$ with $t \mapsto -t$ and $a_i \mapsto a_i$, which is linear.

Conversely, suppose the covering involution is linearizable on $Y \simeq \A^4_{\CC}$. Diagonalizing the linear involution yields polynomial generators $g_1, g_2, g_3, g_4$ of $\CC[Y] = B \oplus B t$ that are eigenvectors with eigenvalues $\pm 1$. Every odd element of $B \oplus B t$ belongs to $B t$ and is therefore divisible by the nonunit $t$. Since the involution is nontrivial, at least one generator $g_i$ is odd; write $g_i = h_i t$ with $h_i \in B$. Because $g_i$ is irreducible in $\CC[Y]$ and $t$ is a nonunit, $h_i$ must be a unit of $\CC[Y]$, hence a nonzero scalar. Two distinct generators cannot both be scalar multiples of $t$ because they are algebraically independent, so exactly one generator (say $g_4$) is odd, and $g_4 = \lambda t$ with $\lambda \in \CC^\times$. The remaining three generators $g_1, g_2, g_3$ are even and hence lie in $B$. Expanding every polynomial in $g_1, g_2, g_3, \lambda t$ into even and odd powers of $t$ shows that the invariant subalgebra $B$ is freely generated by $g_1, g_2, g_3$, and $(\lambda t)^2 = \lambda^2 F$. Thus $F$ is a coordinate of $B$.
\end{proof}

Lemma~\ref{lem:reflection} reduces the complexity-three half of Theorem~\ref{thm:actions} to two crisp tasks: constructing polynomial coordinates on $Y_e$ (Section~\ref{sec:shears}), and proving that $F_e$ is not a coordinate of $B$ for $e \ge 3$ (Section~\ref{sec:derivations}).

\section{Polynomial coordinates on the double covers via shears}\label{sec:shears}

Fix an integer $e \ge 0$, and put $k = e + 1$ and $r = xy$. In terms of $r$ and $p = yu + z^2$, the defining equation of the double cover $Y_e$ in~\eqref{eq:double-family} reads
\[
  t^2 = y(1 + rp) + x^k z.
\]
Were we working over formal power series in $r$, we could immediately eliminate $1 + rp$ by setting $T = t(1 + rp)^{-1/2}$, obtaining $T^2 = y + x^k z (1 + rp)^{-1}$. Over polynomials, we cannot divide by $\sqrt{1 + rp}$; instead, we approximate $t(1 + rp)^{-1/2}$ through order $r^k$ using a \emph{polynomial} automorphism of the $(t, p)$-plane over $\CC[r]$. Why order $r^k$ rather than $r^{k-1}$? As we will see in Proposition~\ref{prop:chart}, that one extra order makes the quotient $Z = (T^2 - y)/x^k$ congruent to $z$ modulo $r = xy$, which is exactly what lets us divide by $y$ to define the fourth polynomial coordinate $U$.

\begin{lemma}\label{lem:shear}
Let $f(r, a, b) \in \CC[r, a, b]$ be a polynomial congruent to $a$ modulo $r$. For every integer $m \ge 1$, there exists a $\CC[r]$-algebra automorphism $(a, b) \mapsto (A_m, B_m)$ of $\CC[r, a, b]$, congruent to the identity modulo $r$, whose first component satisfies $A_m \equiv f(r, a, b) \pmod{r^{m+1}}$.
\end{lemma}

\begin{proof}
We build the automorphism step by step for $j = 1, 2, \ldots, m$, starting from the identity $(A_0, B_0) = (a, b)$. Suppose we already have an automorphism $(A_{j-1}, B_{j-1})$ congruent to $(a, b)$ modulo $r$ whose first component matches $f$ modulo $r^j$.

Consider the elementary shear over $\CC[r]$ defined for scalars $\alpha, c \in \CC$ and an integer $h \ge 0$ by
\[
  (a, b) \longmapsto (a, b) + \alpha r^j (b + ca)^h (1, -c).
\]
This map is a polynomial automorphism because it fixes the linear combination $b + ca$, so replacing $\alpha$ by $-\alpha$ gives its inverse. Because the shift is divisible by $r^j$, composing finitely many such shears does not change the first component modulo $r^j$, while at order $r^j$ their contributions simply add and depend only on $(A_{j-1}, B_{j-1}) \bmod r = (a, b)$.

To match an arbitrary homogeneous component of degree $h$ in $(a, b)$ inside the coefficient of $r^j$ in $f - A_{j-1}$, choose $h + 1$ distinct scalars $c_0, c_1, \ldots, c_h \in \CC$. Expanding
\[
  (b + c_i a)^h = \sum_{l=0}^h \binom{h}{l} c_i^l a^l b^{h-l}
\]
shows that the linear combinations of $(b + c_0 a)^h, \ldots, (b + c_h a)^h$ span all binary forms of degree $h$ in $(a, b)$, because the binomial coefficients $\binom{h}{l}$ are nonzero in characteristic zero and the Vandermonde matrix $(c_i^l)_{0 \le i, l \le h}$ is invertible. Applying such shears for each degree $h$ appearing in the $r^j$-coefficient of $f - A_{j-1}$ adjusts the first component to match $f$ modulo $r^{j+1}$. Repeating for $j = 1, \ldots, m$ yields $(A_m, B_m)$.
\end{proof}

\begin{proposition}\label{prop:chart}
For every integer $e \ge 0$, the double cover $Y_e$ is isomorphic to $\A^4_{\CC}$. More precisely, its coordinate ring $\CC[Y_e] = B[t]/(t^2 - F_e)$ is freely generated as a $\CC$-algebra by four elements $(x, T, Z, U)$ satisfying $(T, Z, U) \equiv (t, z, u) \pmod{x \CC[Y_e]}$.
\end{proposition}

\begin{proof}
Let $k = e + 1$ and $r = xy$. Take the Taylor truncation of $a(1 + rb)^{-1/2}$ through order $r^k$:
\[
  f_k(r, a, b) = a \sum_{j=0}^k \binom{-1/2}{j} r^j b^j.
\]
By Lemma~\ref{lem:shear}, choose a $\CC[r]$-automorphism $\Phi$ of $\CC[r, a, b]$ congruent to the identity modulo $r$ whose first component matches $f_k(r, a, b)$ modulo $r^{k+1}$. Evaluate $\Phi$ at $(a, b) = (t, p)$ inside $\CC[Y_e]$ to obtain a pair $(T, P) = \Phi(t, p)$.

By the binomial identity $(1 + rb) f_k(r, a, b)^2 \equiv a^2 \pmod{r^{k+1}}$ and the congruence $\Phi \equiv \mathrm{id} \pmod r$, there exist elements $H, Q \in \CC[Y_e]$ such that
\[
  (1 + rp) T^2 = t^2 + r^{k+1} H, \qquad P = p + r Q.
\]
Substitute $t^2 = y(1 + rp) + x^k z$ into the first identity and rearrange:
\[
  (1 + rp)(T^2 - y) = x^k z + r^{k+1} H = x^k (z + r y^k H),
\]
because $r^{k+1} = r \cdot x^k y^k$. Since $1 + rp = 1 + xyp$ is a unit modulo $x^k$ in $\CC[Y_e]$, the factor $T^2 - y$ is divisible by $x^k$ in $\CC[Y_e]$. Moreover, $\CC[Y_e] = B \oplus B t$ is a free $B$-module, so $x$ is regular in $\CC[Y_e]$. Define $Z \in \CC[Y_e]$ uniquely by $x^k Z = T^2 - y$. Cancelling $x^k$ from the displayed identity gives $(1 + rp) Z = z + r y^k H$, which rearranges to
\[
  Z = z + r L, \qquad \text{where } L = y^k H - p Z \in \CC[Y_e].
\]
Notice the payoff of using order $k$ instead of $k - 1$: the difference $Z - z$ is a multiple of $r = xy$, not merely of $x$. Consequently, comparing $P = p + xy Q = y u + z^2 + xy Q$ with $Z^2 = z^2 + (Z + z) xy L$ shows that $P - Z^2$ is divisible by $y$, allowing us to define the fourth coordinate
\[
  U = u + x\bigl(Q - (Z + z)L\bigr) \in \CC[Y_e],
\]
which satisfies
\[
  P = Z^2 + y U.
\]
Because $T \equiv t$, $Z \equiv z$, and $U \equiv u$ modulo $x \CC[Y_e]$, the congruence condition at $x = 0$ holds.

It remains to verify that $\CC[x, T, Z, U] = \CC[Y_e]$ and that $x, T, Z, U$ are algebraically independent. Starting from four independent variables $(x, T, Z, U)$, recover the original generators in the following exact order:
\begin{enumerate}
\item Set $y = T^2 - x^k Z$ and $r = xy$.
\item Set $P = Z^2 + y U$.
\item Apply the inverse $\CC[r]$-automorphism $\Phi^{-1}$ to $(T, P)$ to obtain $(t, p) = \Phi^{-1}(T, P)$, which also determines $H$ and $Q$ from the fixed polynomial identities $(1 + rp) T^2 = t^2 + r^{k+1} H$ and $P = p + r Q$.
\item Put $L = y^k H - p Z$, and set $z = Z - r L$ and $u = U - x\bigl(Q - (Z + z)L\bigr)$.
\end{enumerate}
Let us check that this algebraic map $\CC[x, T, Z, U] \to \CC[Y_e]$ is inverse to our forward map. In the direction from $(x, T, Z, U)$ back to itself, every defining relation holds identically: $p = P - r Q = Z^2 + y U - xy Q = z^2 + y u$, and $(1 + rp) Z = z + r y^k H$ implies $x^k z = (1 + rp)(T^2 - y) - r^{k+1} H = t^2 - y(1 + rp)$, recovering $t^2 = F_e$. In the opposite direction, starting on $\CC[Y_e]$ and applying the four recovery formulas restores $y, r, P$, then $(t, p)$ (since $\Phi^{-1} \circ \Phi = \mathrm{id}$), then $L$, and finally $z$ and $u$. Thus $(x, T, Z, U)$ is a polynomial coordinate system on $Y_e$.
\end{proof}

\subsection{An explicit worked example: eighteen shears for \texorpdfstring{$e = 3$}{e = 3}}\label{subsec:table}

To make Proposition~\ref{prop:chart} completely concrete, we record an explicit $\CC[r]$-automorphism $\Phi$ for the smallest nonlinearizable double cover $Y_3$ ($e = 3$, so $k = 4$), built from eighteen rational shears in four rows.

In row $j \in \{1, 2, 3, 4\}$, apply the shears $(P_1, P_2) \mapsto (P_1, P_2) + \alpha_{j,c} r^j (P_2 + c P_1)^{j+1} (1, -c)$ for $c = 0, 1, \ldots, j + 1$, reading rows from top to bottom and entries from left to right. Inversion reverses the order and negates every entry $\alpha_{j,c}$.

\[
\renewcommand{\arraystretch}{2.1}
\setlength{\arraycolsep}{6.5pt}
\begin{array}{c@{\qquad}rrrrrr}
  \toprule
  j \backslash c & \multicolumn{1}{c}{0} & \multicolumn{1}{c}{1} & \multicolumn{1}{c}{2} & \multicolumn{1}{c}{3} & \multicolumn{1}{c}{4} & \multicolumn{1}{c}{5} \\
  \midrule
  1 & \dfrac{3}{8} & -\dfrac{1}{2} & \dfrac{1}{8} & & & \\
  2 & -\dfrac{1}{18} & \dfrac{23}{48} & -\dfrac{7}{48} & \dfrac{5}{144} & & \\
  3 & \dfrac{13}{256} & -\dfrac{65}{192} & \dfrac{77}{256} & -\dfrac{7}{64} & \dfrac{7}{384} & \\
  4 & -\dfrac{16877}{552960} & \dfrac{281167}{552960} & -\dfrac{19979}{55296} & \dfrac{60601}{276480} & -\dfrac{40717}{552960} & \dfrac{1219}{110592} \\
  \bottomrule
\end{array}
\]

One may verify every entry of this table directly over $\QQ$ by a short recurrence. Observe first that for every nonzero scalar $\tau$, the rescaling $(r, a, b) \mapsto (\tau^{-1} r, \tau a, \tau b)$ multiplies both components of each indicated shear by $\tau$; therefore the coefficient of $r^j$ in both components stays homogeneous of degree $j + 1$ in $(a, b)$ throughout. The target first component modulo $r^5$ is
\[
  f_4(r, a, b) = a\left(1 - \tfrac{1}{2} rb + \tfrac{3}{8} r^2 b^2 - \tfrac{5}{16} r^3 b^3 + \tfrac{35}{128} r^4 b^4\right).
\]
At each step, write the current pair $(P_1, P_2)$ modulo $r^5$, and expand $P_2 + c P_1 \equiv h_0 + r h_1 + r^2 h_2 + r^3 h_3 + r^4 h_4 \pmod{r^5}$, where $h_0 = b + ca$. By the binomial theorem, the coefficients of $r^1, r^2, r^3, r^4$ in $r^j (P_2 + c P_1)^{j+1}$ are given by row $j$ of the upper-triangular table:
\[
\renewcommand{\arraystretch}{1.25}
\begin{array}{c@{\quad}cccc}
  \toprule
  j & r^1 & r^2 & r^3 & r^4 \\
  \midrule
  1 & h_0^2 & 2 h_0 h_1 & h_1^2 + 2 h_0 h_2 & 2 h_0 h_3 + 2 h_1 h_2 \\
  2 & 0     & h_0^3     & 3 h_0^2 h_1       & 3 h_0 h_1^2 + 3 h_0^2 h_2 \\
  3 & 0     & 0         & h_0^4             & 4 h_0^3 h_1 \\
  4 & 0     & 0         & 0                 & h_0^5 \\
  \bottomrule
\end{array}
\]
Starting from $(P_1, P_2) = (a, b)$, at each entry $\alpha_{j,c}$ we add $\alpha_{j,c}$ times row $j$ to the correction vector of $P_1$, and $-c \alpha_{j,c}$ times row $j$ to the correction vector of $P_2$. Just before row $j$ is applied, the residual coefficient of $r^j$ still needed in $P_1$ (listed by increasing $a$-degree $a^i b^{j+1-i}$, $i = 0, \ldots, j + 1$) is:
\[
\renewcommand{\arraystretch}{1.25}
\begin{array}{c@{\quad}l}
  \toprule
  j & \text{Residual coefficient of } r^j \text{ in } f_4 - P_1 \\
  \midrule
  1 & \bigl(0,\; -\tfrac{1}{2},\; 0\bigr) \\
  2 & \bigl(\tfrac{5}{16},\; \tfrac{7}{8},\; \tfrac{5}{8},\; \tfrac{1}{4}\bigr) \\
  3 & \bigl(-\tfrac{5}{64},\; \tfrac{1}{32},\; \tfrac{33}{32},\; \tfrac{9}{8},\; \tfrac{9}{32}\bigr) \\
  4 & \bigl(\tfrac{1259}{4608},\; \tfrac{1175}{1152},\; \tfrac{4}{3},\; \tfrac{4637}{2304},\; \tfrac{333}{128},\; \tfrac{481}{384}\bigr) \\
  \bottomrule
\end{array}
\]
Entry $i$ ($0 \le i \le j + 1$) must equal $\binom{j+1}{i} \sum_{c=0}^{j+1} \alpha_{j,c} c^i$, which determines row $j$ uniquely. For instance, row $1$ implements the identity $-\frac{1}{2} ab = \frac{3}{8} b^2 - \frac{1}{2}(b + a)^2 + \frac{1}{8}(b + 2a)^2$. Notice that row $1$ is the only row contributing to the $r^1$-coefficient $Q(0, a, b)$ of $P_2$:
\[
  Q(0, a, b) = \tfrac{1}{2}(b + a)^2 - \tfrac{1}{4}(b + 2a)^2 = \tfrac{1}{4} b^2 - \tfrac{1}{2} a^2.
\]
Along the hyperplane $y = 0$ on $Y_3$, we have $r = 0$, $p = z^2$, $T = t$, $Z = z$, and $L = -pz = -z^3$, so the fourth coordinate $U = u + x\bigl(Q - (Z + z)L\bigr)$ restricts to the explicit formula
\[
  U\big|_{y=0} = u + x\left(\tfrac{9}{4} z^4 - \tfrac{1}{2} t^2\right).
\]

\section{Non-coordinates, derivations, and a cancellation counterexample}\label{sec:derivations}

We now prove that the polynomials $F_e$ ($e \ge 3$) of Section~\ref{subsec:double-covers} are not coordinates of $B = \CC[x, y, z, u]$, and then adapt the same mechanism to a triple cover that yields a fourfold counterexample to Zariski cancellation.

Recall that a derivation $D$ of a $\CC$-algebra $A$ is \emph{locally nilpotent} if for every $a \in A$ there exists an integer $m \ge 1$ such that $D^m(a) = 0$. When $A$ is an integral domain of characteristic zero, the degree function $\deg_D(a) = \max\{m \ge 0 : D^m(a) \ne 0\}$ (for $a \ne 0$) is additive on products by Leibniz's rule. Two immediate consequences are that $\ker D$ is factorially closed (if $ab \in \ker D$ with $ab \ne 0$, then both $a$ and $b$ lie in $\ker D$), and that if $a \mid D(a)$ for some $a \in A$, then $D(a) = 0$.

Our primary tool is passing from a locally nilpotent derivation on a filtered algebra to its highest-weight homogeneous part.

\begin{lemma}\label{lem:leading}
Let $A$ be a finitely generated $\CC$-algebra whose generators are assigned integer weights, inducing an ascending filtration $\{A_{\le m}\}_{m \in \ZZ}$ where $A_{\le m}$ is spanned by monomials of weight at most $m$. Suppose that every nonzero element of $A$ lies in $A_{\le m}$ for some least integer $m$ (that is, $\bigcap_{m \in \ZZ} A_{\le m} = 0$). Then every nonzero locally nilpotent derivation $D$ of $A$ induces a nonzero homogeneous locally nilpotent derivation $\overline{D}$ on the associated graded algebra $\operatorname{gr} A = \bigoplus_{m \in \ZZ} A_{\le m} / A_{\le m-1}$, and $\overline{D}$ kills the leading form of every element in $\ker D$.
\end{lemma}

\begin{proof}
For each nonzero element $a \in A$, write $w(a)$ for the least integer $m$ such that $a \in A_{\le m}$. Expressing $a$ as a linear combination of generator monomials of weight at most $w(a)$ and applying the Leibniz rule shows that $w(D(a)) - w(a)$ is bounded above by the maximum over the finitely many generators $g_i$ (with $D(g_i) \ne 0$) of $w(D(g_i)) - \wt(g_i)$. Since $D \ne 0$, the set $\{ w(D(a)) - w(a) : a \in A,\; D(a) \ne 0 \}$ has a finite maximum $h \in \ZZ$, which is attained at some element $a_0 \in A$.

Consequently, $D(A_{\le m}) \subseteq A_{\le m+h}$ for every $m \in \ZZ$, so $D$ induces a homogeneous $\CC$-linear map $\overline{D}$ of degree $h$ on $\operatorname{gr} A$. Because $h$ is attained at $a_0$, we have $\overline{D} \ne 0$. It satisfies the Leibniz rule by passing to quotients, its $j$th iterate $\overline{D}^j$ is induced by $D^j$ (so $\overline{D}$ is locally nilpotent), and if $a \in \ker D$ is nonzero, then $D(a) = 0 \in A_{\le w(a)+h-1}$, so $\overline{D}$ annihilates the leading form of $a$ in $A_{\le w(a)} / A_{\le w(a)-1}$.
\end{proof}

\subsection{Proving that \texorpdfstring{$F_e$}{F\_e} is not a coordinate}\label{subsec:noncoord}

Returning to the polynomials $p = yu + z^2$, $v = x^e z + y^2 p$, and $F_e = y + xv$ in $B = \CC[x, y, z, u]$ from~\eqref{eq:double-family}, we introduce a companion polynomial $w \in B$ obtained by factoring $v^2 - x^{2e} z^2$:
\[
  w = x^{2e} u - 2 x^e y z p - y^3 p^2.
\]
Direct expansion verifies the companion relation
\[
  y w + v^2 = x^{2e} p.
\]
Put $S = \CC[x, y, v, w] \subseteq B$.

\begin{lemma}\label{lem:kernel}
For every integer $e > 0$, if $E$ is a nonzero locally nilpotent derivation of $B$ satisfying $E(x) = E(v) = 0$, then $\ker E \subseteq S$.
\end{lemma}

\begin{proof}
Observe first that $S[1/x] = B[1/x]$: once $x$ is inverted, solving successively for $p = (yw + v^2)/x^{2e}$, then $z = (v - y^2 p)/x^e$, and then $u = (w + 2 x^e y z p + y^3 p^2)/x^{2e}$ recovers $z$ and $u$ directly inside $S[1/x]$. Thus $S[1/x] = B[1/x]$, so $x, y, v, w$ are algebraically independent over $\CC$ and $S$ is a polynomial ring in four variables.

Let us inspect the image of $S \to B / xB$. Setting $x = 0$ leaves $y$, $v = y^2(yu + z^2)$, and $w = -y^3(yu + z^2)^2$, which satisfy the irreducible relation $yw + v^2 = 0$, while $y$ and $v$ remain algebraically independent over $\CC$. Therefore the kernel of the reduction map $S / xS \to B / xB$ is the principal prime ideal generated by $yw + v^2$.

Now take an element $b \in \ker E$. Because $B[1/x] = S[1/x]$, there is a least integer $j \ge 0$ such that $x^j b \in S$. Suppose for contradiction that $j > 0$. Then $x^j b$ maps to $0$ in $B / xB$, yet does not lie in $xS$, so its nonzero residue in $S / xS$ is a multiple of the irreducible polynomial $yw + v^2$.

Extend $E$ to $S[1/x] = B[1/x]$. Because $E \ne 0$ and $E(x) = E(v) = 0$, at least one of $E(y)$ and $E(w)$ is nonzero in $S[1/x]$. Multiply $E$ by the integer power $x^m$ ($m \in \ZZ$) chosen so that the minimum $x$-adic valuation among $x^m E(y)$ and $x^m E(w)$ is $0$. The resulting derivation $E_1 = x^m E$ preserves $S$, remains locally nilpotent on $S$ (since $E(x) = 0$), and induces a nonzero locally nilpotent derivation $\overline{E}_1$ on $S / xS = \CC[y, v, w]$. By construction $\overline{E}_1(v) = 0$, and since $b \in \ker E$ we have $E_1(x^j b) = 0$, so $\overline{E}_1$ kills the nonzero residue of $x^j b$ in $S / xS$. Because the kernel of a locally nilpotent derivation on a domain is factorially closed, $\overline{E}_1$ kills the irreducible factor $yw + v^2$. Since $\overline{E}_1(v) = 0$, this forces $\overline{E}_1(yw) = 0$, and factorial closedness again forces $\overline{E}_1(y) = \overline{E}_1(w) = 0$, contradicting $\overline{E}_1 \ne 0$. Hence $j = 0$ and $b \in S$.
\end{proof}

\begin{proposition}\label{prop:noncoordinate}
For every integer $e \ge 3$, the polynomial $F_e = y + x v$ is not a coordinate of $B = \CC[x, y, z, u]$.
\end{proposition}

\begin{proof}
We assign weights to $(x, y, z, u)$ designed to accomplish two things at once: make $xv$ strictly heavier than $y$ (so $xv$ is the leading form of $F_e$), while keeping both $v$ and $w$ of nonpositive weight (so that every element of $S = \CC[x, y, v, w]$ has nonpositive weight) and giving $z$ a positive weight. Setting
\[
  \wt(x, y, z, u) = (-5,\; -4e,\; 3e,\; 10e)
\]
achieves all three goals: $\wt(yu) = \wt(z^2) = 6e$, so $\wt(p) = 6e$; then $\wt(x^e z) = -2e = \wt(y^2 p)$, so $\wt(v) = -2e < 0$; next $\wt(x^{2e} u) = 0 = \wt(x^e y z p) = \wt(y^3 p^2)$, so $\wt(w) = 0$; and finally
\[
  \wt(xv) = -5 - 2e > -4e = \wt(y)
\]
because $e \ge 3$ implies $2e \ge 6 > 5$. Since $B$ is a polynomial ring, every nonzero polynomial has a well-defined highest weight (the maximum weight among its nonzero monomials), so the associated graded ring is isomorphic to $B$ itself (with this grading).

Suppose for contradiction that $F_e$ is a coordinate of $B$, so $B = \CC[F_e, g_1, g_2, g_3]$. Consider an arbitrary nonzero locally nilpotent derivation $D$ of $B$ that kills $F_e$ (such as the partial derivatives $\partial / \partial g_i$). By Lemma~\ref{lem:leading}, $D$ induces a nonzero homogeneous locally nilpotent derivation $\overline{D}$ on $B$ that kills the leading form $xv$ of $F_e$. Because $\ker \overline{D}$ is factorially closed, $\overline{D}$ kills both $x$ and $v$. Lemma~\ref{lem:kernel} then forces $\ker \overline{D} \subseteq S = \CC[x, y, v, w]$. Since all four generators $x, y, v, w$ of $S$ have nonpositive weights, every element of $\ker D$ must have leading form of nonpositive weight, and hence itself has weight at most $0$.

In particular, each coordinate $g_i$ belongs to $\ker(\partial / \partial g_j)$ for $j \ne i$, so $\wt(F_e) < 0$ and $\wt(g_i) \le 0$ for $i = 1, 2, 3$. Every polynomial in $F_e, g_1, g_2, g_3$ therefore has weight at most $0$. Yet $z \in B$ has weight $3e > 0$, a contradiction.
\end{proof}

\subsection{A triple cover and a fourfold counterexample to cancellation}\label{subsec:triple}

Replacing the square in the companion relation $yw + v^2 = x^{2e} p$ by a cube produces a fourfold $X$ whose cylinder $X \times \A^1_{\CC}$ is $\A^5_{\CC}$ while $X$ itself is not $\A^4_{\CC}$, embedded naturally as the fixed scheme of a subtorus inside a complexity-three torus action on $\A^n_{\CC}$.

\begin{theorem}\label{thm:triple}
For every integer $n \ge 5$, there exists a regular effective action of $\G^{n-3}$ on $\A^n_{\CC}$ satisfying all properties of Theorem~\ref{thm:actions} (complexity three, free on a nonempty principal open subset, single reduced fixed point, nonlinearizable) together with a subtorus $\G^{n-4} \subset \G^{n-3}$ whose scheme-theoretic fixed locus $X$ satisfies
\[
  X \times \A^1_{\CC} \simeq \A^5_{\CC}, \qquad X \not\simeq \A^4_{\CC}.
\]
\end{theorem}

To keep the proof uncluttered, we first construct the fourfold $X$ and isolate the graded kernel calculation as a standalone lemma. Inside $B = \CC[x, y, z, u]$, define the four polynomials
\[
  P = yu + z^3, \qquad
  V = x^4 z + y P, \qquad
  W = x^{12} u - P(V^2 + x^4 z V + x^8 z^2), \qquad
  M = x V W,
\]
and define the triple cover fourfold
\[
  X : t^3 = f, \qquad \text{where } f = y + M^2.
\]
By the difference-of-cubes identity $V^3 - (x^4 z)^3 = (V - x^4 z)(V^2 + x^4 z V + x^8 z^2) = y P(V^2 + x^4 z V + x^8 z^2)$, we immediately obtain the cubic companion relation
\begin{equation}\label{eq:triple-companion}
  y W + V^3 = x^{12} P.
\end{equation}
Solving successively for $P = (y W + V^3)/x^{12}$, then $z = (V - y P)/x^4$, and then $u = \bigl(W + P(V^2 + x^4 z V + x^8 z^2)\bigr)/x^{12}$ shows that
\[
  B[1/x] = \CC[x^{\pm 1}, V, W][y].
\]
In particular, $x, y, V, W$ are algebraically independent over $\CC$.

For the graded obstruction, endow $B[t]$ with the grading
\[
  \wt(x, y, z, u, t) = (-15,\; -108,\; 24,\; 180,\; -34).
\]
Then $\wt(yu) = \wt(z^3) = 72$, so $\wt(P) = 72$; $\wt(x^4 z) = \wt(y P) = -36$, so $\wt(V) = -36$; $\wt(W) = 0$; and $\wt(M) = -15 - 36 + 0 = -51$. Thus
\[
  \wt(t^3) = -102 = \wt(M^2) > -108 = \wt(y),
\]
so the initial form of $t^3 - y - M^2$ is $t^3 - M^2$. The associated graded algebra of $\CC[X] = B[t]/(t^3 - y - M^2)$ is therefore the quotient
\[
  C = B[\tau]/(\tau^3 - M^2),
\]
where $\tau$ is the class of $t$ (of weight $-34$). Let us check this carefully: reducing an element of $B[t]$ modulo $t^3 - y - M^2$ to degree at most $2$ in $t$ replaces $t^3$ by $M^2 + y$ (which has the same leading weight $-102$), so it never increases weight and represents every element of $\CC[X]$ uniquely in the form $a_0 + a_1 t + a_2 t^2$ ($a_i \in B$). In particular, every nonzero element of $\CC[X]$ has a least filtration bound, and $\operatorname{gr} \CC[X] \simeq C$. Moreover, $C$ is an integral domain: $M = xVW$ has order $1$ in $x$ because at $x = 0$ the polynomials $V$ and $W$ reduce to $yP$ and $-y^2 P^3$ (both nonzero), so $M^2$ is not a cube in the factorial ring $B$, making $\tau^3 - M^2$ irreducible.

\begin{lemma}\label{lem:cubic-kernel}
Every nonzero homogeneous locally nilpotent derivation $E$ on the graded domain $C = B[\tau]/(\tau^3 - M^2)$ satisfies $\ker E = \CC[x, V, W, \tau]$.
\end{lemma}

\begin{proof}
Observe the weights modulo $3$: all four variables $x, y, z, u$ of $B$ have weights divisible by $3$, whereas $\wt(\tau) = -34 \equiv 2 \pmod 3$. Thus $C = B \oplus \tau B \oplus \tau^2 B$ is a $\ZZ/3\ZZ$-grading. Because $E$ is homogeneous, there exists a single residue $i \in \{0, 1, 2\}$ such that $E(B) \subseteq \tau^i B$.

We claim first that $E(\tau) = 0$. Suppose for contradiction that $E(\tau) \ne 0$. Notice that $E(\tau) \in \tau^j B$ for $j \equiv i + 1 \pmod 3$. If $j \in \{1, 2\}$, then $\tau \mid E(\tau)$, which is impossible for a locally nilpotent derivation on a domain. Hence $j = 0$, forcing $i = 2$, so $E(B) \subseteq \tau^2 B$. Let $a = \deg_E(\tau) > 0$. From $\tau^3 = M^2$, additivity of $\deg_E$ gives $3a = 2 \deg_E(M)$, so $\deg_E(M) = 3a/2$. On the other hand, $E(M) \in \tau^2 B$ is divisible by $\tau^2$ and nonzero (since $\deg_E(M) > 0$), so
\[
  \deg_E(M) - 1 = \deg_E\bigl(E(M)\bigr) \ge \deg_E(\tau^2) = 2a,
\]
contradicting $\deg_E(M) = 3a/2$ for $a > 0$. Therefore $E(\tau) = 0$.

Because $E(\tau) = 0$, we have $E(M^2) = E(\tau^3) = 0$. Factorial closedness of $\ker E$ gives $E(M) = 0$, and hence $E(x) = E(V) = E(W) = 0$. Since $B[1/x] = \CC[x^{\pm 1}, V, W][y]$, extending $E$ to $C[1/x]$ leaves $y$ as the only generator not annihilated by $E$; because $E \ne 0$, we must have $E(y) \ne 0$, so every element of $B \cap \ker E$ belongs to $\CC[x^{\pm 1}, V, W]$.

Can an element of $B \cap \ker E$ have a pole in $x$? Write such an element as $g(x, V, W) / x^r$ with $g \in \CC[x, V, W]$ and $r > 0$ minimal. Then $g(0, V, W) \equiv 0 \pmod{xB}$. At $x = 0$, however, $V$ and $W$ reduce to $yP$ and $-y^2 P^3$, which are algebraically independent over $\CC$ (their rational combinations recover $P = -W / V^2$ and $y = -V^3 / W$). Thus $g(0, V, W) = 0$ identically, contradicting minimality of $r$. Hence $B \cap \ker E = \CC[x, V, W]$. Splitting an arbitrary element of $\ker E$ into its $B$, $\tau B$, and $\tau^2 B$ homogeneous components yields $\ker E = \CC[x, V, W, \tau]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:triple}]
The proof has three steps: constructing a polynomial chart on $X \times \A^1_{\CC}$, ruling out $X \simeq \A^4_{\CC}$, and exhibiting the torus action.

\emph{Step 1: Stable coordinates $X \times \A^1_{\CC} \simeq \A^5_{\CC}$.}
We show that $f = y + M^2$ is a coordinate of the polynomial ring $B[s]$ in five variables. Recall that $B[1/x] = \CC[x^{\pm 1}, V, W][y]$. Consider the $\CC[x^{\pm 1}, V, W, s]$-automorphism $\sigma$ of $B[1/x, s]$ that translates $y \mapsto y + x^N s$ while fixing $x, V, W, s$. Because $z$ and $u$ are polynomials in $y, V, W$ divided by fixed powers of $x$ (as noted after~\eqref{eq:triple-companion}), choosing $N$ at least as large as both denominator exponents ensures that $\sigma(z) - z$ and $\sigma(u) - u$ lie in $B[s]$. Hence both $\sigma$ and its inverse (sending $s \mapsto -s$) restrict to automorphisms of $B[s]$, and $\sigma(f) = \sigma(y + x^2 V^2 W^2) = f + x^N s$.

Now view $f$ as a polynomial $g(y) = y + x L(y)$ in $y$ over $\CC[x, z, u]$. Starting from $G_0(a) = 0$ and iterating $G_{r+1}(a) = a - x L(G_r(a))$ for $N$ steps produces a polynomial $G(a) \in \CC[x, z, u][a]$ satisfying both $g(G(a)) \equiv a \pmod{x^N}$ and $G(g(y)) \equiv y \pmod{x^N}$, because each iteration gains a factor of $x$ in the difference. Define mutually inverse polynomial substitutions between $(y, s)$ and $(a, b)$ over $\CC[x, z, u]$ by
\[
  a = f + x^N s, \qquad b = \frac{y - G(a)}{x^N},
\]
and
\[
  y = G(a) + x^N b, \qquad s = \frac{a - g(y)}{x^N}.
\]
Both quotients are exact polynomials by the two congruences modulo $x^N$ (since $a \equiv g(y) \pmod{x^N}$ in the forward direction and $g(y) \equiv g(G(a)) \equiv a \pmod{x^N}$ in the backward direction). Their compositions are the identity after inverting $x$, and hence already over $\CC[x, z, u]$ because $x$ is regular. Thus $a = \sigma(f)$ is a coordinate of $B[s]$, and applying $\sigma^{-1}$ shows that $f$ itself is a coordinate of $B[s]$. (Remark: the identical argument with $(v, w)$ in place of $(V, W)$ also shows directly that $F_e$ is a coordinate of $B[s]$, giving a short alternative proof that $Y_e \times \A^1_{\CC} \simeq \A^5_{\CC}$.)

Writing $B[s] = \CC[f, g_1, g_2, g_3, g_4]$, we obtain
\[
  \CC[X \times \A^1_{\CC}] = B[s, t]/(t^3 - f) \simeq \CC[t, g_1, g_2, g_3, g_4] \simeq \CC^{[5]}.
\]

\emph{Step 2: Non-isomorphism $X \not\simeq \A^4_{\CC}$.}
Equip $\CC[X]$ with the filtration induced by the weights $(-15, -108, 24, 180, -34)$ on $(x, y, z, u, t)$ discussed above. By Lemma~\ref{lem:leading} and Lemma~\ref{lem:cubic-kernel}, for every nonzero locally nilpotent derivation $D$ of $\CC[X]$, the leading form of every element of $\ker D$ lies in $\CC[x, V, W, \tau]$. All four generators $x, V, W, \tau$ have nonpositive weights ($-15, -36, 0, -34$), so every element of $\ker D$ has filtration weight at most $0$. If $\CC[X]$ were a polynomial ring $\CC[a_1, a_2, a_3, a_4]$, then each generator $a_i$ would lie in the kernel of a nonzero locally nilpotent derivation $\partial / \partial a_j$ ($j \ne i$), forcing every element of $\CC[X]$ to have weight at most $0$. Yet $z \in \CC[X]$ has weight $24 > 0$, a contradiction. Thus $X \not\simeq \A^4_{\CC}$.

\emph{Step 3: The torus action.}
Assign $\G$-weights $(21, 150, -33, -249, 50)$ to $(x, y, z, u, t)$. Let us check homogeneity: $\wt(yu) = \wt(z^3) = -99 = \wt(P)$; $\wt(x^4 z) = \wt(yP) = 51 = \wt(V)$; $\wt(W) = 3$; and $\wt(M) = 21 + 51 + 3 = 75$, so $\wt(t^3) = 150 = \wt(y) = \wt(M^2)$. Because $\gcd(21, 50) = 1$, the weights of $x$ and $t$ generate $\ZZ$, and at the test point $(x, y, z, u, t) = (1, 1, 0, 0, 1) \in X$ we have $P = V = W = M = 0$ and $x = t = 1$.

Now take $X \times \A^{n-4}_{\CC} \simeq \A^n_{\CC}$ (for $n \ge 5$, by Step~1) with the extended action of $\G \times \G^{n-4} = \G^{n-3}$ of complexity $3$. By Lemma~\ref{lem:test}, the action is effective, free on a nonempty principal open subset, and has a single reduced fixed point at the origin. The subtorus $\{1\} \times \G^{n-4}$ has scheme-theoretic fixed locus $X \times \{0\} \simeq X$. In linear coordinates on $\A^n_{\CC}$, the fixed locus of a subtorus would be a linear subspace isomorphic to $\A^4_{\CC}$, contradicting Step~2; thus the action is nonlinearizable. (We also note that the maximal finite tangent stabilizer order is $249$, attained on the $u$-axis.)
\end{proof}

\subsection{Conclusion of the proof of Theorem~\ref{thm:actions}}\label{subsec:proof-actions}

\begin{proof}[Proof of Theorem~\ref{thm:actions}]
For complexity $c = 3$ and $n \ge 4$, Proposition~\ref{prop:chart} provides polynomial charts $Y_e \simeq \A^4_{\CC}$ for every $e \in \{3, 6, 9, \ldots\}$, hence $Y_e \times \A^{n-4}_{\CC} \simeq \A^n_{\CC}$. By Section~\ref{subsec:double-covers}, Lemma~\ref{lem:test}, Lemma~\ref{lem:reflection}, and Proposition~\ref{prop:noncoordinate}, the transported actions of $\G^{n-3}$ on $\A^n_{\CC}$ are effective, free on a nonempty principal open set, have a single reduced fixed point, are pairwise nonconjugate (separated by their maximal finite tangent stabilizer order $8e + 10$), and admit no polynomial linearization.

For complexity $c = 2$ and $n \ge 5$,~\cite[Corollary~1.2]{Russell} supplies isomorphisms $X_{q,d} \times \A^2_{\CC} \simeq \A^5_{\CC}$ for every odd $q \ge 3$ and $d \ge 2$, hence $X_{q,d} \times \A^{n-3}_{\CC} \simeq \A^n_{\CC}$. By Section~\ref{subsec:threefolds} and Lemma~\ref{lem:test}, the transported actions of $\G^{n-2}$ on $\A^n_{\CC}$ satisfy all stated properties and are pairwise nonconjugate for distinct pairs $(q, d)$.
\end{proof}

\section{A second complexity-two family via unimodular rows}\label{sec:fourfold}

In the threefold $X_{q,d}$ of Section~\ref{subsec:threefolds}, a finite subgroup left the disconnected locus $x(1 + x^{d-1} y) = 0$. Inserting one more variable $w$ into the second factor and giving the two powers $z^p$ and $t^q$ separate coefficients produces a fourfold over $\ZZ$ whose stabilization yields a second infinite family of nonlinearizable complexity-two torus actions, this time with a genuinely different tangent weight representation containing no parallel weight pairs.

Throughout Section~\ref{sec:fourfold}, we adopt a fresh standing notation. Fix coprime integers $p, q \ge 2$ and an integer $d \ge 2$, and define the hypersurface ring $R$ and the polynomial ring $B$ over $\ZZ$ by
\[
  R = \ZZ[x, y, w, z, t] / (x + w t^q + y z^p + w y x^d), \qquad
  B = \ZZ[W, Y, Z, T],
\]
viewing $B$ as a $\ZZ[x]$-algebra via $x = -W T^q - Y Z^p$. Note that $R$ is an integral domain: its defining equation is linear in $y$ with coefficient $z^p + w x^d$ coprime to $x + w t^q$. Write $A^{[m]}$ for the polynomial ring in $m$ variables over a ring $A$.

\begin{theorem}\label{thm:fourfold}
For all coprime integers $p, q \ge 2$ and every integer $d \ge 2$, there exists a $\ZZ[x]$-algebra isomorphism
\[
  B^{[4]} \longrightarrow R^{[4]}
\]
that sends $(W, Y, Z, T)$ to $(w, y, z, t)$ modulo $x R^{[4]}$, independently of the four adjoined variables. Consequently, over $\CC$, for every integer $n \ge 8$ the products $\Spec(R \otimes_{\ZZ} \CC) \times \A^{n-4}_{\CC} \simeq \A^n_{\CC}$ carry infinitely many pairwise nonconjugate, effective, nonlinearizable actions of $\G^{n-2}$ (of complexity two), each free on a nonempty principal open subset and having a single reduced fixed point, classified up to conjugacy by $d$ and the unordered pair $\{p, q\}$.
\end{theorem}

The proof occupies Sections~\ref{subsec:fourfold-weights}--\ref{subsec:fourfold-proof}. Afterwards, Sections~\ref{subsec:complements} and~\ref{subsec:retract} derive two geometric applications of Theorem~\ref{thm:fourfold}: stably nonisomorphic complements of isomorphic divisors in $\A^8_{\CC}$, and a polynomial retract of $\A^4$.

\subsection{Torus weights, obstruction, and classification}\label{subsec:fourfold-weights}

Let us first construct the complexity-two torus action on $\Spec(R \otimes_{\ZZ} \CC) \times \A^{n-4}_{\CC}$ and prove nonlinearity and the classification by $(d, \{p, q\})$.

In a two-dimensional rational vector space $\QQ^2$ with basis $(e_1, e_2)$, let $\mathcal{L} \subset \QQ^2$ be the rank-$2$ lattice generated by the five weight vectors assigned to $(x, y, w, z, t)$:
\[
  \wt(x) = e_1, \quad
  \wt(y) = (1 - d) e_1 - e_2, \quad
  \wt(w) = e_2, \quad
  \wt(z) = \frac{d e_1 + e_2}{p}, \quad
  \wt(t) = \frac{e_1 - e_2}{q}.
\]
Every monomial in $x + w t^q + y z^p + w y x^d$ has weight $e_1$, so the two-dimensional torus $T_2 = \Spec \CC[\mathcal{L}] \simeq \G^2$ preserves $\Spec(R \otimes_{\ZZ} \CC)$. All five weights are nonzero, and at the point $(x, y, w, z, t) = (1, -1, 1, 1, 1)$ (which satisfies $1 + 1 - 1 - 1 = 0$) all five coordinates equal $\pm 1 \ne 0$, so their weights generate $\mathcal{L}$ by definition. Adjoining $n - 4$ free variables with independent unit weights gives a $\G^{n-2}$-action of complexity $2$ satisfying Lemma~\ref{lem:test}.

Let $\mathcal{L}_0 = \ZZ e_1 + \ZZ e_2 \subseteq \mathcal{L}$. In the quotient $\mathcal{L} / \mathcal{L}_0$, the classes of $\wt(z)$ and $\wt(t)$ have coprime orders $p$ and $q$, respectively, so $\mathcal{L} / \mathcal{L}_0$ is cyclic of order $pq$ (and hence $[\mathcal{L} : \mathcal{L}_0] = pq$). The corresponding finite cyclic subgroup $H = \Spec \CC[\mathcal{L}/\mathcal{L}_0] \subset T_2$ of order $pq$ fixes $x, y, w$ (whose weights lie in $\mathcal{L}_0$) and acts nontrivially on both $z$ and $t$. Its fixed locus inside $\Spec(R \otimes_{\ZZ} \CC)$ is therefore given by $z = t = 0$, leaving
\[
  x(1 + x^{d-1} w y) = 0 \quad \text{in } \A^3_{x,y,w}.
\]
Because $(x)$ and $(1 + x^{d-1} wy)$ are comaximal, this fixed locus is the disjoint union of two nonempty smooth components, isomorphic to $\A^2$ and $\G^2$ (times $\A^{n-4}$ after stabilization). As in Section~\ref{subsec:threefolds}, this disconnected fixed locus rules out polynomial linearization.

To classify the actions up to conjugacy, inspect the tangent weights at the unique fixed point (the origin). The linear term $x$ eliminates $x$ from the tangent space, leaving the four weights of $(y, w, z, t)$ in $\mathcal{L}$ together with $n - 4$ independent unit weights in $\ZZ^{n-4}$. Notice that in $\mathcal{L} \oplus \ZZ^{n-4}$, the lattice $\mathcal{L}$ is still generated by the four remaining tangent weights, because $\wt(x) = \wt(y) + p \wt(z)$. In an oriented basis of $\mathcal{L}$, the determinants of the six pairs among $(\wt(y), \wt(w), \wt(z), \wt(t))$ are obtained by multiplying their determinants in the basis $(e_1, e_2)$ by the index $[\mathcal{L} : \mathcal{L}_0] = pq$:
\[
\renewcommand{\arraystretch}{1.2}
\begin{array}{c@{\qquad}rrrrrr}
  \toprule
  \text{Pair} & (y, w) & (y, z) & (y, t) & (w, z) & (w, t) & (z, t) \\
  \midrule
  \det & -(d - 1)pq & q & dp & -dq & -p & -(d + 1) \\
  \bottomrule
\end{array}
\]
All six determinants are nonzero. Two consequences follow immediately:
\begin{enumerate}
\item The $n - 4$ added tangent weights are canonically distinguished by Lemma~\ref{lem:test}(3) as precisely those vectors that belong to every basis of $\mathcal{L} \oplus \ZZ^{n-4}$ drawn from the list of tangent weights. Thus conjugacy preserves the unordered set of the four old tangent weights up to $\operatorname{GL}_2(\ZZ)$.
\item Unlike the threefold family of Section~\ref{subsec:threefolds}, no two of the four old weights are parallel. Choose an orientation on $\mathcal{L}$ and direct an edge $u_1 \to u_2$ between two old weights whenever $\det(u_1, u_2) > 0$. From the signs in the table, the resulting tournament on $\{y, w, z, t\}$ has edges $y \to z$, $y \to t$, $t \to w$, $t \to z$, $z \to w$, and $w \to y$. Hence $y$ and $t$ have outdegree $2$ (with $y \to t$), while $z$ and $w$ have outdegree $1$ (with $z \to w$). This identifies all four vertices uniquely up to reversing the orientation of $\mathcal{L}$, which reverses every edge and therefore swaps $(y, z) \leftrightarrow (w, t)$. Reading the absolute values of the three determinants $|\det(z, t)| = d + 1$, $|\det(w, t)| = p$, and $|\det(y, z)| = q$ recovers $d$ and the unordered pair $\{p, q\}$ uniquely. Conversely, exchanging $(y, z) \leftrightarrow (w, t)$ in the equation of $R$ indeed swaps $p$ and $q$ and conjugates the two actions.
\end{enumerate}

\subsection{An open matrix chart over \texorpdfstring{$x \ne 0$}{x nonzero}}\label{subsec:open-chart}

We now turn to proving the $\ZZ[x]$-isomorphism $B^{[4]} \simeq R^{[4]}$. By symmetry between $(y, z, p)$ and $(w, t, q)$, assume that $q$ is odd (since $p$ and $q$ are coprime, at least one of them is odd).

Work over the Laurent polynomial ring $K = \ZZ[x^{\pm 1}]$, and set
\[
  U = t^q + x^d y, \qquad
  V = z^p + x^d w, \qquad
  \delta = x^{d+1}, \qquad
  \Lambda = 1 + x^{d-1} w y.
\]
Multiplying the defining equation of $R$ by $x^d$ yields the presentation
\[
  R_x = K[U, V, z, t] / (UV - z^p t^q + \delta),
\]
because $x^d$ is invertible in $K$ and recovers $y = (U - t^q)/x^d$ and $w = (V - z^p)/x^d$.

Along $U = 0$, the equation $z^p t^q = \delta$ defines a torus, and we need a monomial parameter for it. Because $\gcd(p, q) = 1$, choose integers $1 \le i < p$ and $j$ such that $qi - pj = 1$ (note that $1 \le j < q$ automatically since $q \ge 2$). Define the monomials
\[
  r = \delta^{i+j+1}, \qquad
  a = r z^i t^j, \qquad
  \kappa = r^q \delta^j, \qquad
  \tau = r^p \delta^i, \qquad
  b = \frac{U}{\kappa}.
\]
Let us check three arithmetic identities that explain this scaling:
\begin{itemize}
\item Putting $v = z^p t^q / \delta$, we have $v - 1 = UV / \delta = b \kappa V / \delta$, so $v \equiv 1 \pmod b$.
\item Since $qi - pj = 1$, we have $a^q / \kappa = z^{qi} t^{qj} / \delta^j = z (z^p t^q / \delta)^j = z v^j \equiv z \pmod b$, and $t a^p / \tau = z^{pi} t^{pj + 1} / \delta^i = (z^p t^q / \delta)^i = v^i \equiv 1 \pmod b$.
\item The product $\kappa \tau \delta = r^{p+q} \delta^{i+j+1} = \delta^{(p+q+1)(i+j+1)}$ is a square in $K^\times$: indeed, $q$ is odd, so if $p$ is even, then $p + q + 1$ is even, while if $p$ is odd, then $qi - pj = 1$ forces $i$ and $j$ to have opposite parity, making $i + j + 1$ even. (This square property will be decisive in Section~\ref{subsec:unimodular}.)
\end{itemize}

Now adjoin four free variables $a_0, b_1, b_2, b_3$ to $R_x$. Set $(w', z', t') = (w, z, t) + (b_1, b_2, b_3)$ and $c = a + b a_0$. For each integer $l \ge 0$, write $S_l(v) = \sum_{m=0}^{l-1} v^m$ for the geometric sum (so $(v - 1) S_l(v) = v^l - 1$). Define two polynomials in $(w, z, t)$ over $K$:
\[
  J = \frac{z \kappa V}{\delta} S_j(v), \qquad
  H = -\frac{t \kappa V}{\delta} S_{i(p-1)}(v),
\]
and let $J', H'$ be obtained by substituting $(w', z', t')$ for $(w, z, t)$ (using $V = z^p + x^d w$ inside $J$ and $H$). Define a matrix $G = \smallmat{c}{b}{C}{D} \in \SL_2(R_x[a_0, b_1, b_2, b_3])$ and a scalar $h$ by
\begin{align*}
  s &= \frac{z - c^q / \kappa}{b} + J', &
  D &= \frac{c^{p-1} t}{\tau} + b s, \\
  C &= \frac{c D - 1}{b}, &
  h &= \frac{t - \tau D^p}{b}.
\end{align*}
Let us verify that all four divisions by $b$ are exact polynomials. Because $c \equiv a \pmod b$, we have $c^q / \kappa \equiv a^q / \kappa \equiv z \pmod b$, making $s$ polynomial; next $c D \equiv a^p t / \tau \equiv 1 \pmod b$, making $C$ polynomial; finally,
\[
  \tau D^p \equiv \tau \left(\frac{a^{p-1} t}{\tau}\right)^p
  = \frac{a^{p(p-1)} t^p}{\tau^{p-1}}
  = t \left(\frac{a^p t}{\tau}\right)^{p-1}
  \equiv t \pmod b.
\]
Thus $h$ is polynomial as well, and $\det G = cD - bC = 1$.

Conversely, we can recover $R_x[a_0, b_1, b_2, b_3]$ polynomially from $G = \smallmat{c}{b}{C}{D} \in \SL_2$ together with the four free scalars $(h, w', z', t')$:
\begin{enumerate}
\item First recover $t = \tau D^p + b h$.
\item Since $c D = 1 + b C$, we have $c^{p-1} t / \tau \equiv c^{p-1} D^p = (c D)^{p-1} D \equiv D \pmod b$, so $s = (D - c^{p-1} t / \tau)/b$ is an exact polynomial.
\item Next, recover $z = c^q / \kappa + b(s - J')$ (note that $J'$ depends only on the already known scalars $w', z', t'$).
\item Recover $U = \kappa b$, then $V = (z^p t^q - \delta)/U$ (exact because modulo $b$ we have $z^p t^q \equiv (c^q / \kappa)^p (\tau D^p)^q = (\tau^q / \kappa^p) (c D)^{pq} \equiv \tau^q / \kappa^p = \delta$, using $\tau^q = r^{pq} \delta^{qi} = r^{pq} \delta^{pj + 1} = \delta \kappa^p$), and finally $a_0 = (c - a)/b$ (exact because $a = r z^i t^j \equiv r (c^q/\kappa)^i (\tau D^p)^j = (r \tau^j / \kappa^i) c^{qi} D^{pj} = c (c D)^{pj} \equiv c \pmod b$, using $\kappa^i = r^{qi} \delta^{ij} = r^{pj + 1} \delta^{ij} = r \tau^j$).
\item Recover $y, w$ from $U, V$ (over $K = \ZZ[x^{\pm 1}]$) and $b_1, b_2, b_3$ by subtracting $(w, z, t)$ from $(w', z', t')$.
\end{enumerate}
Because both coordinate rings are integral domains (defined by primitive linear equations) and $b$ is nonzero in both, uniqueness of quotients by $b$ guarantees that these forward and backward formulas are mutually inverse $K$-isomorphisms.

What happens on the zero section $a_0 = b_1 = b_2 = b_3 = 0$? There $c = a$, $J' = J$, $H' = H$, and $v - 1 = b \kappa V / \delta$. Since $a^q / \kappa = z v^j$, we get
\[
  s = \frac{z(1 - v^j)}{b} + J = -\frac{z(v - 1) S_j(v)}{b} + \frac{z \kappa V}{\delta} S_j(v) = 0.
\]
Thus $D = a^{p-1} t / \tau$, and since $\tau D^p = t (a^p t / \tau)^{p-1} = t v^{i(p-1)}$, we get
\[
  h = \frac{t\bigl(1 - v^{i(p-1)}\bigr)}{b} = -\frac{t \kappa V}{\delta} S_{i(p-1)}(v) = H.
\]
Replace the first scalar $h$ by the invertible translation
\[
  y' = h - H' + \frac{U - (t')^q}{x^d},
\]
which equals $y$ on the zero section (where $h = H'$ and $t' = t$). Putting everything together, we have constructed a $K$-isomorphism
\[
  R_x[a_0, b_1, b_2, b_3] \simeq K[\SL_2][y', w', z', t']
\]
under which the zero section $a_0 = b_1 = b_2 = b_3 = 0$ evaluates to $(G_0, y, w, z, t)$, where $G_0 \in \SL_2(R_x)$ has first row $(a, b)$.

\subsection{Comparing unimodular rows without taking roots}\label{subsec:unimodular}

Let $\widehat{R} = \varprojlim_{m \ge 1} R / x^m R$, and put $\mathcal{S} = \widehat{R}[1/x]$. On the zero section, our open chart produces the unimodular row $(a, b)$ over $\mathcal{S}$. To reach the target ring $B = \ZZ[W, Y, Z, T]$, we want to transport $(a, b)$ to the row $(z, t / \Lambda)$, which is unimodular over $\mathcal{S}$ because $w t^q + y z^p = -x \Lambda$ and $\Lambda = 1 + x^{d-1} wy$ is a unit in $\widehat{R}$. Crucially, we must show that the transition matrix lies in the image of a polynomial matrix of determinant \emph{identically} $1$ over $K$.

Present $\mathcal{S}$ as a quotient of the polynomial ring $P = K[X_s : s \in \mathcal{S}]$ (mapping each indeterminate $X_s$ to $s$). Let $N_{\mathrm{pol}} \trianglelefteq \SL_2(\mathcal{S})$ be the largest normal subgroup of $\SL_2(\mathcal{S})$ contained in the image of the canonical homomorphism $\SL_2(P) \to \SL_2(\mathcal{S})$, and form the quotient group
\[
  \mathcal{G} = \SL_2(\mathcal{S}) / N_{\mathrm{pol}}.
\]
Let us establish the basic properties of $\mathcal{G}$:
\begin{enumerate}
\item \textbf{Homotopy invariance.} Suppose $M(s) \in \SL_2\bigl(P[1/\Delta, s]\bigr)$ is a polynomial path over a localization of $P$ at an element $\Delta \in P$ that maps to $1$ in $\mathcal{S}$. Then the specialized endpoints $M(0)$ and $M(1)$ define the same class in $\mathcal{G}$. Indeed, multiplying on the left by $M(0)^{-1}$ normalizes $M(0) = I$. To see that the specialization of $M(1)$ lies in $N_{\mathrm{pol}}$, we must show that its conjugate by every matrix $E_0 \in \SL_2(\mathcal{S})$ lifts to $\SL_2(P)$. Lift the entries of $E_0$ to a matrix $E$ over $P$, and put $e = \det(E)$ (which maps to $1$ in $\mathcal{S}$). Because $M(0) = I$, evaluating $M(s)$ at $s = e \Delta^m$ for a sufficiently large integer $m$ clears all powers of $\Delta$ from the positive-degree terms in $s$ and yields a matrix of the form $I + e Z \in \SL_2(P)$ that specializes to $M(1)$. Now set
\[
  \widetilde{M} = I + E Z \adj(E) \in \operatorname{Mat}_2(P).
\]
Because $E \adj(E) = e I$, the matrix $E Z \adj(E)$ has the same trace and determinant as $e Z$ (both can be checked over the fraction field after cancelling $E$), so $\det(\widetilde{M}) = \det(I + e Z) = 1$. Thus $\widetilde{M} \in \SL_2(P)$ lifts $E_0 M(1) E_0^{-1}$, putting $M(1) \in N_{\mathrm{pol}}$.
\item \textbf{Unimodular row classes.} In particular, every elementary matrix $E_{12}(u)$ or $E_{21}(u)$ over $\mathcal{S}$ lies in $N_{\mathrm{pol}}$ (take the path $I + s u e_{ij}$). Given a unimodular row $(u, v)$ over $\mathcal{S}$, two completions of $(u, v)$ to matrices in $\SL_2(\mathcal{S})$ differ on the left by a lower elementary matrix $E_{21}(\lambda)$, so they represent a well-defined element $[u, v] \in \mathcal{G}$. Moreover, every completion lifts to $\SL_2(P[1/\Delta])$ for some $\Delta \mapsto 1$ simply by lifting all four entries to $P$, taking $\Delta$ to be the determinant of the lift, and dividing the bottom row by $\Delta$.
\item \textbf{Unit squares and the involution $\sigma$.} For every unit $u \in \mathcal{S}^\times$, the rotation
\begin{equation}\label{eq:elem-rot}
  E_{12}(u) E_{21}(-u^{-1}) E_{12}(u) = \Mat{0}{u}{-u^{-1}}{0}
\end{equation}
and the diagonal matrix $\diag(u, u^{-1})$ (obtained by multiplying~\eqref{eq:elem-rot} on the right by the inverse of the same matrix at $u = 1$) are products of elementary matrices, hence trivial in $\mathcal{G}$. Multiplying a completion on the left by $\diag(u, u^{-1})$ and on the right by $\diag(u, u^{-1})$ multiplies the first entry by $u^2$ without changing the second entry; thus either entry of $[u, v]$ may be multiplied by a unit square in $\mathcal{S}^\times$ without changing the class in $\mathcal{G}$.

Conjugating $\SL_2(\mathcal{S})$ by $\diag(1, -1)$ preserves $\SL_2(P)$ and therefore induces an automorphism $\sigma$ of $\mathcal{G}$ of order dividing $2$. In terms of row classes, using $\smallmat{0}{1}{-1}{0} \in N_{\mathrm{pol}}$ on the right gives
\[
  [v, u] = [u, -v] = \sigma\bigl([u, v]\bigr).
\]
Furthermore, suppose $u u' \equiv \alpha^2 \pmod v$ for a unit $\alpha \in \mathcal{S}^\times$. Rescaling $u'$ by $\alpha^{-2}$ normalizes $u u' \equiv 1 \pmod v$, so $(u, v)$ completes to $\smallmat{u}{v}{c}{u'}$ for some $c \in \mathcal{S}$. Its inverse $\smallmat{u'}{-v}{-c}{u}$ has first row $(u', -v)$, which gives $[u', v] = \sigma\bigl([u, v]^{-1}\bigr)$. If instead $u u' \equiv -\alpha^2 \pmod v$, then replacing $u'$ by $-u'$ removes $\sigma$ and yields $[u', v] = [u, v]^{-1}$. By interchanging entries via $\sigma$, the same inversion rule holds in the second position.
\end{enumerate}

The key algebraic identity in $\mathcal{G}$ computes powers of an entry without assuming commutativity of $\mathcal{G}$ or taking roots in $\mathcal{S}$.

\begin{lemma}\label{lem:powers}
For every integer $m \ge 1$ and every $g \in \mathcal{G}$, define $\Phi_m(g) = \sigma^{m-1}(g) \cdots \sigma(g) g$. Then for every unimodular row $(u, v)$ over $\mathcal{S}$,
\[
  [u^m, v] = \Phi_m\bigl([u, v]\bigr) = [u, v^m].
\]
\end{lemma}

\begin{proof}
Lift a completion $\smallmat{u}{v}{c}{e} \in \SL_2(\mathcal{S})$ to $\SL_2(P[1/\Delta])$ as above, where $ue - vc = 1$. For each integer $j \ge 1$, form the matrix
\[
  Q_j = \Mat{u^j}{v}{c S_j(ue)}{e^j} \in \SL_2\bigl(P[1/\Delta]\bigr),
\]
whose determinant is $u^j e^j - vc S_j(ue) = u^j e^j - (ue - 1) S_j(ue) = 1$. Clearly $[Q_j] = [u^j, v]$ in $\mathcal{G}$.

For $j \ge 1$, let us compute the class of $Q_{j+1} Q_j^{-1}$. Multiplying $Q_{j+1}$ on the right by $Q_j^{-1} = \smallmat{e^j}{-v}{-c S_j(ue)}{u^j}$ produces a matrix whose first row is $\bigl(u^{j+1} e^j - vc S_j(ue),\, u^j v(1 - u)\bigr)$. Rewriting $u^{j+1} e^j - vc S_j(ue) = u\bigl(1 + vc S_j(ue)\bigr) - vc S_j(ue) = u - vc S_j(ue)(1 - u)$ and $S_j(ue) = 1 + ue S_{j-1}(ue)$ identifies this first row as the specialization at $s = 1$ of the polynomial path of rows
\[
  \Bigl(u - vc\bigl(1 + s u e S_{j-1}(ue)\bigr)(1 - su),\;\; u^j v (1 - su)\Bigr)
\]
over $P[1/\Delta, s]$. Modulo $u$, the first entry equals $-vc = 1 - ue \equiv 1$; modulo either $v$ or $1 - su$, the first entry equals $u$, while $(u, 1 - su)$ and $(u, v)$ are comaximal. Hence this row is unimodular over $P[1/\Delta, s]$ and lifts to a path in $\SL_2(P[1/\Delta, s])$.

By homotopy invariance, its class in $\mathcal{G}$ equals its value at $s = 0$, namely $[u - vc, u^j v]$. Since $u \equiv vc \pmod{u - vc}$, we may reduce the second entry modulo $u - vc$ to $(vc)^j v = v^{j+1} c^j$. Next consider the second homotopy path $(u - s vc,\, v^{j+1} c^j)$, which stays unimodular over $P[1/\Delta, s]$ because $ue \equiv 1 \pmod{vc}$ (making $u$ invertible modulo $v$ and $c$). At $s = 0$, this gives $[u, v^{j+1} c^j]$. Finally, since $vc = ue - 1 \equiv -1 \pmod u$, we have $v^{j+1} c^j \equiv (-1)^j v \pmod u$, which lies in the class $[u, (-1)^j v] = \sigma^j([u, v])$.

Therefore $[Q_{j+1}] = \sigma^j([u, v]) [Q_j]$ for every $j \ge 1$. Induction from $[Q_1] = [u, v]$ establishes $[u^m, v] = \Phi_m([u, v])$. Applying $\sigma$ to both sides and using $\sigma(\Phi_m(g)) = \Phi_m(\sigma(g))$ (since $\sigma^2 = \mathrm{id}$) gives $[v, u^m] = \Phi_m([v, u])$, proving the second equality as well.
\end{proof}

We now apply Lemma~\ref{lem:powers} to compare $g = [a, b]$ and $h = [z, t / \Lambda]$ in $\mathcal{G}$:
\begin{itemize}
\item \textbf{Comparing $q$th powers.} Using $a^q = \kappa z v^j \equiv \kappa z \pmod b$ and $b = U/\kappa$, we have
\[
  \Phi_q(g) = [a^q, b] = [\kappa z, U/\kappa] = [z, U],
\]
because multiplying the first entry by $\kappa^{-1}$ and the second by $\kappa$ is achieved by right multiplication by $\diag(\kappa^{-1}, \kappa) \in N_{\mathrm{pol}}$. Next, direct expansion gives
\[
  U \Lambda - t^q = (t^q + x^d y)(1 + x^{d-1} wy) - t^q = x^{d-1} y(x + w t^q + w y x^d) = -x^{d-1} y^2 z^p \equiv 0 \pmod{z}.
\]
Thus $U \equiv t^q / \Lambda \pmod z$. Because $q$ is odd, $\Lambda^{q-1}$ is a unit square in $\mathcal{S}^\times$, so
\[
  \Phi_q(g) = [z, U] = [z, t^q / \Lambda] = [z, t^q / \Lambda^q] = \Phi_q(h).
\]
\item \textbf{Comparing $p$th powers.} Put $v_0 = t / \tau$. From Section~\ref{subsec:open-chart}, $v_0 a^p = t a^p / \tau \equiv 1 \pmod b$, so the inversion rule gives $\Phi_p(g) = [a^p, b] = \sigma([v_0, b]^{-1})$. Now compute $U z^p$ modulo $t$: since $UV = z^p t^q - \delta$ and $V = z^p + x^d w$, we have $U z^p \equiv -\delta - x^d w U \equiv -\delta - x^{2d} w y = -\delta \Lambda \pmod t$. Dividing by $\kappa$ gives
\[
  b \cdot \frac{\tau z^p}{\Lambda} = \frac{U z^p \tau}{\kappa \Lambda} \equiv -\frac{\tau \delta}{\kappa} = -\frac{\kappa \tau \delta}{\kappa^2} \pmod{v_0}.
\]
Because $\kappa \tau \delta$ is a square in $K^\times$ (as verified in Section~\ref{subsec:open-chart}), $-\tau \delta / \kappa$ is a \emph{negative} unit square in $\mathcal{S}^\times$. By the negative-square inversion rule in the second position, $[v_0, b]^{-1} = [v_0, \tau z^p / \Lambda]$. Multiplying the first entry by $\tau$ and the second by $\tau^{-1}$ (via $\diag(\tau, \tau^{-1}) \in N_{\mathrm{pol}}$), and multiplying the first entry by $\Lambda^{-1}$ and the second by $\Lambda$ (via $\diag(\Lambda^{-1}, \Lambda) \in N_{\mathrm{pol}}$), yields
\[
  \Phi_p(g) = \sigma\bigl([v_0, \tau z^p / \Lambda]\bigr) = \sigma\bigl([t / \Lambda, z^p]\bigr) = [z^p, t / \Lambda] = \Phi_p(h).
\]
\end{itemize}

To deduce $g = h$ from $\Phi_p(g) = \Phi_p(h)$ and $\Phi_q(g) = \Phi_q(h)$, form the semidirect product $\mathcal{G} \rtimes \{1, \epsilon\}$ where $\epsilon^2 = 1$ and $\epsilon g \epsilon = \sigma(g)$. In this group, an immediate induction gives $(\epsilon g)^m = \epsilon^m \Phi_m(g)$ for every $m \ge 1$. Hence $(\epsilon g)^q = (\epsilon h)^q$ and $(\epsilon g)^p = (\epsilon h)^p$. Because $qi - pj = 1$, we obtain
\[
  \epsilon g = (\epsilon g)^{qi} \bigl((\epsilon g)^{pj}\bigr)^{-1}
             = (\epsilon h)^{qi} \bigl((\epsilon h)^{pj}\bigr)^{-1}
             = \epsilon h,
\]
even though $\mathcal{G}$ need not be abelian. Cancelling $\epsilon$ gives $g = h$, that is, $[a, b] = [z, t / \Lambda]$ in $\mathcal{G}$.

\subsection{Proof of Theorem~\ref{thm:fourfold}}\label{subsec:fourfold-proof}

\begin{proof}[Proof of Theorem~\ref{thm:fourfold}]
Choose a completion $G_* \in \SL_2(\mathcal{S})$ of the unimodular row $(z, t / \Lambda)$ over $\mathcal{S} = \widehat{R}[1/x]$. Because $[G_0] = [a, b] = [z, t / \Lambda] = [G_*]$ in $\mathcal{G}$, the matrix $G_0^{-1} G_*$ belongs to $N_{\mathrm{pol}}$ and therefore lifts to a matrix $M_{\mathrm{pol}} \in \SL_2(P)$, which involves only finitely many indeterminates $X_{s_1}, \ldots, X_{s_m}$ of $P$.

Because $R_x$ is dense in $\mathcal{S} = \widehat{R}[1/x]$ (by truncating power series in $x$) and $R_x = K[y, w, z, t]$, we can approximate each value $s_1, \ldots, s_m \in \mathcal{S}$ to arbitrarily high $x$-adic precision by polynomials in $(y, w, z, t)$ over $K$. Substituting those polynomials into $M_{\mathrm{pol}}$ produces a matrix $Q_{\mathrm{pol}}(y', w', z', t')$ in four independent variables over $K$, of determinant \emph{identically} $1$, whose value on the zero section $(y, w, z, t)$ is arbitrarily close to $G_0^{-1} G_*$ in the $x$-adic topology on $\mathcal{S}$.

Start with the open chart $R_x[a_0, b_1, b_2, b_3] \simeq K[\SL_2][y', w', z', t']$ of Section~\ref{subsec:open-chart}. Right multiplication of $G$ by $Q_{\mathrm{pol}}(y', w', z', t')$ is a $K$-automorphism (its inverse is right multiplication by the classical adjugate of $Q_{\mathrm{pol}}$), sending the zero section $(G_0, y, w, z, t)$ to a matrix $G_1$ arbitrarily close to $G_*$, while keeping $(y', w', z', t') = (y, w, z, t)$ on the section.

Write the new matrix as $G_1 = \smallmat{Z}{T}{C_1}{D_1} \in \SL_2$. Keeping $y', w', z'$ unchanged and using $t'$ as a translation parameter, we pass to a chart targeting $B^{[4]}$ over $K$. Choose a large integer $N \ge 1$ (to be fixed shortly), and put
\[
  \Lambda' = 1 + x^{d-1} w' y', \qquad
  w_1 = w' (\Lambda')^{q-1}, \qquad
  y_1 = y' \sum_{m=0}^{N-1} (1 - \Lambda')^m.
\]
Expanding $(Z D_1 - T C_1)^{p+q-1} = 1$ by the binomial theorem and collecting terms with $T$-exponent at least $q$ versus $Z$-exponent at least $p$ gives polynomials $A_0, B_0$ in the entries of $G_1$ satisfying
\[
  A_0 T^q + B_0 Z^p = 1.
\]
Now define the error $E_0 = x + w_1 T^q + y_1 Z^p$, and set
\[
  (W, Y) = (w_1, y_1) - E_0 (A_0, B_0) + x t' (Z^p, -T^q).
\]
Direct substitution verifies $x + W T^q + Y Z^p = E_0 - E_0(A_0 T^q + B_0 Z^p) = 0$, so $(W, Y, Z, T)$ satisfies the exact defining relation of $B = \ZZ[W, Y, Z, T]$ over $K = \ZZ[x^{\pm 1}]$.

How do we complete $(W, Y, Z, T)$ with four free coordinates $(y', w', z', \lambda')$ over $K$? Notice that both the lower row $(C_1, D_1)$ of $G_1$ and the row $(W T^{q-1} / x,\, -Y Z^{p-1} / x)$ complete the same unimodular row $(Z, T)$ to a matrix of determinant $1$ (since $Z(-Y Z^{p-1}/x) - T(W T^{q-1}/x) = -(W T^q + Y Z^p)/x = 1$). Consequently, their difference is a unique scalar multiple $\lambda' (Z, T)$ of the first row. Let us check that $(W, Y, Z, T; y', w', z', \lambda')$ is a $K$-isomorphism from $K[\SL_2][y', w', z', t']$ onto $B[1/x][y', w', z', \lambda']$:
\begin{enumerate}
\item From $(W, Y, Z, T)$ and $\lambda'$, recover the lower row $(C_1, D_1) = (W T^{q-1}/x, -Y Z^{p-1}/x) + \lambda'(Z, T)$, restoring the entire matrix $G_1 \in \SL_2$ and hence $A_0, B_0$.
\item From $(y', w')$, compute $\Lambda', w_1, y_1$, and $E_0 = x + w_1 T^q + y_1 Z^p$.
\item Observe the elementary identity: whenever $a_1 u_1 + b_1 v_1 = 1$, every solution of $c_1 u_1 + d_1 v_1 = 0$ satisfies $(c_1, d_1) = (b_1 c_1 - a_1 d_1)(v_1, -u_1)$. Applying this to $A_0 T^q + B_0 Z^p = 1$ and the difference $(W - w_1, Y - y_1) + E_0(A_0, B_0) = x t'(Z^p, -T^q)$ recovers $x t'$, and hence $t'$ over $K$, polynomially.
\end{enumerate}

Finally, evaluate $(W, Y, Z, T)$ on the zero section when $G_1 = G_*$, where $(Z, T) = (z, t / \Lambda)$ and $(y', w', z', t') = (y, w, z, t)$. There $\Lambda' = \Lambda \equiv 1 \pmod x$, so $w_1 = w \Lambda^{q-1}$ and $y_1 = y / \Lambda + O(x^N)$ in $\widehat{R}$. Therefore
\[
  E_0 = x + w \Lambda^{q-1} \frac{t^q}{\Lambda^q} + \left(\frac{y}{\Lambda} + O(x^N)\right) z^p
      = x + \frac{w t^q + y z^p}{\Lambda} + O(x^N)
      = O(x^N),
\]
because $w t^q + y z^p = -x \Lambda$. Choose $N$ strictly larger than the pole orders in $x$ of both $A_0$ and $B_0$ evaluated at $G_*$. Then at $G_*$ on the zero section, $E_0(A_0, B_0) \in x \widehat{R}^2$, while $w_1 \equiv w$, $y_1 \equiv y$, $Z = z$, and $T = t / \Lambda \equiv t$ modulo $x \widehat{R}$.

Because these fixed polynomials are continuous in the $x$-adic topology on $\mathcal{S}$, choosing $Q_{\mathrm{pol}}$ so that $G_1$ approximates $G_*$ closely enough ensures that on the zero section of $R_x[a_0, b_1, b_2, b_3]$, the four images $(W, Y, Z, T)$ still lie in $(w, y, z, t) + x \widehat{R}^4$. By~\cite[Lemma~2.3]{Russell}, they already lie in $R$ and reduce modulo $xR$ to $(w, y, z, t)$. Since $B / xB$ and $R / xR$ share the identical defining relation $w t^q + y z^p = 0$, the induced map $B / xB \to R / xR$ is an isomorphism. Applying the extension criterion~\cite[Corollary~2.5]{Russell} over the principal ideal domain $\ZZ$ yields the desired $\ZZ[x]$-algebra isomorphism $B^{[4]} \simeq R^{[4]}$ identifying $(W, Y, Z, T)$ with $(w, y, z, t)$ modulo $x R^{[4]}$.

Base-changing to $\CC$ and taking products with $\A^{n-8}_{\CC}$ for $n \ge 8$ gives $\Spec(R \otimes_{\ZZ} \CC) \times \A^{n-4}_{\CC} \simeq \A^n_{\CC}$. Together with Section~\ref{subsec:fourfold-weights}, this completes the proof of Theorem~\ref{thm:fourfold}.
\end{proof}

\subsection{Isomorphic divisors with stably nonisomorphic complements}\label{subsec:complements}

Let $X_R = \Spec(R \otimes_{\ZZ} \CC)$ denote the complex fourfold of Theorem~\ref{thm:fourfold}. Consider the regular function $V = z^p + w x^d$ on $X_R$, and compare it with the polynomial
\[
  J_0 = z^p + (-1)^d w^{d+1} t^{qd} \quad \text{on } \A^4_{y, w, z, t}.
\]
The hypersurfaces $\{V = 0\} \subset X_R$ and $\{J_0 = 0\} \subset \A^4_{y, w, z, t}$ are isomorphic as schemes: on $X_R$, the defining equation reads $x = -w t^q - y V$, so modulo $V$ we eliminate $x = -w t^q$, transforming $z^p + w x^d = 0$ identically into $J_0 = 0$. Nevertheless, their complements are separated by a strong dominance obstruction that survives arbitrary stabilization.

\begin{theorem}\label{thm:nodominance}
For all integers $a, b \ge 0$, there exists no dominant morphism
\[
  \{V \ne 0\}_{X_R} \times \A^a_{\CC} \longrightarrow \{J_0 \ne 0\}_{\A^4_{\CC}} \times \A^b_{\CC}.
\]
In particular, after taking products with $\A^4_{\CC}$ via Theorem~\ref{thm:fourfold}, the two divisors $\{V = 0\} \times \A^4_{\CC}$ and $\{J_0 = 0\} \times \A^4_{\CC}$ provide two embeddings of the same hypersurface into $\A^8_{\CC}$ whose complements remain nonisomorphic after taking products with $\A^m_{\CC}$ for every $m \ge 0$.
\end{theorem}

\begin{proof}
On the open subset $\{V \ne 0\} \subseteq X_R$, eliminate $y = -(x + w t^q)/V$. Restricting further to the dense open set $\{x V \ne 0\}$, we may also eliminate $w = (V - z^p)/x^d$, leaving independent coordinates $x, V \in \G$, $z, t \in \A^1$, and the $a$ free coordinates of $\A^a_{\CC}$. Thus every fibre of the projection $\{x V \ne 0\} \times \A^a_{\CC} \to \G^2$ (with coordinates $x, V$) is an affine space $\A^{2+a}_{\CC}$.

Suppose for contradiction that $\varphi : \{V \ne 0\}_{X_R} \times \A^a_{\CC} \to \{J_0 \ne 0\}_{\A^4_{\CC}} \times \A^b_{\CC}$ is dominant. Let $L \simeq \A^1_{\CC}$ be an affine line contained in a fibre over a fixed $(x, V) \in \G^2$, passing through a point at which both target functions $w \circ \varphi$ and $t \circ \varphi$ are nonzero. Write $W_L, Z_L, T_L \in \CC[s]$ for the polynomial restrictions of $w \circ \varphi$, $z \circ \varphi$, and $t \circ \varphi$ to $L$. Because $J_0$ is invertible on the target, its pullback $J_0 \circ \varphi$ is a nonvanishing polynomial on $L \simeq \A^1_{\CC}$, hence a nonzero constant $c_0 \in \CC^\times$:
\[
  Z_L^p - c_0 = (-1)^{d+1} W_L^{d+1} T_L^{qd}.
\]
Suppose $h = \deg(Z_L) > 0$. Because $c_0 \ne 0$, the polynomial $Z_L^p - c_0$ has $ph$ roots counted with multiplicity, and since $d + 1 \ge 3$ and $qd \ge 4$, every root of the right-hand side has multiplicity at least $2$. At each such root, $Z_L$ is nonzero (as $Z_L^p = c_0 \ne 0$), so the multiplicity of that root in $Z_L^p - c_0$ equals one plus its multiplicity in the derivative $Z_L'$ (because $(Z_L^p)' = p Z_L^{p-1} Z_L'$). If a root has multiplicity $m \ge 2$, then $m - 1 \ge m / 2$. Summing over all roots shows that $Z_L'$ has at least $ph / 2 \ge h$ roots counted with multiplicity (since $p \ge 2$). Yet $\deg(Z_L') = h - 1$, a contradiction. Therefore $Z_L$ is constant. The right-hand side $(-1)^{d+1} W_L^{d+1} T_L^{qd}$ is then constant as well, and it is nonzero at our chosen point on $L$, so both $W_L$ and $T_L$ are also constant on $L$.

Because $\varphi$ is dominant, the open locus where $w \circ \varphi \ne 0$ and $t \circ \varphi \ne 0$ meets a dense set of fibres over $\G^2$. Joining such a point in a fibre to every other point of the same fibre by an affine line shows that $w \circ \varphi$, $z \circ \varphi$, and $t \circ \varphi$ are constant on every fibre in that dense set. Writing these three regular functions as polynomials in the fibre coordinates $(z, t, \A^a)$ with coefficients in $\CC[x^{\pm 1}, V^{\pm 1}]$, we see that the coefficients of all nonconstant monomials vanish on a dense subset of $\G^2$, and hence vanish identically. Consequently, the three algebraically independent target coordinate functions $w \circ \varphi$, $z \circ \varphi$, and $t \circ \varphi$ all lie in the two-variable rational function field $\CC(x, V)$, contradicting dominance. The final assertion follows immediately from Theorem~\ref{thm:fourfold}.
\end{proof}

\subsection{A polynomial retract of \texorpdfstring{$\A^4$}{A4} without Laurent denominators}\label{subsec:retract}

Another consequence of Theorem~\ref{thm:fourfold} (which holds over $\ZZ$) is an explicit family of non-$\A^3$ hypersurfaces that are polynomial retracts of $\A^4$.

\begin{corollary}\label{cor:retract}
Let $p, q \ge 2$ be coprime integers and let $d \ge 2$. Over every commutative ring $k_0$ in which $pq$ is invertible, the hypersurface defined by
\[
  f = x + u x^d + z^p + t^q = 0
\]
is a polynomial retract of $\A^4_{k_0}$. Over a field of characteristic zero, this hypersurface is not isomorphic to $\A^3$ by~\cite[Theorem~2.1]{IV}.
\end{corollary}

\begin{proof}
Write $g = x_0 + w t_0^q + y z_0^p + w y x_0^d \in k_0[x_0, y, w, z_0, t_0]$. By Theorem~\ref{thm:fourfold} (after base change from $\ZZ$ to $k_0$), the quotient ring $k_0[x_0, y, w, z_0, t_0]/(g)$ is a retract of a polynomial ring (adjoin four variables to obtain a polynomial ring $B^{[4]} \otimes k_0$, then send the four variables back to zero). Lifting the images of the five variables from the quotient back into $k_0[x_0, y, w, z_0, t_0]$ yields a $k_0$-algebra endomorphism $\rho$ of $k_0[x_0, y, w, z_0, t_0]$ such that $\rho(g) = 0$ and $\rho(v) \equiv v \pmod g$ for every variable $v$.

To transfer this retraction from $g$ to $f$, choose positive integers $\alpha, \beta$ with $q \beta - p \alpha = 1$, and consider the Laurent substitution
\[
  \varphi : k_0[x_0, y, w, z_0, t_0] \longrightarrow k_0[x, u^{\pm 1}, z, t], \qquad
  (x_0, y, w, z_0, t_0) \longmapsto (x,\, u^{-p\alpha},\, u^{q\beta},\, z u^{\alpha},\, t u^{-\beta}).
\]
Direct substitution gives $\varphi(g) = x + u^{q\beta - q\beta} t^q + u^{-p\alpha + p\alpha} z^p + u^{q\beta - p\alpha} x^d = f$.

We need a \emph{polynomial} homomorphism $\theta : k_0[x, u, z, t] \to k_0[x_0, y, w, z_0, t_0]$ that lifts back across $\varphi$ and sends $f$ into the ideal $(g)$. Because $\gcd(p, q) = 1$, choose a positive integer $r_0$ satisfying $r_0 \equiv -1 \pmod p$ and $r_0 \equiv 1 \pmod q$. Put $m_1 = r_0 q \beta$ and $m_2 = r_0 p \alpha$, and set
\[
  A_1 = y^{m_1} w^{m_2}, \qquad P_1 = A_1 x_0.
\]
Observe that $A_1 y = y^{m_1 + 1} w^{m_2}$ has both exponents divisible by $p$ (since $q \beta \equiv 1 \pmod p$ implies $m_1 + 1 \equiv r_0 + 1 \equiv 0 \pmod p$), and similarly $A_1 w = y^{m_1} w^{m_2 + 1}$ has both exponents divisible by $q$ (since $p \alpha \equiv -1 \pmod q$ implies $m_2 + 1 \equiv -r_0 + 1 \equiv 0 \pmod q$). Thus there exist monomials $B_1, C_1 \in k_0[y, w]$ with
\[
  B_1^p = A_1 y, \qquad C_1^q = A_1 w.
\]
Under $\varphi$, we have $\varphi(A_1) = u^{-p\alpha m_1 + q\beta m_2} = u^0 = 1$, so $\varphi(B_1) = u^{-\alpha}$ and $\varphi(C_1) = u^{\beta}$.

Put $e_1 = d - 1$ and $H_1 = wy(x_0^{e_1} - P_1^{e_1}) = wy x_0^{e_1}(1 - A_1^{e_1})$. Every monomial in $H_1$ has strictly positive exponents in $y$, $w$, and $x_0$, so a sufficiently high power of $H_1$ is divisible by $P_1^{e_1} = y^{e_1 m_1} w^{e_1 m_2} x_0^{e_1}$. Starting with $L_0 = 1$ and iterating $L_{j+1} = L_j - \bigl((1 + H_1) L_j^{pq} - 1\bigr)/(pq)$ (permissible because $pq \in k_0^\times$), each step increases the divisibility of $(1 + H_1) L_j^{pq} - 1$ by one power of $H_1$ via the binomial theorem. Stopping once $(1 + H_1) L^{pq} - 1$ is divisible by $P_1^{e_1}$ yields polynomials $L, U_1 \in k_0[x_0, y, w]$ such that
\[
  (1 + wy x_0^{e_1}) L^{pq} = (1 + H_1) L^{pq} + wy P_1^{e_1} L^{pq} = 1 + P_1^{e_1} U_1.
\]
Define $\theta : k_0[x, u, z, t] \to k_0[x_0, y, w, z_0, t_0]$ by
\[
  \theta(x, u, z, t) = (P_1,\; U_1,\; B_1 z_0 L^q,\; C_1 t_0 L^p).
\]
Direct expansion gives
\[
  \theta(f) = P_1(1 + P_1^{e_1} U_1) + B_1^p z_0^p L^{pq} + C_1^q t_0^q L^{pq}
            = A_1 L^{pq}\bigl(x_0(1 + wy x_0^{e_1}) + y z_0^p + w t_0^q\bigr)
            = A_1 L^{pq} g.
\]
Moreover, $\varphi(H_1) = 0$ (since $\varphi(A_1) = 1$), so $\varphi(L) = 1$, and applying $\varphi$ to $(1 + wy x_0^{e_1}) L^{pq} = 1 + P_1^{e_1} U_1$ yields $1 + u x^{e_1} = 1 + x^{e_1} \varphi(U_1)$; cancelling $x^{e_1}$ gives $\varphi(U_1) = u$. Thus $\varphi \circ \theta$ is simply the inclusion $k_0[x, u, z, t] \hookrightarrow k_0[x, u^{\pm 1}, z, t]$.

Now form the composite $\psi_0 = \varphi \circ \rho \circ \theta : k_0[x, u, z, t] \to k_0[x, u^{\pm 1}, z, t]$. It satisfies $\psi_0(f) = \varphi(\rho(A_1 L^{pq} g)) = 0$, and because $\rho \equiv \mathrm{id} \pmod g$, there exists a common exponent $s_0 \ge 0$ such that for each generator $v \in \{x, u, z, t\}$,
\[
  \psi_0(v) = v + f u^{-s_0} Q_v
\]
for some polynomial $Q_v \in k_0[x, u, z, t]$. To clear the denominator $u^{s_0}$ without introducing new poles, consider the endomorphism $\tau$ of $k_0[x, u^{\pm 1}, z, t]$ sending $x \mapsto x - f$ and fixing $u, z, t$. Observe what $\tau$ does to $f$:
\[
  \tau(f) = (x - f) + u(x - f)^d + z^p + t^q = u\bigl((x - f)^d - x^d\bigr) \in u f \cdot k_0[x, u, z, t].
\]
Each application of $\tau$ multiplies $f$ by a polynomial multiple of $u$, while fixing $u, z, t$ and fixing $x$ modulo $f$. After $s_0$ iterations, $\tau^{s_0}(f)$ lies in $u^{s_0} f \cdot k_0[x, u, z, t]$. Follow $\psi_0$ with $\tau^{s_0}$, forming the composite $\psi = \tau^{s_0} \circ \psi_0$. For each generator $v \in \{x, u, z, t\}$, we obtain
\[
  \psi(v) = \tau^{s_0}(v) + \tau^{s_0}(f)\, u^{-s_0}\, \tau^{s_0}(Q_v),
\]
so every factor $u^{-s_0}$ cancels against the factor $u^{s_0}$ in $\tau^{s_0}(f)$. Thus $\psi$ lands entirely inside $k_0[x, u, z, t]$, satisfies $\psi(f) = \tau^{s_0}(\psi_0(f)) = 0$, and satisfies $\psi(v) \equiv \tau^{s_0}(v) \equiv v \pmod f$ for every variable $v \in \{x, u, z, t\}$. Therefore $\psi$ induces a polynomial retraction of $k_0[x, u, z, t]$ onto $k_0[x, u, z, t]/(f)$.
\end{proof}

\clearpage
\appendix
\renewcommand{\thesection}{A.\arabic{section}}
\renewcommand{\theHsection}{app.\arabic{section}}
\pdfbookmark[0]{Appendix. Obstructions and factorizations with three arguments}{appendix-start}
{\noindent\color{ink}\large\bfseries Appendix. Obstructions and factorizations with three arguments\par\nobreak\vspace{3pt}\hrule height .55pt\nobreak}

\section{Problem statement and main obstruction theorems}\label{app:intro}

In the proof of Theorem~\ref{thm:fourfold}, we stabilized the fourfold $\Spec R$ by adjoining \emph{four} free variables, because our transition matrix $Q_{\mathrm{pol}} \in \SL_2$ was evaluated on four independent arguments $(y', w', z', t')$. A natural question arises: can we sharpen the stabilization to \emph{three} added variables by replacing the four-argument matrix correction with a matrix (or pair of matrices) depending only on $z$, $t$, and a single third function $H$?

This appendix gives a detailed answer. Over the punctured line $x \ne 0$, a single extra variable already gives an open chart (and three free variables yield a chart with a prescribed section, Section~\ref{app:chart}); the real difficulty lies in controlling the residue along the special fibre $x = 0$. Our main findings split sharply into two regimes:
\begin{itemize}
\item \textbf{Fixed triple of arguments (obstructions).} If we restrict to $\SL_2$-matrices over $K[H, z, t]$ for a single fixed function $H$, then a right-sided correction is \emph{never} possible (Theorem~\ref{thm:app-right}, proved in Section~\ref{app:right-proof}), and a two-sided correction with high precision modulo $x^d$ is ruled out for a broad class of functions $H$ (Theorem~\ref{thm:app-both}, proved in Section~\ref{app:both-proof}).
\item \textbf{Varying triples of arguments (positive factorization).} In characteristic zero with $p, q$ coprime, if we allow the argument triple to change by shears fixing $V$, then the group generated by $\SL_2$-matrices over these triples contains every conjugate of the elementary group $\EE_2(A)$ by an integer power of $G$ (Theorem~\ref{thm:app-conjugates}, Section~\ref{app:triples}). However, as explicit examples in Sections~\ref{subsec:app-steps} and~\ref{subsec:app-poles} demonstrate, section-level matrix operations need not lift to automorphisms of the product, and telescoping factorizations can suffer from unbounded pole orders.
\end{itemize}
We emphasize honestly that none of the obstructions proved in this appendix establishes a lower bound for the minimal number of variables needed to stabilize $\Spec R$ into an affine space; rather, they delineate the precise limits of three-argument matrix corrections built on the chart matrix $G$.

\subsection*{Standing notation for the appendix}
Throughout Appendix~A, let $k$ be a field (arbitrary unless explicitly restricted to characteristic zero) and let $p, q, d \ge 2$ be integers (not assumed coprime unless stated explicitly). Base-changing the ring $R$ of Section~\ref{sec:fourfold} to $k$, set
\[
  R = k[x, y, w, z, t]/(x + w t^q + y z^p + w y x^d), \qquad
  B = k[W, Y, Z, T] \quad (\text{with } x = -W T^q - Y Z^p).
\]
As before, $R$ is an integral domain because the defining polynomial is linear in $y$ with coefficient $z^p + w x^d$ coprime to $x + w t^q$. Write
\[
  K = k[x^{\pm 1}], \qquad
  A = R[1/x], \qquad
  U = t^q + x^d y, \qquad
  V = z^p + x^d w, \qquad
  \delta = x^{d+1}.
\]
Because $x^d$ is invertible in $K$ and $UV - z^p t^q + \delta = x^d(x + w t^q + y z^p + w y x^d)$, we have the presentation
\begin{equation}\label{eq:app-open}
  A = K[U, V, z, t] / (UV - z^p t^q + \delta).
\end{equation}
We will repeatedly use a standard Noetherian property: in a Noetherian integral domain $\mathcal{R}$, every nonzero nonunit $\pi \in \mathcal{R}$ satisfies $\bigcap_{r \ge 1} \pi^r \mathcal{R} = 0$ (otherwise repeated division of a nonzero element in the intersection would produce a strictly ascending chain of principal ideals), so every nonzero element of $\mathcal{R}$ has a well-defined finite $\pi$-adic order.

Fix integers $1 \le i < p$ and $1 \le j < q$, and define the monomials and invertible scales
\[
  m = z^i t^j, \qquad n = z^{p-i} t^{q-j}, \qquad r, \rho \in K^\times.
\]
Since $mn = z^p t^q = UV + \delta$, the matrix
\begin{equation}\label{eq:app-G}
  G = \Mat{r m}{\rho U}{V / (\rho \delta)}{n / (r \delta)}
\end{equation}
belongs to $\SL_2(A)$. Notice that when $qi = pj + 1$ and $r, \rho$ are chosen as in Section~\ref{subsec:open-chart}, the first row of $G$ coincides with the source row $(a, b)$ of Section~\ref{subsec:open-chart}; two completions of the same first row differ only by a lower elementary factor on the left.

For a function $H \in A$, denote by $S_H = K[H, z, t] \subseteq A$ the $K$-subalgebra generated by $H, z, t$. Write $R_0 = R / (x)$ for the coordinate ring of the special fibre, and use a bar (as in $\bar{f}$) for reduction in $R_0$. To allow a simple pole in $x$ along the lower row of a matrix, we multiply that row by $x$ via $\diag(1, x)$.

\begin{theorem}\label{thm:app-right}
For every $H \in A$ and every matrix $P_* \in \SL_2(S_H)$, write
\[
  \diag(1, x)\, G P_* = \Mat{Z}{T}{c}{e}.
\]
It is impossible that all four entries $Z, T, c, e$ belong to $R$ and simultaneously satisfy the ideal equality
\begin{equation}\label{eq:app-ideal}
  (\bar{Z}, \bar{T}) = (z, t) \quad \text{in } R_0.
\end{equation}
\end{theorem}

Condition~\eqref{eq:app-ideal} covers the congruence $Z \equiv z$, $T \equiv t \pmod x$, and more generally every automorphism of the special fibre $R_0$: indeed, the partial derivatives of $w t^q + y z^p$ with respect to $w$ and $y$ are $t^q$ and $z^p$, while all partial derivatives vanish on $z = t = 0$, so $(z, t)$ defines the reduced singular locus of $\Spec R_0$. Observe also that Theorem~\ref{thm:app-right} requires neither coprimality of $p$ and $q$ nor a B\'ezout relation between $i$ and $j$, and it automatically rules out repeated right factors over the same triple $(H, z, t)$.

To state the two-sided obstruction, embed $R_0 = k[y, w, z, t]/(w t^q + y z^p)$ into the polynomial ring $k[z, t, s]$ by setting $w = z^p s$ and $y = -t^q s$ (justified in Section~\ref{app:normal}). Notice that replacing $H$ by $x^a H + b$ for $a \in \ZZ$ and $b \in K[z, t]$ leaves the subalgebra $S_H = K[H, z, t]$ unchanged.

\begin{theorem}\label{thm:app-both}
Let $H \in A$, let $P_*, Q_* \in \SL_2(S_H)$, and put
\[
  E = \diag(1, x)\, Q_* G P_* = \Mat{Z}{T}{c}{e}.
\]
The accuracy conditions
\begin{equation}\label{eq:app-strong}
  Z - z,\; T - t \in x^d R, \qquad c, e \in R
\end{equation}
are impossible whenever, after an allowed replacement $H \mapsto x^a H + b$ ($a \in \ZZ$, $b \in K[z, t]$), at least one of the following holds:
\begin{enumerate}
\item $H \in R$ and $\deg_s(\bar{H}) \ge 3$;
\item $H \in R$ and the restriction $H_0 = H|_{x = z = t = 0} \in k[y, w]$ is neither affine linear in $y$ alone nor affine linear in $w$ alone (where constants count as affine linear).
\end{enumerate}
\end{theorem}

Examples excluded by case~(2) include $w + \kappa y$ ($\kappa \in k^\times$), $yw$, and $y^2$. The proof of case~(2) compares two points on a curve with $x, z, t$ fixed, using divided differences to detect even powers whose formal derivative vanishes in positive characteristic; the same test yields weighted restrictions on the leading terms of $\bar{H}$ in Section~\ref{subsec:app-weighted}.

\section{A three-variable open chart and an extension criterion}\label{app:chart}

In Sections~\ref{app:chart} and~\ref{app:triples}, assume that $p$ and $q$ are coprime and choose $1 \le i < p$, $1 \le j < q$ satisfying $qi = pj + 1$. Keep arbitrary invertible scales $r, \rho \in K^\times$, and put
\[
  \kappa = r^q \delta^j, \qquad
  \tau = r^p \delta^i, \qquad
  b = \rho U, \qquad
  S_l(v) = \sum_{m_1=0}^{l-1} v^{m_1} \quad (l \ge 0).
\]
Notice that the source chart of Section~\ref{subsec:open-chart} already works with a single free variable $a_0$ (setting $J' = 0$ and scaling $b = \rho U$), and the target chart in the proof of Theorem~\ref{thm:fourfold} works with a single free scalar (setting $w_1 = y_1 = 0$). Adding two more free variables lets us prescribe the zero section explicitly.

\begin{proposition}\label{prop:app-chart}
There exists a $K$-algebra isomorphism corresponding to a $K$-isomorphism of schemes
\[
  \Spec A[a_0, b_1, b_2] \longrightarrow \SL_{2,K} \times_K \A^3_K
\]
whose value on the zero section $a_0 = b_1 = b_2 = 0$ is $(G, z, t, 0)$.
\end{proposition}

\begin{proof}
Set $\zeta = z + b_1$ and $V' = V + b_2$, and define
\[
  v' = \frac{\zeta^p t^q}{\delta}, \qquad
  n' = \zeta^{p-i} t^{q-j}, \qquad
  J = \frac{V'}{\rho \delta}\left(\zeta S_j(v') - \frac{n'}{r \delta} S_{i-1}(v')\right).
\]
In terms of $a_0, b_1, b_2$, construct the matrix $G' = \smallmat{a}{b}{C}{D} \in \SL_2$ and an auxiliary scalar $h$ by
\begin{align*}
  a &= r m + a_0 U, &
  f &= \frac{a^{p-1} t}{\tau}, &
  s &= \frac{z - a^q / \kappa}{b} + J, \\
  C &= \frac{af - 1}{b} + sa, &
  D &= f + sb, &
  h &= \frac{t - \tau D^p}{b}.
\end{align*}
Then $\det G' = aD - bC = af + sab - (af - 1 + sab) = 1$. Define the three scalar coordinates by
\[
  \zeta, \qquad
  \theta = t + V' - \rho \delta C, \qquad
  h' = h + \theta C\, S_{p-i}\!\left(\frac{\zeta^p \theta^q}{\delta}\right).
\]

To invert this map from $(G', \zeta, \theta, h')$, notice the exact recovery order (critical because $J$ uses the original $t$):
\begin{enumerate}
\item First recover $h = h' - \theta C S_{p-i}(\zeta^p \theta^q / \delta)$, then $t = \tau D^p + bh$, then $V' = \theta - t + \rho \delta C$. Now $\zeta, t, V'$ are all known, so $J$ is known.
\item From $aD = 1 + bC$, we have $a^p t / \tau \equiv a^p D^p = (aD)^p \equiv 1 \pmod b$, and expanding $f = a^{p-1} t / \tau = a^{p-1} D^p + a^{p-1} b h / \tau = D (1 + bC)^{p-1} + a^{p-1} bh / \tau$ gives the exact polynomial formula
\[
  s = \frac{D - f}{b} = -D C S_{p-1}(aD) - \frac{a^{p-1} h}{\tau}.
\]
\item Next recover $z = a^q / \kappa + b(s - J)$, then $U = b / \rho$, then $a_0 = (a - r m)/U$ and $V = (z^p t^q - \delta)/U$, and finally $w, y$ from $V, U$ and $b_1 = \zeta - z$, $b_2 = V' - V$.
\end{enumerate}
All forward and backward quotients by $b$ (equivalently by $U$) are exact polynomials by the exact same residue computations modulo $b$ as in Section~\ref{subsec:open-chart} (using $\kappa^i = r \tau^j$ and $\tau^q = \delta \kappa^p$). Since $U$ is regular in both universal coordinate domains, these equations determine unique solutions in both directions and establish a $K$-isomorphism also along $U = 0$.

Finally, evaluate on the zero section $a_0 = b_1 = b_2 = 0$, putting $v = z^p t^q / \delta$ (so $v - 1 = UV / \delta = b V / (\rho \delta)$). There $\zeta = z$, $V' = V$, $v' = v$, $n' = n$, $a = r m$, $a f = v^i$, $f = n v^{i-1} / (r \delta)$, and $a^q / \kappa = z v^j$. Thus $(z - a^q/\kappa)/b = -z(v^j - 1)/b = -(z V / (\rho \delta)) S_j(v)$, which cancels the first term of $J$ and leaves
\[
  s = -\frac{V n}{r \rho \delta^2} S_{i-1}(v).
\]
Consequently, $D = f + sb = \bigl(n/(r\delta)\bigr)\bigl(v^{i-1} - (v - 1) S_{i-1}(v)\bigr) = n / (r \delta)$, and
\[
  C = \frac{v^i - 1}{b} + s r m = \frac{V}{\rho \delta}\bigl(S_i(v) - v S_{i-1}(v)\bigr) = \frac{V}{\rho \delta},
\]
using $m n = \delta v$. Hence $G' = G$. Moreover, the relation $qi - pj = 1$ implies $p(q - j) = q(p - i) + 1$, so $\tau D^p = r^p \delta^i n^p / (r^p \delta^p) = t v^{p-i}$, which yields $h = -t(v^{p-i} - 1)/b = -t C S_{p-i}(v)$. Therefore $\theta = t + V - V = t$, and $h' = -t C S_{p-i}(v) + t C S_{p-i}(v) = 0$.
\end{proof}

For the concrete parameter choice $(p, q, d) = (2, 3, 5)$ with $i = j = 1$ and $r = \rho = 1$, we have $\delta = x^6$, and the section matrix is
\begin{equation}\label{eq:app-small}
  G = \Mat{z t}{U}{V / \delta}{z t^2 / \delta}, \qquad \delta = x^6.
\end{equation}
In this case $S_{i-1} = S_0 = 0$, $S_j = S_1 = 1$, and $S_{p-i} = S_1 = 1$, so the formulas simplify dramatically to $J = \zeta V' / \delta$, $s = -DC - ah / \delta$ in the inverse, and $h' = h + \theta C$. This recovers the three-variable chart of~\cite[\S13]{CT}.

Next we record what conditions on a transformed section suffice to obtain a global three-variable stabilization $B^{[3]} \simeq R^{[3]}$ over $k[x]$. Suppose a $K$-automorphism of $\SL_{2,K} \times_K \A^3_K$ carries the zero section $(G, z, t, 0)$ of Proposition~\ref{prop:app-chart} to a quadruple
\[
  (G_1, \zeta_1, \theta_1, h_1), \qquad G_1 = \Mat{Z}{T}{C}{D},
\]
evaluated over $A$. Expand $-x(ZD - TC)^{p+q-1} = W_* T^q + Y_* Z^p$ by collecting monomials with $T$-exponent at least $q$ versus $Z$-exponent at least $p$, and put
\[
  \sigma_* = \frac{y W_* - w Y_*}{x^2}.
\]

\begin{proposition}\label{prop:app-criterion}
With the notation above, suppose the transformed section satisfies
\begin{gather}
  Z - z,\; T - t \in x R, \qquad x C,\; x D \in R, \qquad x + w T^q + y Z^p \in x^{p+q} R, \label{eq:app-orders}\\
  \sigma_* - h_1 \in K[G_1, \zeta_1, \theta_1] + R. \label{eq:app-rescue}
\end{gather}
Then there exists a $k[x]$-algebra isomorphism $B^{[3]} \simeq R^{[3]}$ that identifies $(W, Y, Z, T)$ with $(w, y, z, t)$ modulo $x R^{[3]}$ on the entire cylinder. When $h_1 = 0$, condition~\eqref{eq:app-rescue} holds automatically.
\end{proposition}

\begin{proof}
Define $W = W_* + x \sigma_* Z^p$ and $Y = Y_* - x \sigma_* T^q$. Substituting $W_* T^q + Y_* Z^p = -x$ directly verifies
\[
  W - w = \frac{W_*}{x}(x + w T^q + y Z^p), \qquad
  Y - y = \frac{Y_*}{x}(x + w T^q + y Z^p).
\]
Because $W_* / x$ and $Y_* / x$ are polynomials in $Z, T, C, D$ of degree at most $p + q - 1$ in $(C, D)$, and $x C, x D \in R$, both $W_* / x$ and $Y_* / x$ have pole order at most $p + q - 1$ in $x$. By~\eqref{eq:app-orders}, both $W - w$ and $Y - y$ lie in $x R$. Shifting $\sigma_*$ by an arbitrary element of $R$ alters $W$ and $Y$ only by elements of $x R$.

By~\eqref{eq:app-rescue}, choose a polynomial $\psi \in K[G_1, \zeta_1, \theta_1]$ such that $(h_1 + \psi) - \sigma_* \in R$. Using $h_1 + \psi$ as the translation parameter in the target chart $(W_*, Y_*)$ (setting $W_{\mathrm{out}} = W_* + x(h_1 + \psi) Z^p$, $Y_{\mathrm{out}} = Y_* - x(h_1 + \psi) T^q$, keeping $\zeta_1, \theta_1$, and taking the lower-row discrepancy $\lambda'$ as the third free coordinate, just as in the proof of Theorem~\ref{thm:fourfold}) defines a $K$-isomorphism from $\SL_{2,K} \times_K \A^3_K$ onto $\Spec B[1/x][\zeta_1, \theta_1, \lambda']$: its inverse recovers $G_1$ from $(W_{\mathrm{out}}, Y_{\mathrm{out}}, Z, T, \lambda')$, recovers $h_1 + \psi$, and subtracts $\psi(G_1, \zeta_1, \theta_1)$ to recover $h_1$ (permissible because $\psi$ does not depend on $h_1$). On the zero section, $(W_{\mathrm{out}}, Y_{\mathrm{out}}, Z, T) \equiv (w, y, z, t) \pmod{x R}$, so~\cite[Corollary~2.5]{Russell} produces the claimed isomorphism $B^{[3]} \simeq R^{[3]}$ over $k[x]$.

Finally, note that $K[G, z, t] = A$ because the off-diagonal entries of $G$ recover $U$ and $V$. Because the given automorphism of $\SL_{2,K} \times_K \A^3_K$ is invertible, its inverse recovers $(G, z, t, 0)$ from $(G_1, \zeta_1, \theta_1, h_1)$, so $K[G_1, \zeta_1, \theta_1, h_1] = A$. When $h_1 = 0$, we therefore have $K[G_1, \zeta_1, \theta_1] = A$, making~\eqref{eq:app-rescue} automatic.
\end{proof}

For the example~\eqref{eq:app-small} with $(p, q, d) = (2, 3, 5)$, the accuracy $Z - z, T - t \in x^5 R$ and $x C, x D \in R$ already implies~\eqref{eq:app-orders}, because $x + w t^3 + y z^2 = -x^5 wy \in x^5 R$. Setting $v_1 = TC$, the identity $(1 + v_1)^2(1 - 2 v_1 + 3 v_1^2) = 1 + 4 v_1^3 + 3 v_1^4$ (with $ZD = 1 + v_1$) yields the explicit particular solution
\[
  W_* = x C^3 (4 + 3 v_1), \qquad
  Y_* = -x D^2 (1 - 2 v_1 + 3 v_1^2),
\]
since $W_* T^3 + Y_* Z^2 = x v_1^3(4 + 3 v_1) - x(1 + v_1)^2(1 - 2 v_1 + 3 v_1^2) = -x$, and both $W_* / x$ and $Y_* / x$ have pole order at most $4$ in $x$, as required.

\subsection{Lifting section moves to the product}\label{subsec:app-steps}

Suppose a section-level step multiplies $G_j$ on the right by $P_j(z, t, H_j)$, where $P_j \in \SL_2(K[z, t, H_j])$ has determinant identically $1$ in three independent variables. If $H_j$ can be expressed as a polynomial over $K$ both in $(G_j, z, t)$ and in $(G_{j+1}, z, t)$, then the move $(G_j, z, t, 0) \mapsto (G_{j+1}, z, t, 0)$ lifts to a $K$-automorphism of $\SL_{2,K} \times_K \A^3_K$: add the first polynomial expression for $H_j$ to the third scalar slot, right-multiply the matrix by $P_j$ evaluated on the three scalars, and subtract the second polynomial expression for $H_j$ from the third scalar slot.

By contrast, even very simple section-level moves can fail to lift. For every integer $N \ge 2$, consider the map on sections
\[
  (G, z, t, 0) \longmapsto \bigl(G E_{12}(U^N),\, z,\, t,\, 0\bigr).
\]
Evaluate on the locus $V = 0$ with fixed nonzero $x, z, t$ over an algebraic closure $\bar{k}$ satisfying $z^p t^q = \delta$ (so $U$ varies freely on $\A^1_{\bar{k}}$). Under $G \mapsto G E_{12}(U^N)$, the matrix entries $r m$, $V/(\rho \delta) = 0$, and $n/(r\delta)$ are unchanged, while the upper-right entry changes by $\rho U \mapsto \rho U + r m U^N$. This map identifies $U = 0$ with every nonzero solution of $U^{N-1} = -\rho / (r m)$, so it is not injective on $\Spec A$ and therefore cannot come from an automorphism of $\SL_{2,K} \times_K \A^3_K$. High divisibility by $U$ is no substitute for recovering the input data.

\section{Changing triples, a partition of unity, and matrix factorizations}\label{app:triples}

Continue assuming that $p, q \ge 2$ are coprime and $qi = pj + 1$. Set $P_0 = z^p t^q - \delta$, so $UV = P_0$ in~\eqref{eq:app-open}. Consider two families of $K$-algebra automorphisms of $A$ that fix $V$:
\begin{itemize}
\item A \emph{$z$-shift} sends $z \mapsto z + \lambda(t) V$, fixes $t$ and $V$, and adds $\bigl(P_0(z + \lambda(t)V, t) - P_0(z, t)\bigr)/V$ to $U$ (where $\lambda \in k[t]$).
\item A \emph{$t$-shift} sends $t \mapsto t + \lambda(z) V$, fixes $z$ and $V$, and adds $\bigl(P_0(z, t + \lambda(z)V) - P_0(z, t)\bigr)/V$ to $U$ (where $\lambda \in k[z]$).
\end{itemize}
Each quotient by $V$ is a polynomial, so these substitutions preserve $UV = P_0$, and negating $\lambda$ gives their inverses. Let $\Gamma \subseteq \operatorname{Aut}_K(A)$ be the group generated by all $z$-shifts and $t$-shifts. For each $\phi \in \Gamma$, put
\[
  U_\phi = \phi(U), \qquad z_\phi = \phi(z), \qquad t_\phi = \phi(t), \qquad B_\phi = K[U_\phi, z_\phi, t_\phi].
\]
Localizing~\eqref{eq:app-open} at $U$ shows that $U, z, t$ are algebraically independent over $K$, and applying $\phi$ shows that $U_\phi, z_\phi, t_\phi$ are algebraically independent over $K$ as well.

\begin{lemma}\label{lem:app-change}
Every automorphism $\phi \in \Gamma$ lifts on the initial section to a $K$-automorphism of $\SL_{2,K} \times_K \A^3_K$ carrying $(G, z, t, 0)$ to $\bigl(\phi(G), z_\phi, t_\phi, 0\bigr)$.
\end{lemma}

\begin{proof}
Write $G = \smallmat{a}{b}{C}{D}$, where $a = r m$, $b = \rho U$, $C = V/(\rho \delta)$, and $D = n/(r \delta)$. Because $\phi$ fixes $V$ and preserves $z, t$ modulo $V$, both $\phi(a) - a$ and $\phi(D) - D$ are divisible by $V$, hence by $C = V/(\rho \delta)$, with quotients $\lambda_1 = (\phi(a) - a)/C$ and $\lambda_2 = (\phi(D) - D)/C$ lying in $K[V, z, t]$. We claim that
\begin{equation}\label{eq:app-LR}
  \phi(G) = E_{12}(\lambda_1)\, G\, E_{12}(\lambda_2).
\end{equation}
Indeed, multiplying out the right-hand side gives diagonal entries $a + \lambda_1 C = \phi(a)$ and $D + \lambda_2 C = \phi(D)$ and lower-left entry $C = \phi(C)$. Because both matrices have determinant $1$ and $C$ is regular in $A$, their upper-right entries must agree as well, proving~\eqref{eq:app-LR}.

On the entire product $\SL_{2,K} \times_K \A^3_K$, substitute $\rho \delta C$ for $V$ and the first two free scalars for $(z, t)$ inside $\lambda_1, \lambda_2$. Replace those two scalars by $(z_\phi, t_\phi)$, replace the matrix $G'$ by $E_{12}(\lambda_1) G' E_{12}(\lambda_2)$, and leave the third scalar unchanged. Since the lower-left entry $C$ is unchanged, applying $\phi^{-1}$ to the first two scalars (using $V = \rho \delta C$) recovers the original scalars, after which multiplying on the left by $E_{12}(-\lambda_1)$ and on the right by $E_{12}(-\lambda_2)$ restores $G'$. Thus this transformation is a $K$-automorphism of $\SL_{2,K} \times_K \A^3_K$ lifting $\phi$ on the zero section.
\end{proof}

For the $(2, 3, 5)$ matrix~\eqref{eq:app-small} (where $V = \delta C$), a $z$-shift $z \mapsto z + \lambda V$ has $(\lambda_1, \lambda_2) = (\delta \lambda t,\, \lambda t^2)$, while a $t$-shift $t \mapsto t + \lambda V$ has $(\lambda_1, \lambda_2) = \bigl(\delta \lambda z,\, z(2\lambda t + \lambda^2 V)\bigr)$.

\subsection{A partition of unity and factorizations into triple subgroups}\label{subsec:app-partition}

For the rest of Section~\ref{app:triples}, assume that $k$ has characteristic zero (and keep $\gcd(p, q) = 1$). Note that the calculations below remain valid with $K$ replaced by an arbitrary field of characteristic zero and $\delta \in K^\times$ in~\eqref{eq:app-open}.

Define two $K$-derivations of $A$ by
\[
  D_z = V \partial_z + \frac{\partial P_0}{\partial z} \partial_U, \qquad
  D_t = V \partial_t + \frac{\partial P_0}{\partial t} \partial_U.
\]
Both derivations annihilate $UV - P_0$ and are locally nilpotent: $D_z$ fixes $V$ and $t$, sends $z \mapsto V$, and sends $U \mapsto p z^{p-1} t^q$ (so $D_z^{p+1}(U) = 0$), and similarly for $D_t$. The $z$-shifts and $t$-shifts generating $\Gamma$ are precisely the exponential flows of $\lambda(t) D_z$ and $\lambda(z) D_t$, as one sees by differentiating with respect to the flow parameter (and sums of monomials in $\lambda$ are achieved by composing consecutive shifts).

\begin{lemma}\label{lem:app-unity}
For every integer $N \ge 0$, define the $K$-submodule $\WW_N = \sum_{\phi \in \Gamma} U_\phi^N B_\phi \subseteq A$. Then
\[
  1 \in \WW_N, \qquad
  V^b K[z, t] \subseteq \WW_N \quad (b > 0), \qquad
  A = K[U, z, t] + \WW_N.
\]
In particular, there exist finitely many $\phi_1, \ldots, \phi_m \in \Gamma$ and $f_l \in B_{\phi_l}$ such that
\begin{equation}\label{eq:app-unity}
  1 = \sum_{l=1}^m U_{\phi_l}^N f_l.
\end{equation}
\end{lemma}

\begin{proof}
By definition, $\WW_N$ is stable under $\Gamma$. We claim that $\WW_N$ is also stable under $t^r D_z$ and $z^r D_t$ for every $r \ge 0$. Indeed, for each $g \in \WW_N$, the exponential flow $\exp(s\, t^r D_z)(g)$ lies in $\WW_N$ for every rational value $s \in \QQ$ and is a polynomial in $s$. Interpolating at sufficiently many distinct rational values of $s$ expresses the linear coefficient $t^r D_z(g)$ as a $\QQ$-linear combination of orbit values in $\WW_N$ (since the Vandermonde determinant is invertible in characteristic zero). The same applies to $z^r D_t$.

We next show by descending induction on $l = N, N - 1, \ldots, 0$ that $\WW_N$ contains every monomial $U^l z^a t^b$ ($a, b \ge 0$) satisfying the nonresonance condition
\begin{equation}\label{eq:app-nonres}
  p(b + 1) \ne q(a + 1).
\end{equation}
For $l = N$, use $\phi = \mathrm{id}$. For the step from $l \ge 1$ to $l - 1$, given $a, b \ge 0$ satisfying~\eqref{eq:app-nonres}, consider the two outputs $D_z(U^l z^{a+1} t^b)$ and $D_t(U^l z^a t^{b+1})$. We claim both lie in $\WW_N$:
\begin{itemize}
\item If $U^l z^{a+1} t^b$ satisfies~\eqref{eq:app-nonres}, then it belongs to $\WW_N$ by the induction hypothesis, so $D_z(U^l z^{a+1} t^b) \in \WW_N$. If it fails~\eqref{eq:app-nonres}, then $p(b + 1) = q(a + 2)$; since $\gcd(p, q) = 1$, this forces $q \mid (b + 1)$ and hence $b \ge 1$ (as $q \ge 2$). Rewrite $D_z(U^l z^{a+1} t^b) = (t D_z)(U^l z^{a+1} t^{b-1})$. Now $U^l z^{a+1} t^{b-1}$ satisfies~\eqref{eq:app-nonres} (since $p b < p(b + 1) = q(a + 2)$), so it lies in $\WW_N$, and stability under $t D_z$ puts the output in $\WW_N$.
\item Symmetrically, if $U^l z^a t^{b+1}$ fails~\eqref{eq:app-nonres}, then $p(b + 2) = q(a + 1)$, so $p \mid (a + 1)$ and $a \ge 1$, and rewriting $D_t(U^l z^a t^{b+1}) = (z D_t)(U^l z^{a-1} t^{b+1})$ places the output in $\WW_N$.
\end{itemize}
Now compute both outputs explicitly using $UV = z^p t^q - \delta$:
\begin{align*}
  D_z(U^l z^{a+1} t^b) &= U^{l-1} z^a t^b \bigl((lp + a + 1) z^p t^q - (a + 1)\delta\bigr), \\
  D_t(U^l z^a t^{b+1}) &= U^{l-1} z^a t^b \bigl((lq + b + 1) z^p t^q - (b + 1)\delta\bigr).
\end{align*}
The $2 \times 2$ coefficient matrix applied to $(z^p t^q, \delta)^{\mathsf T}$ has determinant
\[
  -(lp + a + 1)(b + 1) + (lq + b + 1)(a + 1) = l\bigl(q(a + 1) - p(b + 1)\bigr),
\]
which is a nonzero integer by~\eqref{eq:app-nonres} and $l \ge 1$. Inverting this matrix over $\QQ$ and dividing by $\delta \in K^\times$ recovers $U^{l-1} z^a t^b \in \WW_N$, completing the induction. Setting $l = a = b = 0$ (which satisfies~\eqref{eq:app-nonres} because $p \ne q$) gives $1 \in \WW_N$, yielding~\eqref{eq:app-unity}.

Next, take $b > 0$ and arbitrary $a, c \ge 0$. At least one of the two monomials $z^{a+b} t^c$ and $z^a t^{b+c}$ satisfies~\eqref{eq:app-nonres}: otherwise $p(c + 1) = q(a + b + 1)$ and $p(b + c + 1) = q(a + 1)$, whose difference would give $pb = -qb$, impossible for $b > 0$. Applying $D_z^b$ to the first or $D_t^b$ to the second yields $b!\, V^b z^a t^c \in \WW_N$, so $V^b K[z, t] \subseteq \WW_N$. Finally, using $UV = z^p t^q - \delta$ to eliminate mixed products $UV$ expresses every element of $A$ as a sum of an element of $K[U, z, t]$ and elements of $V^b K[z, t]$ ($b > 0$), giving $A = K[U, z, t] + \WW_N$.
\end{proof}

Now define the two subgroups of $\SL_2(A)$:
\[
  \HH = \langle \SL_2(B_\phi) : \phi \in \Gamma \rangle \subseteq \SL_2(A), \qquad
  \EE_2(A) = \langle E_{12}(a), E_{21}(a) : a \in A \rangle.
\]

\begin{proposition}\label{prop:app-unipotent}
If $N_0 \in \MatOp_2(K[V])$ satisfies $N_0^2 = 0$, then $I + N_0 \in \HH$.
\end{proposition}

\begin{proof}
Choose an integer $N \ge 1$ at least as large as the maximum $V$-degree of the entries of $N_0$, and take a partition of unity $1 = \sum_{l=1}^m U_{\phi_l}^N f_l$ ($f_l \in B_{\phi_l}$) from~\eqref{eq:app-unity}. Because $N_0^2 = 0$, all cross terms vanish in the product
\[
  I + N_0 = \prod_{l=1}^m \bigl(I + U_{\phi_l}^N f_l N_0\bigr).
\]
For every $0 \le a \le N$, the relation $U_{\phi_l} V = z_{\phi_l}^p t_{\phi_l}^q - \delta$ gives $U_{\phi_l}^N V^a = U_{\phi_l}^{N-a}(z_{\phi_l}^p t_{\phi_l}^q - \delta)^a \in B_{\phi_l}$, clearing every $V$-power into $B_{\phi_l}$ without division. Moreover, every square-zero $2 \times 2$ matrix over an integral domain has trace $0$ and determinant $0$, so each factor $I + U_{\phi_l}^N f_l N_0$ has determinant $1$ (and inverse $I - U_{\phi_l}^N f_l N_0$) already inside $\SL_2(B_{\phi_l})$. Hence $I + N_0 \in \HH$.
\end{proof}

\begin{remark}\label{rem:app-factorial}
If one allows arbitrary three-element argument triples rather than triples in $\Gamma$, then every matrix $I + N_0$ with $N_0 \in \MatOp_2(A)$ and $N_0^2 = 0$ admits an explicit three-argument formula. First, $A$ is a unique factorization domain: $U$ is prime because in $A/(U) = K[z^{\pm 1}, t^{\pm 1}]/(z^p t^q - \delta)$, the primitive character $z^p t^q$ extends to a Laurent basis via $qi - pj = 1$, leaving a domain; meanwhile $A[1/U] = K[U^{\pm 1}, z, t]$ is factorial. By the Noetherian descending-order fact from Section~\ref{app:intro}, every nonzero element of $A$ strips cleanly of its maximal power of $U$, so primality of $U$ implies that every irreducible element of $A$ not associated to $U$ remains irreducible (hence prime) in $A[1/U]$ and therefore prime in $A$.

Now if $N_0 \in \MatOp_2(A)$ satisfies $N_0^2 = 0$ and $N_0 \ne 0$, then $N_0$ has rank $1$ over the fraction field of $A$. Dividing a nonzero column by the greatest common divisor of its entries produces a primitive column $(b_0, c_0)^{\mathsf T} \in A^2$. Both columns of $N_0$ are $A$-multiples of $(b_0, c_0)^{\mathsf T}$, and the row of multipliers annihilates $(b_0, c_0)^{\mathsf T}$ by $N_0^2 = 0$. Coprimality of $b_0, c_0$ in the factorial ring $A$ therefore gives
\[
  I + N_0 = I + a_0 \col{b_0}{c_0} (c_0, -b_0)
\]
for some $a_0 \in A$ (which also covers $N_0 = 0$ via $a_0 = 0$). This matrix has determinant identically $1$ in the three independent variables $a_0, b_0, c_0$, although those elements need not form coordinates in a chart.
\end{remark}

\begin{theorem}\label{thm:app-conjugates}
For the matrix $G$ of~\eqref{eq:app-G} and every integer $m_0 \in \ZZ$,
\[
  G^{m_0}\, \EE_2(A)\, G^{-m_0} \subseteq \HH.
\]
The same inclusion holds if $G$ is replaced by another completion of its first row. More generally, every word in $G$, $G^{-1}$, and matrices in $\EE_2(A)$ whose total exponent in $G$ equals zero belongs to $\HH$.
\end{theorem}

\begin{proof}
We proceed by induction on $l = |m_0|$. For $l = 0$, Lemma~\ref{lem:app-unity} gives $A = \WW_0 = \sum_{\phi \in \Gamma} B_\phi$. Because upper elementary parameters add ($E_{12}(u_1 + u_2) = E_{12}(u_1) E_{12}(u_2)$), and similarly for lower elementary matrices, every element of $\EE_2(A)$ factors into matrices in $\SL_2(B_\phi)$, so $\EE_2(A) \subseteq \HH$.

For the induction step from $l - 1$ to $l \ge 1$, treat $S = G$ and $S = G^{-1}$ symmetrically. By~\eqref{eq:app-LR}, for every $\phi \in \Gamma$ we have $\phi(S) = L_1 S R_1$ with $L_1, R_1$ upper elementary over $A$ (for $S = G^{-1}$, reverse and invert~\eqref{eq:app-LR}). Raising to the $l$th power yields
\begin{equation}\label{eq:app-ind}
  \phi(S)^l = L'\, S^l\, R_1, \qquad
  L' = L_1 \prod_{a=1}^{l-1} S^a (R_1 L_1) S^{-a},
\end{equation}
where the product runs in increasing order of $a$. Every factor $S^a (R_1 L_1) S^{-a}$ ($1 \le a \le l - 1$) belongs to $\HH$ by the induction hypothesis, and $L_1 \in \EE_2(A) \subseteq \HH$, so $L' \in \HH$.

By Cayley--Hamilton, because $\tr(G) \in K[z, t]$ and $G^{-1} = \tr(G) I - G$, every integer power $S^l$ has the form $\alpha G + \beta I$ with $\alpha, \beta \in K[z, t]$. Look at the two columns of $S^l$:
\begin{itemize}
\item The second column of $S^l$ lies in $K[U, z, t]^2$. Consequently, for every $u \in K[U, z, t]$, the lower elementary conjugate $S^l E_{21}(u) S^{-l}$ lies in $\SL_2(K[U, z, t]) \subseteq \HH$.
\item The first column $(a_1, c_1)^{\mathsf T}$ of $\phi(S)^l$ has at most a simple pole in $U_\phi$ when expressed in the \emph{image} triple $(U_\phi, z_\phi, t_\phi)$, because its only denominator is $V = (z_\phi^p t_\phi^q - \delta)/U_\phi$ appearing linearly in $\alpha \phi(G) + \beta I$. Hence for every $v \in U_\phi^2 B_\phi$,
\[
  \phi(S)^l E_{12}(v) \phi(S)^{-l} = I + v \col{a_1}{c_1}(-c_1, a_1) \in \SL_2(B_\phi) \subseteq \HH.
\]
In~\eqref{eq:app-ind}, the upper elementary matrix $R_1$ commutes with $E_{12}(v)$, so conjugating back by $L' \in \HH$ places $S^l E_{12}(v) S^{-l}$ in $\HH$ for every $v \in U_\phi^2 B_\phi$, and hence (by additivity of upper elementary parameters) for every $v \in \WW_2$.
\end{itemize}

By Lemma~\ref{lem:app-unity}, both $K[U, z, t]$ and $\WW_2$ contain $1$ and $-1$. Therefore the conjugate of the rotation $E_{12}(1) E_{21}(-1) E_{12}(1) = \smallmat{0}{1}{-1}{0}$ by $S^l$ belongs to $\HH$. Because conjugating by $\smallmat{0}{1}{-1}{0}$ exchanges $E_{12}(u)$ and $E_{21}(-u)$, it follows that $S^l E_{12}(u) S^{-l}$ and $S^l E_{21}(u) S^{-l}$ lie in $\HH$ for every $u$ in both $K[U, z, t]$ and $\WW_2$. Since $A = K[U, z, t] + \WW_2$ by Lemma~\ref{lem:app-unity}, additivity of elementary parameters completes the induction: $S^l \EE_2(A) S^{-l} \subseteq \HH$.

Finally, in a word in $G, G^{-1}$, and elements of $\EE_2(A)$ of total $G$-exponent zero, sweeping every $G^{\pm 1}$ past the elementary matrices to the right rewrites the word as a product of conjugates $G^{m_0} E G^{-m_0}$ ($E \in \EE_2(A)$) with no leftover power of $G$, hence inside $\HH$. Replacing $G$ by another completion of its first row multiplies $G$ on the left by a lower elementary matrix, turning every conjugate into such a zero-exponent word.
\end{proof}

\subsection{Two failures of uniformity in telescoping factorizations}\label{subsec:app-poles}

Given a matrix path $P(s) \in \SL_2(A[s])$, one might hope to factor $P(0)^{-1} P(1)$ into $\HH$ using a partition of unity~\eqref{eq:app-unity} by telescoping $P(s)^{-1} P(s + v) = I + v Q(s, v)$, setting $s$ to the sum of previous terms and $v$ to the current term $U_{\phi_l}^N f_l$. Although $v$ is highly divisible by $U_{\phi_l}$, two simple examples show that the pole orders of $s$ and $Q(s, v)$ in the triple $(U_{\phi_l}, z_{\phi_l}, t_{\phi_l})$ cannot be controlled uniformly:
\begin{enumerate}
\item \textbf{Unbounded pole order across triples.} Compose the shifts $z \mapsto z + Vt$ and $t \mapsto t + Vz$ (with $V$ fixed). On the pair $(z, t)^{\mathsf T}$, this acts by the matrix
\[
  M_V = \Mat{1}{V}{V}{1 + V^2}, \qquad M_V^{-1} = \Mat{1 + V^2}{-V}{-V}{1}.
\]
An immediate induction on $l \ge 1$ (multiplying on the right by $M_V^{-1}$) shows that the $(1, 1)$-entry of $M_V^{-l}$ is monic of degree $2l$ in $V$, while its $(1, 2)$-entry has degree at most $2l - 1$ in $V$. Expressing the original $z$ in the $l$th image triple $(U_l, z_l, t_l)$ via $V = (z_l^p t_l^q - \delta)/U_l$ therefore produces a pole in $U_l$ of exact order $2l$, with leading numerator $z_l(z_l^p t_l^q - \delta)^{2l}$ nonzero modulo $U_l$. Thus the pole order of a fixed element grows without bound across $\Gamma$.
\item \textbf{A telescoping factor failing to be polynomial.} Fix $p = 2$ and take the single shift $z' = z + V$, $t' = t$, giving $U = U' - 2 z' t^q + V t^q$ with $V = \bigl((z')^2 t^q - \delta\bigr)/U'$. For $N \ge 1$, put $s = U^N$ and $v = (U')^N$, and consider the path $P(s) = E_{12}(s^3)$. The increment parameter is
\[
  (s + v)^3 - s^3 = 3 s^2 v + 3 s v^2 + v^3.
\]
The first term $3 U^{2N} (U')^N$ has pole order exactly $N$ in $U'$ (since $U$ has a simple pole in $U'$), while the other two terms are polynomial in $(U', z', t')$. Inserting $s, v, -s, -v$ at the beginning of an arbitrary partition of unity shows that even for an elementary matrix, a naive telescoping factor can fail to lie in $\SL_2(B_\phi)$. (Of course, this example says nothing against the existence of a more carefully chosen partition.)
\end{enumerate}

\section{Normalizing an arbitrary third function}\label{app:normal}

We now drop the assumptions of characteristic zero, coprimality of $p$ and $q$, and $qi = pj + 1$, returning to an arbitrary field $k$ and arbitrary integers $p, q, d \ge 2$, $1 \le i < p$, $1 \le j < q$.

First justify the embedding of the special fibre ring $R_0 = k[y, w, z, t]/(w t^q + y z^p)$ into $k[z, t, s]$. Because $w t^q + y z^p$ is linear in $y$ with coefficient $z^p$ coprime to $w t^q$, the ring $R_0$ is an integral domain. The $k[z, t]$-algebra homomorphism
\[
  R_0 \hookrightarrow k[z, t, s], \qquad w \longmapsto z^p s, \quad y \longmapsto -t^q s
\]
becomes an isomorphism after inverting $z$ (since $s = w / z^p$ and $y = -w t^q / z^p$), so it is injective on the domain $R_0$. Notice that in the image of $R_0$ inside $k[z, t, s]$, the coefficient of $s^1$ belongs to the ideal $(z^p, t^q) \subseteq k[z, t]$ (and more generally the coefficient of $s^m$ belongs to $(z^p, t^q)^m$).

\begin{lemma}\label{lem:app-saturation}
For every $H \in A = R[1/x]$, after an allowed replacement $H \mapsto x^a H + b$ ($a \in \ZZ$, $b \in K[z, t]$) that preserves $S_H = K[H, z, t]$, one can arrange that $H \in R$ and either $H = 0$ or its residue $\bar{H} \in R_0$ is transcendental over $k(z, t)$. With this normalized choice of $H$, the subring $S_0 = k[x, H, z, t] \subseteq R$ is a polynomial ring on the indicated generators (omitting $H$ when $H = 0$), and
\begin{equation}\label{eq:app-intersect}
  S_H \cap x^l R = x^l S_0 \qquad (l \in \ZZ).
\end{equation}
\end{lemma}

\begin{proof}
First multiply $H$ by a power of $x$ to put $H \in R$. If $H \in K[z, t]$, then replace $H$ by $0$ and stop. Otherwise, if $\bar{H} \in R_0 \subseteq k[z, t, s]$ is algebraic over $k(z, t)$, then $\bar{H}$ has degree $0$ in $s$ and hence lies in $k[z, t]$; subtract $\bar{H}$ from $H$ and divide by $x$, preserving $H \in R$.

Why must this descent terminate in finitely many steps when $H \notin K[z, t]$? By~\eqref{eq:app-open}, every element of $A$ admits a unique expansion as a sum of pure positive powers of $U$, pure positive powers of $V$, and a constant term, with coefficients in $K[z, t]$ (uniqueness is checked by inverting $U$ and comparing Laurent powers of $U$).
\begin{itemize}
\item In characteristic zero, the derivation $D = U \partial_y - V \partial_w$ of $R$ annihilates $x, z, t$ and acts on $U$ and $V$ with eigenvalues $x^d$ and $-x^d$, so $\ker(D|_A) = K[z, t]$. Thus $D(H) \ne 0$, and each division of $H - \bar{H}$ by $x$ reduces the finite $x$-adic order of $D(H)$ in $R$ by $1$, forcing termination.
\item In arbitrary characteristic, introduce an indeterminate $v$ and consider the $k[x, z, t]$-algebra homomorphism $\psi_v : R \to R[[v]]$ defined by
\[
  y \longmapsto y + v U, \qquad w \longmapsto w - \frac{v V}{1 + x^d v}.
\]
Direct substitution gives $\psi_v(U) = (1 + x^d v) U$ and $\psi_v(V) = V / (1 + x^d v)$, so $\psi_v$ preserves $UV = z^p t^q - \delta$ (and its $v^1$-coefficient is $D$). Because $H \notin K[z, t]$, its unique $(U, V)$-expansion contains at least one nonzero term $c_a U^a$ or $c_{-a} V^a$ with $a > 0$; since $(1 + x^d v)^{\pm a} \ne 1$ in $K[[v]]$ for every nonzero integer $a$, some positive power $v^m$ has a nonzero coefficient $\psi_v^{(m)}(H) \in R$. Fixing that $m$ throughout the descent, every step $H \mapsto (H - \bar{H})/x$ drops the finite $x$-adic order of $\psi_v^{(m)}(H)$ by $1$, again forcing termination.
\end{itemize}

With $H$ normalized, the residues of the generators of $S_0$ modulo $x$ (namely $z, t$, together with $\bar{H}$ when $H \ne 0$) are algebraically independent over $k$. If there were a nontrivial polynomial relation over $k$ among the generators of $S_0$, then dividing out its lowest power of $x$ and reducing modulo $x$ would contradict this independence. Thus $S_0$ is a polynomial ring, and the reduction map $S_0 / x S_0 \to R_0$ is injective. Consequently, if an element $\sum_{m \ge m_0} x^m f_m \in S_H$ (with $f_m \in k[H, z, t]$) lies in $R$, then every negative power of $x$ must vanish in $S_0 / x S_0$ and hence vanish identically, proving $S_H \cap R = S_0$. Multiplying by $x^l$ yields~\eqref{eq:app-intersect}.
\end{proof}

Before proving Theorem~\ref{thm:app-right} in full generality, let us note two immediate special cases that illustrate the mechanism:
\begin{itemize}
\item If $H = U$ (so $S_H = K[y, z, t]$), then even $Z \in R$ and $Z \equiv z \pmod x$ are impossible. Indeed,~\eqref{eq:app-intersect} puts $Z \in k[x, y, z, t]$. On the other hand, $Z$ is an $S_H$-linear combination of the first row $(rm, \rho U)$ of $G$, and both $rm$ and $\rho U$ vanish identically when $y = t = 0$, forcing $Z|_{y = t = 0} = 0$, contrary to $Z \equiv z \pmod x$.
\item If $H = V$ (so $S_H = K[w, z, t]$) and $c, e \in R$, then $c, e \in k[x, w, z, t]$ by~\eqref{eq:app-intersect}. If also $Z - z, T - t \in x^2 R$, then $\det(\diag(1, x) G P_*) = x$ gives $z e - t c \equiv x \pmod{x^2}$ in $R$, hence in $k[x, w, z, t]$ by~\eqref{eq:app-intersect}, which is impossible at $z = t = 0$.
\end{itemize}

\section{Proof of Theorem~\ref{thm:app-right}: the right-sided obstruction}\label{app:right-proof}

Suppose for contradiction that there exist $H \in A$ and $P_* \in \SL_2(S_H)$ such that $\diag(1, x) G P_* = \smallmat{Z}{T}{c}{e}$ has all four entries in $R$ and satisfies $(\bar{Z}, \bar{T}) = (z, t)$ in $R_0$. Normalize $H$ by Lemma~\ref{lem:app-saturation} so that $S_0 = k[x, H, z, t]$ satisfies~\eqref{eq:app-intersect}.

\subsection{Packing the inverse matrix and the critical relation at order \texorpdfstring{$d$}{d}}\label{subsec:app-pack}

Write the two rows of $\diag(1, x) G P_*$ and the reduction of the top row as
\[
  \zzpair = (Z, T), \qquad
  \ccpair = (c, e), \qquad
  \ppair = (P, Q) = (\bar{Z}, \bar{T}) \in R_0^2 \subseteq k[z, t, s]^2,
\]
and write $\ppair_0 = (P_0, Q_0)$ for the specialization of $\ppair$ at $s = 0$. By~\eqref{eq:app-ideal}, we have $(P, Q) = (z, t)$ in $k[z, t, s]$ and $(P_0, Q_0) = (z, t)$ in $k[z, t]$. In particular, both pairs $(P, Q)$ and $(P_0, Q_0)$ are coprime in their respective polynomial rings, and the linear parts of $P_0, Q_0$ at $(0, 0)$ are linearly independent. Since the only linear term in the defining equation of $R$ at the origin is $x$, the linear parts of $Z, T$ at the origin are linearly independent as well. From the determinant identity
\begin{equation}\label{eq:app-det}
  Z e - T c = x,
\end{equation}
it follows that both $c$ and $e$ vanish at the origin (if either had a nonzero constant term, then $Ze - Tc$ would have a linear term in $z$ or $t$, contradicting~\eqref{eq:app-det}).

Set $u = q - j$ (so $1 \le u < q$ and $n = z^{p-i} t^u$). Write the unit $r \rho \in K^\times$ as
\[
  r \rho = \gamma x^\omega \qquad (\gamma \in k^\times,\; \omega \in \ZZ),
\]
and put $l = \max(d + 1,\, 1 - \omega)$. Inverting $G$ in $\diag(1, x) G P_* = \smallcol{\zzpair}{\ccpair}$ yields $P_* = G^{-1} \diag(1, x^{-1}) \smallcol{\zzpair}{\ccpair}$. Multiplying this identity on the left by $x^l \diag(r, \rho)$ clears all negative powers of $x$ and defines two row vectors $\aaone, \bbone$ by
\begin{equation}\label{eq:app-packed}
  \col{\aaone}{\bbone}
  = x^l \diag(r, \rho) P_*
  = x^{l - d - 1} \col{n \zzpair}{-V \zzpair}
    + \gamma x^{l + \omega - 1} \col{-U \ccpair}{m \ccpair}.
\end{equation}
Because $l - d - 1 \ge 0$ and $l + \omega - 1 \ge 0$, all entries of $\aaone$ and $\bbone$ lie in $R$; because they also lie in $S_H$ (as $P_* \in \SL_2(S_H)$),~\eqref{eq:app-intersect} places all entries of $\aaone$ and $\bbone$ inside the polynomial ring $S_0 = k[x, H, z, t]$. Their determinant is $\det\smallcol{\aaone}{\bbone} = \gamma x^{2l + \omega}$.

Now form the linear combination $V \aaone + n \bbone$. The $\zzpair$-terms cancel identically, while the $\ccpair$-terms simplify via $mn - UV = \delta = x^{d+1}$ to $\gamma x^{l + d + \omega} \ccpair$. Substituting $V = z^p + x^d w$ and $n = z^{p-i} t^u$ gives
\begin{equation}\label{eq:app-packdiff}
  z^{p-i}(z^i \aaone + t^u \bbone) + x^d w \aaone = \gamma x^{l + d + \omega} \ccpair.
\end{equation}
Since $l + \omega \ge 1$, the right-hand side of~\eqref{eq:app-packdiff} is divisible by $x^{d+1}$ in $R$. Moreover, $z$ is regular modulo $x^a$ in $R$ for every $a \ge 1$ (since $z$ is nonzero in the domain $R_0 = R/(x)$, induction on $a$ cancels $x$). Therefore $z^i \aaone + t^u \bbone$ is divisible by $x^d$ in $R$, and hence in $S_0$ by~\eqref{eq:app-intersect}.

Expand $\aaone = \sum_{\nu \ge 0} x^\nu \aaone_\nu$ and $\bbone = \sum_{\nu \ge 0} x^\nu \bbone_\nu$ in powers of $x$ inside the polynomial ring $S_0 = k[x, H, z, t]$, identifying each coefficient $\aaone_\nu, \bbone_\nu \in k[H, z, t]^2$ with its image in $k[\bar{H}, z, t]^2 \subseteq R_0^2$. Reading~\eqref{eq:app-packdiff} modulo $x^d$ and then dividing by $x^d$ and reducing modulo $x$ yields the two critical equations in $R_0^2$:
\begin{equation}\label{eq:app-critical}
  \begin{aligned}
    z^i \aaone_\nu + t^u \bbone_\nu &= 0 && (\nu < d), \\
    z^{p-i}(z^i \aaone_d + t^u \bbone_d) &= -w \aaone_0.
  \end{aligned}
\end{equation}
From the first equation, coprimality of $z^i$ and $t^u$ in $k[\bar{H}, z, t]$ forces $t^u \mid \aaone_\nu$ and $z^i \mid \bbone_\nu$ for all $\nu < d$; in particular, both $\aaone_\nu$ and $\bbone_\nu$ vanish modulo $(z, t^u)$ for every $\nu < d$.

Look back at~\eqref{eq:app-packed}: the dichotomy between the two exponents $l - d - 1$ and $l + \omega - 1$ splits the proof into two exhaustive cases: $\omega \ge 1 - d$ (where the upper term $x^{l-d-1}$ survives at $x = 0$) and $\omega \le -d$ (where the lower term $x^{l+\omega-1}$ survives at $x = 0$).

\subsection{Case 1: The upper row survives reduction (\texorpdfstring{$\omega \ge 1 - d$}{omega >= 1 - d})}\label{subsec:app-high}

Assume $\omega \ge 1 - d$, so $l = d + 1$ and $l + \omega - 1 \ge 1$. Reducing~\eqref{eq:app-packed} modulo $x$ gives $\aaone_0 = n \ppair = z^{p-i} t^u \ppair$. Substituting this into the second equation of~\eqref{eq:app-critical} and cancelling $z^{p-i}$ produces
\begin{equation}\label{eq:app-high-coeff}
  z^i \aaone_d + t^u \bbone_d = -w t^u \ppair.
\end{equation}
Both $n \ppair$ and $-w t^u \ppair$ lie in $k[\bar{H}, z, t]^2$. Picking a nonzero entry of $\ppair$ and taking the ratio of the two expressions shows that $w / z^{p-i} = z^i s$ belongs to the function field $k(z, t, \bar{H})$, so $s \in k(z, t, \bar{H})$.

Consequently $\bar{H} \ne 0$, and $\bar{H}$ must have degree $1$ in $s$: indeed, over an arbitrary field $L_1$, if a polynomial $h(s) \in L_1[s]$ has degree $m_1 \ge 1$, then $1, s, \ldots, s^{m_1 - 1}$ form a basis of $L_1(s)$ over $L_1(h)$ (they span by the relation for $s^{m_1}$, and they are linearly independent by clearing denominators and comparing highest $s$-degrees modulo $m_1$, valid in every characteristic). Thus $s \in k(z, t, \bar{H})$ forces $\deg_s(\bar{H}) = 1$.

After subtracting a polynomial in $k[z, t]$ from $H$, we may write $\bar{H} = h_1(z, t) s$ with $0 \ne h_1 \in (z^p, t^q)$. Inspecting the coefficient of $s^1$ on the right-hand side of~\eqref{eq:app-high-coeff} gives $-z^p t^u \ppair_0$, which must be divisible by $h_1$ in $k[z, t]^2$. Since $P_0, Q_0$ are coprime in $k[z, t]$, we get $h_1 \mid z^p t^u$. Every divisor of a monomial is a scalar multiple of a monomial, and $h_1 \in (z^p, t^q)$ with $u < q$ forces $z^p \mid h_1$. Rescaling $H$ by a nonzero scalar therefore yields
\[
  \bar{H} = w t^a \qquad \text{for some integer } 0 \le a \le u.
\]

\subsubsection{Excluding \texorpdfstring{$a \ge 1$}{a >= 1}}
In the polynomial ring $k[\bar{H}, z, t]$, denote the coefficient of $\bar{H}^r$ by $[r]$. Because $w t^u \ppair = \bar{H} t^{u-a} \ppair$ and positive powers of $s$ in $\ppair$ contribute only to $[r]$ with $r \ge 2$, reading the $[1]$-coefficient of~\eqref{eq:app-high-coeff} gives
\[
  z^i \aaone_d[1] + t^u \bbone_d[1] = -t^{u-a} \ppair_0.
\]
Setting $z = 0$ leaves $t^u \bbone_d[1]|_{z=0} = -t^{u-a} \ppair_0|_{z=0}$. Because $(P_0, Q_0) = (z, t)$, at least one entry of $\ppair_0|_{z=0}$ has a nonzero linear term $t^1$, so $t^u$ must divide $t^{u-a+1}$, forcing $a \le 1$.

Suppose for contradiction that $a = 1$. Then at least one entry of $-t^{u-1} \ppair_0$ has a nonzero $z t^{u-1}$ term (coming from the linear term in $z$ of $\ppair_0$), whereas $t^u \bbone_d[1]$ is divisible by $t^u$; hence $z^i$ must divide $z t^{u-1}$, forcing $i = 1$. With $a = i = 1$, reading the coefficient of $z^0$ and the coefficient of $z^1$ in $z \aaone_d[1] + t^u \bbone_d[1] = -t^{u-1} \ppair_0$ yields, at $z = 0$,
\[
  \bbone_d[1] = -\frac{\ppair_0}{t}, \qquad
  \aaone_d[1] \equiv -t^{u-1} \partial_z \ppair_0 \pmod{t^u}.
\]
Meanwhile, the $[0]$-coefficients of $\aaone_d$ and $\bbone_d$ satisfy $z \aaone_d[0] + t^u \bbone_d[0] = 0$, so both vanish modulo $(z, t^u)$; the same holds for all lower orders $\aaone_\nu, \bbone_\nu$ ($\nu < d$) by~\eqref{eq:app-critical}. Now expand $\det\smallcol{\aaone}{\bbone} = \gamma x^{2l + \omega}$ at $z = 0$ and extract the coefficient of $x^{2d} \bar{H}^2 t^{u-1}$. Because every factor at order $\nu < d$ or at $\bar{H}^0$ is divisible by $t^u$ at $z = 0$, the only product contributing to $x^{2d} \bar{H}^2 t^{u-1}$ is $\det\smallcol{\aaone_d[1]}{\bbone_d[1]}$, whose $t^{u-1}$-coefficient equals the determinant of the linear parts of $(P_0, Q_0)$ at $(0, 0)$ (up to sign). This determinant is nonzero, contradicting the fact that $\gamma x^{2l + \omega}$ is independent of $\bar{H}$. Therefore $a = 0$, and $\bar{H} = w$.

\subsubsection{Contradiction along \texorpdfstring{$t = 0$}{t = 0}}
Since $\bar{H} = w$, the right-hand side of~\eqref{eq:app-high-coeff} puts $w t^u \ppair \in k[w, z, t]^2$. On the other hand, $\ppair \in R_0^2 \subseteq k[w, z, t, 1/z]^2$ (via $y = -w t^q / z^p$). Multiplying by $w t^u$ cannot cancel a negative power of $z$, so $\ppair$ already belongs to $k[w, z, t]^2$. By~\eqref{eq:app-ideal}, $\ppair$ vanishes along $z = t = 0$ identically in $w$, so in the quotient ring $R / (t)$ we may write
\[
  Z = z f(H, z) + x Z_1, \qquad T = z g(H, z) + x T_1
\]
with polynomials $f, g \in k[H, z]$ and elements $Z_1, T_1 \in R / (t)$.

Along $t = 0$, the defining equation of $R$ simplifies to $x + y z^p + w y x^d = 0$, that is, $y V = -x$ (where $V = z^p + x^d w$). Inverting $z$ and $V$ identifies $(R/(t))[1/(zV)]$ with $k[x, w, z, z^{-1}, V^{-1}]$. On this locus, $n = 0$ and $U = x^d y = -x^{d+1}/V$, so the top row of $P_* = G^{-1} \diag(1, x^{-1}) \smallcol{\zzpair}{\ccpair}$ equals $-\rho U(c, e)/x = (\rho x^d / V)(c, e)$. Using~\eqref{eq:app-det} ($Ze - Tc = x$) to replace $z(fe - gc) = x(1 - Z_1 e + T_1 c)$, we obtain
\begin{equation}\label{eq:app-specialize}
  \frac{f \cdot (P_*)_{12} - g \cdot (P_*)_{11}}{\rho x^{d+1}}
  = \frac{f e - g c}{x V}
  = \frac{1 - Z_1 e + T_1 c}{z V}.
\end{equation}
A priori this equality holds after inverting $x$. However, the right-hand side is regular in $k[x, w, z, z^{-1}, V^{-1}]$ before inverting $x$. Look at the left-hand side: because $(P_*)_{11}, (P_*)_{12} \in S_H$, at $t = 0$ it is a Laurent polynomial in $x$ with coefficients in $k[H, z]$. It cannot contain a negative power of $x$: if it did, then clearing its lowest negative power and setting $x = 0$ would force that nonzero polynomial in $k[H, z]$ to vanish at $H = w$, impossible because $w$ and $z$ are algebraically independent over $k$. Consequently, the residue at $x = 0$ of~\eqref{eq:app-specialize} must lie in $k[w, z]$.

Now compute the residue at $x = 0$ of the right-hand side of~\eqref{eq:app-specialize}. At $x = t = 0$, we have $V = z^p$ and $y = -x / V = 0$ inside $k[x, w, z, z^{-1}, V^{-1}]$. Substituting $x = t = y = 0$ into regular polynomial representatives of $Z_1, T_1, c, e$ turns the numerator $1 - Z_1 e + T_1 c$ into a polynomial $N_{\mathrm{res}}(w, z) \in k[w, z]$, so the residue equals $N_{\mathrm{res}}(w, z) / z^{p+1}$. Because $c$ and $e$ vanish at the origin $(x, y, w, z, t) = (0, 0, 0, 0, 0)$, we have $N_{\mathrm{res}}(0, 0) = 1 \ne 0$. Hence $N_{\mathrm{res}}(w, z) / z^{p+1}$ cannot lie in $k[w, z]$, a contradiction. This completes Case~1.

\begin{remark}
When $\bar{H} = w$, an alternative finite-precision argument uses a neat lifting observation: if $b_0 \ge 0$, $N_1 \ge 1$, and $w t^{b_0} \in S_0 + x^{N_1} R$, then already $w \in S_0 + x^{N_1} R$. Indeed, start with $w \equiv H \pmod x$. If $w = W_r + x^r a_r$ with $W_r \in S_0$ and $r < N_1$, then $x^r t^{b_0} a_r \in S_0 + x^{r+1} R$, so saturation~\eqref{eq:app-intersect} gives $t^{b_0} \bar{a}_r \in k[w, z, t]$. Since $\bar{a}_r \in k[w, z, t, 1/z]$, multiplying by $t^{b_0}$ cannot clear a denominator in $z$, forcing $\bar{a}_r \in k[w, z, t]$, which lifts to $S_0$ to increase $r$ by $1$.
\end{remark}

\subsection{Case 2: The lower row survives reduction (\texorpdfstring{$\omega \le -d$}{omega <= -d})}\label{subsec:app-low}

Assume now that $\omega \le -d$, so $l = 1 - \omega \ge d + 1$. Reducing~\eqref{eq:app-det} modulo $x$ gives $P \bar{e} = Q \bar{c}$ in $k[z, t, s]$. Because $P$ and $Q$ are coprime in $k[z, t, s]$, there exists a polynomial $\lambda = \sum_{r \ge 0} \lambda_r(z, t) s^r \in k[z, t, s]$ such that
\[
  (\bar{c}, \bar{e}) = \lambda (P, Q).
\]
Notice carefully that $\lambda$ need not lie in $R_0$.

\subsubsection{Computing the linear coefficient \texorpdfstring{$\lambda_1$}{lambda\_1}}
Because $(P_0, Q_0) = (z, t)$ in $k[z, t]$, choose a $2 \times 2$ matrix $J = (j_{ab})$ over $k[z, t]$ such that $(z, t)^{\mathsf T} = J (P_0, Q_0)^{\mathsf T}$. Comparing linear parts at $(0, 0)$ shows that $\det J(0, 0) \ne 0$. We claim that
\begin{equation}\label{eq:app-socle}
  \lambda_1 \equiv \det J(0, 0)\, z^{p-1} t^{q-1} \pmod{(z^p, t^q)}.
\end{equation}

To prove~\eqref{eq:app-socle}, temporarily replace $\ccpair$ by $\tilde{\ccpair} = (\tilde{c}, \tilde{e}) = \ccpair - \lambda_0(z, t) \zzpair$. This preserves~\eqref{eq:app-det} ($Z \tilde{e} - T \tilde{c} = x$) and simply removes the constant term $\lambda_0$ from $\lambda$, so $\tilde{\ccpair}$ vanishes modulo $I = (w, y) \subseteq R$. Pass to the quotient $R / I^2$: because $x \equiv -w t^q - y z^p \pmod{I^2}$ lies in $I$, eliminating $x$ identifies $R / I^2$ with the free $k[z, t]$-module on $\{1, w, y\}$. Write $\tilde{c} = w A_2 + y B_2$ and $\tilde{e} = w C_2 + y D_2$ in $R / I^2$ (with $A_2, B_2, C_2, D_2 \in k[z, t]$). Reading $Z \tilde{e} - T \tilde{c} = x = -w t^q - y z^p$ modulo $I^2$ (where $Z \equiv P_0$ and $T \equiv Q_0$ modulo $I$) separates the coefficients of $w$ and $y$ into
\[
  P_0 C_2 - Q_0 A_2 = -t^q, \qquad P_0 D_2 - Q_0 B_2 = -z^p.
\]
From $z = j_{11} P_0 + j_{12} Q_0$ and $t = j_{21} P_0 + j_{22} Q_0$, particular solutions are
\[
  (A_2, C_2) = t^{q-1}(j_{22}, -j_{21}), \qquad
  (B_2, D_2) = z^{p-1}(j_{12}, -j_{11}),
\]
and since $P_0, Q_0$ are coprime, every other solution differs from these by $k[z, t]$-multiples of $(P_0, Q_0)$ in each pair. Now reduce to the special fibre $R_0 \hookrightarrow k[z, t, s]$ ($w = z^p s$, $y = -t^q s$) and read the coefficient of $s^1$ in $\tilde{c} \bmod x = (\lambda - \lambda_0) P$: it equals $P_0 \lambda_1 = z^p A_2 - t^q B_2$. Substituting our general solution and applying the identity $z j_{22} - t j_{12} = (\det J) P_0$ gives
\[
  P_0 \lambda_1 = P_0 \bigl(z^{p-1} t^{q-1} \det J + z^p a_3 - t^q b_3\bigr)
\]
for some $a_3, b_3 \in k[z, t]$. Cancelling the nonzero polynomial $P_0$ \emph{before} reducing modulo $(z^p, t^q)$ shows that $\lambda_1 \equiv z^{p-1} t^{q-1} \det J \equiv \det J(0, 0)\, z^{p-1} t^{q-1} \pmod{(z^p, t^q)}$, proving~\eqref{eq:app-socle}.

\subsubsection{Removing \texorpdfstring{$P, Q$}{P, Q} by valuations and reaching a contradiction}
Return to the original row $\ccpair$. Put $\epsilon = 1$ if $\omega = -d$ and $\epsilon = 0$ if $\omega < -d$. Reducing~\eqref{eq:app-packed} modulo $x$ (using $l - d - 1 = -d - \omega$, $l + \omega - 1 = 0$, $U \equiv t^q$, $V \equiv z^p$, $n = z^{p-i} t^u$, and $m = z^i t^j$) yields
\[
  \aaone_0 = t^u L_{\mathrm{red}} \ppair, \qquad
  \bbone_0 = -z^i L_{\mathrm{red}} \ppair, \qquad
  \text{where } L_{\mathrm{red}} = \epsilon z^{p-i} - \gamma t^j \lambda.
\]
Here $L_{\mathrm{red}} \ne 0$, because its $s^1$-coefficient is $-\gamma t^j \lambda_1 \ne 0$ by~\eqref{eq:app-socle}. Both $\aaone_0$ and $\bbone_0$ lie in $k[\bar{H}, z, t]^2$. Since $t^u$ and $z^i$ are coprime in $k[\bar{H}, z, t]$, both entries of $L_{\mathrm{red}} \ppair = (P L_{\mathrm{red}}, Q L_{\mathrm{red}})$ already lie in $k[\bar{H}, z, t]$ (each lies in the fraction field of the factorial ring $k[\bar{H}, z, t]$, and a reduced denominator would divide both $t^u$ and $z^i$). Substituting $\aaone_0 = t^u L_{\mathrm{red}} \ppair$ and $w = z^p s$ into the second equation of~\eqref{eq:app-critical} and cancelling $z^{p-i}$ yields
\begin{equation}\label{eq:app-products}
  z^i \aaone_d + t^u \bbone_d = -z^i t^u s L_{\mathrm{red}} \ppair \in k[\bar{H}, z, t]^2.
\end{equation}
Dividing a nonzero entry of~\eqref{eq:app-products} by the corresponding entry of $L_{\mathrm{red}} \ppair$ places $s$ inside $k(z, t, \bar{H})$. Exactly as in Section~\ref{subsec:app-high}, this forces $\deg_s(\bar{H}) = 1$, so after a translation we write $\bar{H} = h_1(z, t) s$ with $0 \ne h_1 \in (z^p, t^q)$.

We must now extract divisibility information on $L_{\mathrm{red}}$ from membership of $L_{\mathrm{red}} \ppair$ and $z^i t^u s L_{\mathrm{red}} \ppair$ in $k[z, t, h_1 s]^2$, even though $P$ and $Q$ themselves need not lie in $k[z, t, h_1 s]$. For every irreducible polynomial $\pi \in k[z, t]$, define a valuation on nonzero elements $F = \sum_{r \ge 0} f_r(z, t) s^r \in k[z, t, s]$ by
\[
  v_\pi(F) = \min_{f_r \ne 0} \bigl(\ord_\pi(f_r) - r \ord_\pi(h_1)\bigr).
\]
Notice two immediate properties of $v_\pi$:
\begin{enumerate}
\item $v_\pi$ is additive on products: substituting $s = S / h_1$ (with a new variable $S$), factoring out $\pi^{v_\pi(F)}$ from each factor leaves nonzero polynomials in $S$ over the residue field of the discrete valuation ring $k[z, t]_{(\pi)}$, whose product remains nonzero.
\item A nonzero polynomial $F \in k[z, t, s]$ belongs to $k[z, t, h_1 s]$ if and only if $v_\pi(F) \ge 0$ for every irreducible $\pi \in k[z, t]$ (by unique factorization in $k[z, t]$).
\end{enumerate}

For every irreducible $\pi \in k[z, t]$, at least one of $P_0, Q_0$ is not divisible by $\pi$ (since $(P_0, Q_0) = (z, t)$ are coprime), so $\min(v_\pi(P), v_\pi(Q)) \le 0$. Because $P L_{\mathrm{red}}, Q L_{\mathrm{red}}$ and $z^i t^u s P L_{\mathrm{red}}, z^i t^u s Q L_{\mathrm{red}}$ all lie in $k[z, t, h_1 s]$, their $v_\pi$-values are nonnegative; additivity of $v_\pi$ then forces $v_\pi(L_{\mathrm{red}}) \ge 0$ and $v_\pi(z^i t^u s L_{\mathrm{red}}) \ge 0$ for every $\pi$. Consequently, both $L_{\mathrm{red}}$ and $z^i t^u s L_{\mathrm{red}}$ belong to $k[z, t, h_1 s]$. Reading the coefficient of $s^1$ in $L_{\mathrm{red}}$ and the coefficient of $s^2$ in $z^i t^u s L_{\mathrm{red}}$ (recalling $u + j = q$) yields the two divisibilities in $k[z, t]$:
\begin{equation}\label{eq:app-div}
  h_1 \mid t^j \lambda_1, \qquad h_1^2 \mid z^i t^q \lambda_1.
\end{equation}

Factor $h_1 = z^a t^b R_1$ with $a, b \ge 0$ and $\gcd(R_1, zt) = 1$. If $a \ge p$, then the first divisibility of~\eqref{eq:app-div} gives $z^p \mid \lambda_1$; if $b \ge q$, then the second gives $t^{2b - q} \mid \lambda_1$ with $2b - q \ge q$, so $t^q \mid \lambda_1$. Both contradict~\eqref{eq:app-socle}. Therefore $a < p$ and $b < q$. Because $h_1 = z^a t^b R_1 \in (z^p, t^q)$, comparing monomial supports forces $R_1 \in (z^{p-a}, t^{q-b})$.

Now combine the two divisibilities of~\eqref{eq:app-div} prime by prime: the first supplies $z^a \mid \lambda_1$, while the second supplies $t^{\max(0, 2b - q)} R_1^2 \mid \lambda_1$. Putting them together gives
\[
  z^a t^{\max(0, 2b - q)} R_1^2 \mid \lambda_1.
\]
However, $R_1^2 \in (z^{p-a}, t^{q-b})^2 = (z^{2(p-a)},\, z^{p-a} t^{q-b},\, t^{2(q-b)})$. Multiplying this ideal by $z^a t^{\max(0, 2b - q)}$ puts the first two generators inside $(z^p)$, and gives the third generator a $t$-exponent of at least $2(q - b) + \max(0, 2b - q) = \max(2q - 2b, q) \ge q$. Hence $\lambda_1 \in (z^p, t^q)$, contradicting~\eqref{eq:app-socle}. This completes the proof of Theorem~\ref{thm:app-right}.

\subsection{Extensions to formal series and rational coefficients in \texorpdfstring{$k(x)$}{k(x)}}\label{subsec:app-completed}

Two straightforward strengthenings of Theorem~\ref{thm:app-right} deserve brief mention:
\begin{enumerate}
\item \textbf{Formal arguments.} The obstruction persists if $H$ is allowed to lie in $\widehat{R}[1/x]$ and is substituted into a matrix $P_* \in \SL_2(K[h, z, t])$ of determinant identically $1$ in an independent variable $h$, requiring $\diag(1, x) G P_*(H) \in \MatOp_2(\widehat{R})$ and~\eqref{eq:app-ideal} in $\widehat{R} / x \widehat{R} = R_0$. Indeed, approximate $H$ to sufficiently high $x$-adic precision by an element $\widetilde{H} \in A = R[1/x]$ with a fixed bound on its pole order. Because a fixed finite list of polynomials loses only a bounded number of $x$-adic orders, the four entries of $\diag(1, x) G P_*(\widetilde{H})$ differ from those at $H$ by elements of $x \widehat{R}$. By~\cite[Lemma~2.3]{Russell}, they lie in $R$ and have the same residues modulo $x$, contradicting Theorem~\ref{thm:app-right}.
\item \textbf{Rational coefficients in $k(x)$.} If $P_*$ is allowed to have entries in $k(x)[H, z, t]$, then one simply works over the discrete valuation ring $k[x]_{(x)}$ throughout the proof, inverting $x$ only where indicated. The saturation argument of Lemma~\ref{lem:app-saturation} still strips negative powers of $x$, the coefficient comparisons of Sections~\ref{subsec:app-pack}--\ref{subsec:app-low} use only expansions modulo $x^{2d+1}$, and in~\eqref{eq:app-packed} the scalar $\gamma$ becomes a unit of $k[x]_{(x)}$ whose nonzero residue at $x = 0$ replaces $\gamma$ in all reduced equations.
\end{enumerate}

\section{Proof of Theorem~\ref{thm:app-both}: the two-sided obstruction}\label{app:both-proof}

Suppose now that $H \in A$ and $P_*, Q_* \in \SL_2(S_H)$ satisfy the two-sided accuracy condition~\eqref{eq:app-strong} for $E = \diag(1, x) Q_* G P_* = \smallmat{Z}{T}{c}{e}$. After an allowed replacement, assume $H \in R$.

Notice first a geometric consequence of~\eqref{eq:app-strong} along the plane defined by the ideal $\mathfrak{a} = (x, z, t) \subseteq R$. Along $\mathfrak{a} = 0$, the only linear term in the defining equation $x + w t^q + y z^p + w y x^d = 0$ is $x$ (since $p, q, d \ge 2$), so $x \in \mathfrak{a}^2$ (in fact $x(1 + w y x^{d-1}) = -w t^q - y z^p$ puts $x \in (z, t)^2$ locally along $\mathfrak{a} = 0$), and the classes of $z$ and $t$ form a free $k[y, w]$-basis of $\mathfrak{a} / \mathfrak{a}^2$. Reading the determinant identity $Z e - T c = x$ modulo $\mathfrak{a}^2$, where $Z \equiv z$ and $T \equiv t \pmod{x^d R \subseteq \mathfrak{a}^2}$, gives $z e - t c \equiv 0 \pmod{\mathfrak{a}^2}$, and hence
\begin{equation}\label{eq:app-plane}
  c, e \in \mathfrak{a} = (x, z, t).
\end{equation}

\subsection{Case 1: High fibre degree (\texorpdfstring{$\deg_s \bar{H} \ge 3$}{deg\_s H >= 3})}\label{subsec:app-deg3}

Assume $\deg_s(\bar{H}) \ge 3$. In particular, $\bar{H}$ is transcendental over $k(z, t)$, so by the proof of Lemma~\ref{lem:app-saturation} the elements $H, z, t$ are algebraically independent over $K$. Replacing $H$ by a fresh indeterminate $h$ therefore keeps $P_*(h), Q_*(h) \in \SL_2(K[h, z, t])$.

\begin{lemma}\label{lem:app-bilinear}
Assume $H \in R$ and $\deg_s(\bar{H}) \ge 3$. Let
\[
  F(h) = A_0 + B_1 y + C_1 w + D_1 yw, \qquad A_0, B_1, C_1, D_1 \in K[h, z, t].
\]
If $F(H) \in x^l R$ for an integer $l \in \ZZ$, then $F(h) \in x^l R[h]$; moreover, a polynomial representative divisible by $x^l$ can be obtained from $F(h)$ by subtracting a multiple of the defining polynomial $x + w t^q + y z^p + w y x^d$ with coefficient in $K[h, z, t]$.
\end{lemma}

\begin{proof}
Clearing a common power of $x$ reduces the claim to showing that if $A_0, B_1, C_1, D_1 \in k[x, h, z, t]$ and $F(H) \in x R$, then subtracting a $k[x, h, z, t]$-multiple of $x + w t^q + y z^p + w y x^d$ makes all four coefficients divisible by $x$ (which then iterates).

Setting $x = 0$ and substituting $h = \bar{H}$, $w = z^p s$, $y = -t^q s$ into $F(H) \equiv 0 \pmod x$ yields
\[
  \bar{A}_0 + (-t^q \bar{B}_1 + z^p \bar{C}_1) s - z^p t^q \bar{D}_1 s^2 = 0.
\]
Because $\deg_s(\bar{H}) \ge 3$, the degree argument of Section~\ref{subsec:app-high} shows that $1, s, s^2$ are linearly independent over $k(z, t, \bar{H})$. Since $\bar{H}$ is transcendental over $k(z, t)$, all three coefficients vanish identically in $k[h, z, t]$: $\bar{A}_0 = \bar{D}_1 = 0$ and $z^p \bar{C}_1 = t^q \bar{B}_1$. By coprimality of $z^p$ and $t^q$, there exists $\nu \in k[h, z, t]$ such that $(\bar{B}_1, \bar{C}_1) = \nu(z^p, t^q)$. Subtracting $\nu(x + w t^q + y z^p + w y x^d)$ from $F(h)$ preserves the shape $A_0 + B_1 y + C_1 w + D_1 yw$ and makes all four coefficients vanish at $x = 0$. Dividing by $x$ and iterating produces the required representative.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:app-both}, Case~1]
Because the entries of $G$ are affine linear in $y$ and $w$ separately (with $U$ linear in $y$ and $V$ linear in $w$), every entry of $E(h) = \diag(1, x) Q_*(h) G P_*(h)$ has the bilinear form $A_0 + B_1 y + C_1 w + D_1 yw$ over $K[h, z, t]$. Applying Lemma~\ref{lem:app-bilinear} to $Z(h) - z$, $T(h) - t$, $c(h)$, and $e(h)$ produces a corrected matrix $\widetilde{E}(h) \in \MatOp_2(k[x, h, z, t, y, w])$ representing $E(h)$ in $R[h]$, obtained by subtracting multiples of $x + w t^q + y z^p + w y x^d$ with coefficients in $K[h, z, t]$, such that the top row of $\widetilde{E}(h)$ is congruent to $(z, t)$ modulo $x^d$.

In $R[h]$, we still have $\det \widetilde{E}(h) = x$, so the same argument that gave~\eqref{eq:app-plane} shows that the lower row of $\widetilde{E}(h)$ vanishes identically in $h, y, w$ when $x = z = t = 0$.

Now set $z = t = 0$ in the polynomial ring $k[x, h, z, t, y, w]$. Every correction subtracted from $E(h)$ becomes a $K[h]$-multiple of $x + x^d yw$, which has \emph{no} pure $y$-term and \emph{no} pure $w$-term. Therefore the pure linear coefficient matrices $M_y$ (of $y$) and $M_w$ (of $w$) of $\widetilde{E}(h)|_{z=t=0}$ are identical to those of $E(h)|_{z=t=0}$.

Compute the $yw$-coefficient of $\det E(h)|_{z=t=0}$ in two ways. Before correction, each entry of $G$ depends linearly on at most one of $y$ or $w$ (never on $yw$), so $E(h)$ is affine linear in $(y, w)$ with no $yw$-entries, and its determinant in the independent variables $(x, h, z, t, y, w)$ equals
\[
  x \det G = \frac{z^p t^q - UV}{x^d}.
\]
Setting $z = t = 0$ leaves $-UV / x^d = -(x^d y)(x^d w)/x^d = -x^d yw$, whose $yw$-coefficient is $-x^d$, coming entirely from the bilinear cross terms of $M_y$ and $M_w$ in $\det(M_0 + y M_y + w M_w)$. After correction, however, both $M_y$ and $M_w$ have their top rows divisible by $x^d$ (since the top row of $\widetilde{E}(h)$ is $(0, 0) \bmod x^d$ at $z = t = 0$) and their bottom rows divisible by $x$ (since the bottom row vanishes at $x = z = t = 0$). Hence every cross determinant from $M_y$ and $M_w$ is divisible by $x^{d+1}$, contradicting $-x^d$. This proves Case~1.
\end{proof}

\subsection{Derivatives along a weighted blowup}\label{subsec:app-blowup}

To attack Case~2 of Theorem~\ref{thm:app-both}---and to discover wider restrictions on $H$ independent of $\deg_s(\bar{H})$---we pull back to a family of curves along which $x, z, t$ are held fixed while $y$ and $w$ vary.

First consider a weighted blowup with parameter $v$ and Laurent coordinates $a, b$:
\[
  x = v^{pq}, \qquad z = v^q a, \qquad t = v^p b, \qquad M_0 = (d - 1) pq,
\]
and form the coordinate ring
\[
  \mathcal{B} = k[v, a^{\pm 1}, b^{\pm 1}, y, w] / (1 + w b^q + y a^p + v^{M_0} w y).
\]
Direct substitution verifies $x + w t^q + y z^p + w y x^d = v^{pq}(1 + w b^q + y a^p + v^{M_0} w y) = 0$, giving a homomorphism $R \to \mathcal{B}$. Moreover, $\mathcal{B}$ is an integral domain: as a polynomial in $w$, its defining equation has leading coefficient $b^q + v^{M_0} y$ and constant term $1 + y a^p$, which are coprime (evaluating the former at $y = -a^{-p}$ gives $b^q - v^{M_0} a^{-p} \ne 0$). Setting $v = 0$ eliminates $w = -(1 + y a^p)/b^q$, yielding $\mathcal{B}/(v) = k[a^{\pm 1}, b^{\pm 1}, y]$, so $v$ is a regular nonunit in $\mathcal{B}$.

Set $U' = b^q + v^{M_0} y$ and $V' = a^p + v^{M_0} w$, and define the derivation
\[
  \partial = U' \partial_y - V' \partial_w
\]
on $\mathcal{B}$, which kills $1 + w b^q + y a^p + v^{M_0} w y$ and fixes $v, a, b$ (hence $x, z, t$).

\begin{proposition}\label{prop:app-leading}
Under~\eqref{eq:app-strong}, if $H \in R$, then $\partial H \ne 0$ in $\mathcal{B}$. Writing $\partial H = v^N F$ with $N \ge 0$ and $F \in \mathcal{B} \setminus v \mathcal{B}$, the residue of $F$ modulo $v$ must be a scalar Laurent monomial $\gamma a^{i_0} b^{j_0}$ ($\gamma \in k^\times$, $i_0, j_0 \in \ZZ$).
\end{proposition}

\begin{proof}
Because $\partial$ kills $x, z, t$,~\eqref{eq:app-strong} puts the top entries of $\partial E$ inside $x^d \mathcal{B}$, while~\eqref{eq:app-plane} puts the lower entries of $\partial E$ inside $v \mathcal{B}$ (since $\mathfrak{a} = (x, z, t)$ maps into $v \mathcal{B}$ with generators killed by $\partial$). Taking the entrywise derivative first and the determinant afterwards gives $\det(\partial E) \in x^d v \mathcal{B}$.

On the other hand, over $\mathcal{B}[1/v]$ the chain rule puts every entry of $\partial P_*$ and $\partial Q_*$ inside the principal ideal $(\partial H)$, because $\partial$ kills $x, z, t$. Differentiating $E = \diag(1, x) Q_* G P_*$ via the product rule therefore yields $\partial E \equiv \diag(1, x) Q_* (\partial G) P_* \pmod{\partial H}$, and taking determinants gives
\begin{equation}\label{eq:app-chain}
  \det(\partial E) \equiv x \det(\partial G) = x^d U' V' \pmod{\partial H}
\end{equation}
in $\mathcal{B}[1/v]$, because $\partial U = x^d U'$, $\partial V = -x^d V'$, and the diagonal entries of $G$ are killed by $\partial$ (note that we differentiated before reducing modulo $\partial H$, so no stability of the ideal under $\partial$ is needed).

If $\partial H = 0$, then dividing~\eqref{eq:app-chain} by $x^d$ and reducing modulo $v$ would yield $0 \equiv a^p b^q \pmod v$, impossible. Hence $\partial H \ne 0$, and by the Noetherian descending-order fact of Section~\ref{app:intro} we may write $\partial H = v^N F$ with $F \in \mathcal{B} \setminus v \mathcal{B}$. Dividing~\eqref{eq:app-chain} by $x^d$ gives $U' V' - \det(\partial E)/x^d \in F \mathcal{B}[1/v] \cap \mathcal{B}$. Because $\mathcal{B}/(v)$ is a domain in which the residue of $F$ is nonzero, $v A_1 = F B_1$ implies $v \mid B_1$, and cancelling $v$ repeatedly shows $F \mathcal{B}[1/v] \cap \mathcal{B} = F \mathcal{B}$. Reducing modulo $v$ now makes the unit $a^p b^q$ vanish modulo $F \bmod v$ inside $\mathcal{B}/(v) = k[a^{\pm 1}, b^{\pm 1}, y]$. Hence $F \bmod v$ is a unit of $k[a^{\pm 1}, b^{\pm 1}, y]$, which is necessarily a scalar Laurent monomial $\gamma a^{i_0} b^{j_0}$.
\end{proof}

\subsection{Divided differences along curves and Case 2 of Theorem~\ref{thm:app-both}}\label{subsec:app-secant}

In positive characteristic, the derivative test of Proposition~\ref{prop:app-leading} can overlook higher powers: for example, in characteristic $2$ the function $H = z(y + y^2)$ satisfies $\partial H = z U'$, whose leading residue $a b^q$ is a unit. To catch even powers over every field, we replace derivatives by divided differences comparing two points on the same curve.

Fix an integer $r_0 \ge 0$, set $l_0 = M_0 + d r_0 = (d - 1)pq + d r_0$, put $D = k[a^{\pm 1}, b^{\pm 1}]$, and map $R$ into the power series ring $D[y][[v]]$ by the substitutions
\begin{equation}\label{eq:app-weights}
  x = v^{pq + r_0}, \qquad
  z = v^q a, \qquad
  t = v^p b, \qquad
  w = -\frac{v^{r_0} + a^p y}{b^q + v^{l_0} y}.
\end{equation}
Direct substitution checks $x + w t^q + y z^p + w y x^d = 0$, and the denominator $b^q + v^{l_0} y$ is a unit in $D[y][[v]]$. Write the image of $H \in R$ as a power series $\sum_{r \ge 0} v^r F_r(y) \in D[y][[v]]$ (with coefficients $F_r \in D[y]$ depending on $r_0$).

\begin{proposition}\label{prop:app-secant}
Under~\eqref{eq:app-strong}, if $H \in R$, then for every integer $r_0 \ge 0$ at least one coefficient $F_r(y)$ depends nonconstantly on $y$. Moreover, the first nonconstant coefficient $F_r(y)$ is affine linear in $y$, with slope a unit of $D = k[a^{\pm 1}, b^{\pm 1}]$.
\end{proposition}

\begin{proof}
For every Laurent series $f(y) \in D[y]((v))$, define its divided difference in $D[y, \tilde{y}]((v))$ by
\[
  \nabla f = \frac{f(y) - f(\tilde{y})}{y - \tilde{y}},
\]
which is well defined coefficient by coefficient via polynomial division by $y - \tilde{y}$. A direct calculation from~\eqref{eq:app-weights} gives
\[
  \nabla w = \frac{v^{l_0 + r_0} - a^p b^q}{(b^q + v^{l_0} y)(b^q + v^{l_0} \tilde{y})} \in D[y, \tilde{y}][[v]],
\]
whose constant term in $v$ is the unit $-a^p b^{-q} \in D^\times$ (notice $l_0 + r_0 \ge (d - 1)pq \ge 4 > 0$).

Because $x, z, t$ are independent of $y$,~\eqref{eq:app-strong} shows that the top entries of $\nabla E$ lie in $x^d D[y, \tilde{y}][[v]]$, while~\eqref{eq:app-plane} puts the lower entries of $\nabla E$ in $v D[y, \tilde{y}][[v]]$. Therefore $\det(\nabla E)/x^d \in v D[y, \tilde{y}][[v]]$ has zero constant term in $v$.

Meanwhile, every entry of $\nabla P_*$ and $\nabla Q_*$ lies in the ideal $(\nabla H)$ inside $D[y, \tilde{y}]((v))$. Writing the telescoping difference
\[
  Q_*(y) G(y) P_*(y) - Q_*(\tilde{y}) G(\tilde{y}) P_*(\tilde{y})
\]
by changing $Q_*$, then $G$, then $P_*$, and dividing by $y - \tilde{y}$ shows that modulo $(\nabla H)$ only the middle term survives:
\[
  \nabla E \equiv \diag(1, x)\, Q_*(\tilde{y})\, (\nabla G)\, P_*(y) \pmod{\nabla H}.
\]
Taking determinants yields
\[
  \det(\nabla E) \equiv x \det(\nabla G) = -x^d \nabla w \pmod{\nabla H},
\]
using $\nabla U = x^d$, $\nabla V = x^d \nabla w$, and $\nabla(r m) = \nabla(n/(r\delta)) = 0$. Dividing by $x^d$ shows that the ideal $(\nabla H)$ in $D[y, \tilde{y}]((v))$ contains $\nabla w + \det(\nabla E)/x^d$, a power series whose constant term in $v$ is the unit $-a^p b^{-q}$. Consequently, $\nabla H$ itself must be a unit in $D[y, \tilde{y}]((v))$.

In particular, $\nabla H \ne 0$, so at least one $F_r(y)$ is nonconstant. Because $D[y, \tilde{y}]$ is an integral domain, the leading (lowest $v$-degree) coefficient of a unit in $D[y, \tilde{y}]((v))$ must be a unit of $D[y, \tilde{y}]$, hence a unit of $D$. If the first nonconstant coefficient $F_r(y)$ has degree $h_0 \ge 1$ in $y$, then $\nabla F_r$ is the leading coefficient of $\nabla H$ and has degree $h_0 - 1$ in $y$ with the same leading coefficient as $F_r$. Being a unit of $D$ therefore forces $h_0 = 1$ and the slope of $F_r(y)$ to belong to $D^\times$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:app-both}, Case~2]
Apply Proposition~\ref{prop:app-secant} with $r_0 = 0$. Let $H_0(y, w) = H|_{x = z = t = 0} \in k[y, w]$. Setting $v = 0$ in~\eqref{eq:app-weights} gives the $v^0$-coefficient of $H$ as
\[
  F_0(y) = H_0\!\left(y,\; -\frac{1 + a^p y}{b^q}\right).
\]
Suppose $H_0(y, w)$ has positive total degree $h_0 \ge 1$. Because $a^p / b^q$ is transcendental over $k$, the highest homogeneous part of $H_0$ does not vanish at $(1, -a^p / b^q)$, so $F_0(y)$ has degree exactly $h_0$ in $y$. In particular, $F_0(y)$ is already nonconstant, so Proposition~\ref{prop:app-secant} forces $h_0 = 1$. Writing $H_0(y, w) = \lambda_0 + \alpha_0 y + \beta_0 w$ ($\lambda_0, \alpha_0, \beta_0 \in k$), the slope of $F_0(y)$ is $\alpha_0 - \beta_0 a^p b^{-q}$. Since the units of the Laurent polynomial ring $D = k[a^{\pm 1}, b^{\pm 1}]$ are scalar monomials (the largest and smallest exponents of each variable add separately in products, forcing a unit to have zero spread in both variables), this slope belongs to $D^\times$ if and only if $\alpha_0 \beta_0 = 0$. Thus $H_0$ must be affine linear in $y$ alone or in $w$ alone, proving Case~2 over every field $k$.
\end{proof}

\begin{remark}
In characteristic zero, Case~2 for nonconstant $H_0(y, w)$ can also be deduced directly from Proposition~\ref{prop:app-leading}. If both partial derivatives $\partial_y H_0$ and $\partial_w H_0$ are nonzero, then the Euler derivative $D_0 = y \partial_y H_0 + w \partial_w H_0$ is nonzero (multiplying each positive-degree homogeneous component by its degree). Over an algebraic closure $\bar{k}$, choose $(y, w)$ at which $D_0$, $\partial_y H_0$, and $\partial_w H_0$ are all nonzero, and choose $a, b \in \bar{k}^\times$ satisfying $a^p = -\partial_y H_0 / D_0$ and $b^q = -\partial_w H_0 / D_0$. Then $w b^q + y a^p = -1$ holds on the locus $v = 0$ of $\mathcal{B}$, while the residue $b^q \partial_y H_0 - a^p \partial_w H_0$ of $\partial H$ vanishes at that point, contradicting the requirement that it be a unit $\gamma a^{i_0} b^{j_0}$.
\end{remark}

\subsection{Weighted restrictions on the residue \texorpdfstring{$\bar{H}$}{H bar}}\label{subsec:app-weighted}

Taking $r_0$ arbitrarily large in Proposition~\ref{prop:app-secant} extracts sharp restrictions on the full special-fibre expansion $\bar{H} = \sum_{r \ge 0} h_r(z, t) s^r \in R_0 \subseteq k[z, t, s]$ (assuming $h_r \ne 0$ for some $r > 0$).

Assign weights $q$ to $z$ and $p$ to $t$. For each $r \ge 1$ with $h_r \ne 0$, let $w_r$ denote the minimum weight among the monomials of $h_r(z, t)$. Under~\eqref{eq:app-strong}, we claim that
\[
  h_1 \ne 0, \qquad w_1 - pq < w_r - r pq \quad \text{for every } r > 1 \text{ with } h_r \ne 0,
\]
and that $h_1(z, t)$ contains a \emph{unique} monomial of minimal weight $w_1$. To see this, take $r_0$ arbitrarily large in~\eqref{eq:app-weights}. Modulo $v^{r_0}$, we have $x \equiv 0$ and $w \equiv -a^p y / b^q$, corresponding to setting $s = w / z^p = -y / (v^{pq} b^q)$ in $\bar{H}$. Because $h_r \in (z^p, t^q)^r$, we have $w_r \ge r pq$, so no negative powers of $v$ appear: the coefficient of $y^r$ begins at $v$-degree $w_r - r pq$ with the lowest-weight homogeneous part of $h_r(a, b)$ multiplied by $(-b^{-q})^r$. Choosing $r_0$ strictly greater than these finitely many degrees and applying Proposition~\ref{prop:app-secant} forces the smallest $v$-degree among all $r \ge 1$ to occur uniquely at $r = 1$, with a single monomial of weight $w_1$ in $h_1$ (so that its slope in $D$ is a scalar monomial). In particular, the characteristic-$2$ example $H = z(y + y^2)$ from Section~\ref{subsec:app-secant} fails this test immediately, because $z y = -z t^q s$ and $z y^2 = z t^{2q} s^2$ both yield the same minimal $v$-degree $q$.

More generally, the same argument extends to a band of nearby integer weights $(u_0, v_0)$ on $(z, t)$ satisfying $u_0, v_0 \ge 1$ and $|p u_0 - q v_0| < \min(u_0, v_0)$: recomputing $w_r$ with weights $(u_0, v_0)$, the exact same statement holds with $pq$ replaced by $\min(p u_0, q v_0)$. For instance, if $h_0 = p u_0 - q v_0 \ge 0$, take a fresh parameter $\tau_0$, choose $r_0$ arbitrarily large, and substitute
\[
  x = \tau_0^{q v_0 + r_0}, \qquad
  z = \tau_0^{u_0} a, \qquad
  t = \tau_0^{v_0} b, \qquad
  w = -\frac{\tau_0^{r_0} + \tau_0^{h_0} a^p y}{b^q + \tau_0^{d(q v_0 + r_0) - q v_0} y}.
\]
Then the leading term of $\nabla w$ is $-\tau_0^{h_0} a^p b^{-q}$ (of $\tau_0$-order $h_0$), while the $\tau_0$-order of $\det(\nabla E)/x^d$ is at least $\min(u_0, v_0) > h_0$ by~\eqref{eq:app-plane}. Thus $\nabla w + \det(\nabla E)/x^d$ remains a unit in $D[y, \tilde{y}]((\tau_0))$, and the proof of Proposition~\ref{prop:app-secant} carries over verbatim with $s = -y / (\tau_0^{q v_0} b^q)$. When $q v_0 > p u_0$, use $w$ as the independent variable instead of $y$, put $s = w / (\tau_0^{p u_0} a^p)$, and compute $\det(\nabla G)$ via $\nabla y$ in place of $\nabla w$. (No claim is made at the boundary $|p u_0 - q v_0| = \min(u_0, v_0)$.)

Finally, note the genuine boundary of Theorem~\ref{thm:app-both}: a function depending on $y$ alone or $w$ alone need not fail the leading-term test (for instance, $H = y$ gives $\partial H = U'$ with unit residue $b^q$), and the high-accuracy condition~\eqref{eq:app-strong} cannot automatically be imposed on every isomorphism of cylinders.

\clearpage
\pdfbookmark[0]{Notes on this version}{version-notes}
\section*{Notes on this version}

\noindent\textit{Source.}
This preprint is a self-contained exposition of Sections~1--3, Section~5, and Appendix~XIIb of the \href{https://github.com/rualss/nonlinearizable-torus-actions/blob/806fc34333aaaf40219375e74cc44c003ad94978/paper/manuscripts/I/en/main.tex}{29 December 2026 manuscript}. The two-variable stabilization of the Russell cubic and the punctured-line extension criterion from the original Section~4 appear separately in the companion paper~\cite{Russell}.

\medskip\noindent\textit{The Russell cubic.}
We obtained the two-variable stabilization used in Section~1 independently of Sayed Barez and before his preprint~\cite{Barez} appeared on Hexagon on 1~January 2027. The result is recorded in the \href{https://github.com/rualss/nonlinearizable-torus-actions/blob/3ae246db2fa5066becfde5ce362bff37be82ad3c/KorasRussell/Stabilization/Family.lean\#L36-L43}{Lean~4 formalization dated 27~December 2026} and proved in \href{https://github.com/rualss/nonlinearizable-torus-actions/blob/806fc34333aaaf40219375e74cc44c003ad94978/paper/manuscripts/I/en/main.tex\#L236-L525}{Theorem~4.1 of the 29~December 2026 manuscript}. For the cubic, the construction in~\cite[Theorem~A]{Barez} uses three added variables.

\medskip\noindent\textit{Methodology and formalization.}
The author used GPT-6.3-Astra in developing the proofs and has not personally checked them. The author used Gemini~4 to rewrite the exposition. ChatGPT helped separate the two papers, document the chronology, and prepare the submission files.
The Lean~4 project contains formalizations of \href{https://github.com/rualss/nonlinearizable-torus-actions/blob/806fc34333aaaf40219375e74cc44c003ad94978/Torus.lean\#L23-L30}{the complexity-three family}, \href{https://github.com/rualss/nonlinearizable-torus-actions/blob/806fc34333aaaf40219375e74cc44c003ad94978/KorasRussell/Actions/Main.lean\#L93-L106}{the complexity-two family on stabilized threefolds}, and \href{https://github.com/rualss/nonlinearizable-torus-actions/blob/806fc34333aaaf40219375e74cc44c003ad94978/Torus.lean\#L31-L54}{the fourfold cancellation counterexample of Theorem~\ref{thm:triple}}. The separate fourfold construction of Section~\ref{sec:fourfold} is \href{https://github.com/rualss/nonlinearizable-torus-actions/blob/806fc34333aaaf40219375e74cc44c003ad94978/paper/complexity-two/verification.md}{partially formalized}. The \href{https://github.com/rualss/nonlinearizable-torus-actions/tree/806fc34333aaaf40219375e74cc44c003ad94978/verification/reports}{verification reports} are available with the sources.

\begingroup\small
\pdfbookmark[0]{References}{references}

\endgroup

\begin{thebibliography}{9}
\bibitem{KKMLR}
S.~Kaliman, M.~Koras, L.~Makar-Limanov, and P.~Russell,
\href{https://doi.org/10.1090/S1079-6762-97-00025-5}{\emph{$\CC^*$-actions on $\CC^3$ are linearizable}},
Electron. Res. Announc. Amer. Math. Soc. \textbf{3} (1997), 63--71.

\bibitem{LP}
A.~Liendo and C.~Petitjean,
\href{https://doi.org/10.1016/j.jpaa.2025.107911}{\emph{Codimension two torus actions on the affine space}},
J. Pure Appl. Algebra \textbf{229} (2025), no.~5, 107911.
\href{https://arxiv.org/abs/2411.14645}{arXiv:2411.14645}.

\bibitem{Lin}
Mou Lin,
\href{https://hexagonmath.org/2612.06614v2}{\emph{\'Etale Nontrivial $\A^2$-Fibrations over the Affine Plane}},
Hexagon 2612.06614v2, 23 December 2026.

\bibitem{OpenAI}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/An-explicit-failure-of-complex-affine-space-cancellation-September-23-2026/paper.pdf}{\emph{An explicit failure of complex affine-space cancellation}},
preprint, 23 September 2026.

\bibitem{Russell}
A.~Rutkovskii,
\href{https://hexagonmath.org/2701.01392v1}{\emph{Two-variable stabilization of the Russell cubic}},
Hexagon 2701.01392v1, 2 January 2027. For the original proofs see
\href{https://github.com/rualss/nonlinearizable-torus-actions/blob/806fc34333aaaf40219375e74cc44c003ad94978/paper/manuscripts/I/en/main.tex\#L236-L529}{\emph{Nonlinearizable torus actions of complexity two and three}},
29 December 2026,
\href{https://github.com/rualss/nonlinearizable-torus-actions/blob/806fc34333aaaf40219375e74cc44c003ad94978/paper/manuscripts/I/en/main.tex\#L236-L244}{Theorem~4.1},
\href{https://github.com/rualss/nonlinearizable-torus-actions/blob/806fc34333aaaf40219375e74cc44c003ad94978/paper/manuscripts/I/en/main.tex\#L269-L274}{Lemma~4.4},
\href{https://github.com/rualss/nonlinearizable-torus-actions/blob/806fc34333aaaf40219375e74cc44c003ad94978/paper/manuscripts/I/en/main.tex\#L307-L312}{Corollary~4.6},
and \href{https://github.com/rualss/nonlinearizable-torus-actions/blob/806fc34333aaaf40219375e74cc44c003ad94978/paper/manuscripts/I/en/main.tex\#L527-L529}{the conclusion of Section~4}.

\bibitem{IV}
A.~Rutkovskii,
\href{https://github.com/rualss/nonlinearizable-torus-actions/blob/806fc34333aaaf40219375e74cc44c003ad94978/paper/manuscripts/IV/en/main.pdf}{\emph{What a cylinder remembers over a line}},
Affine varieties and torus actions IV, manuscript, 29 December 2026.

\bibitem{CT}
\source{paper/complexity-two/torus.tex}{1}{\emph{Nonlinearizable torus actions of complexity two on affine space}},
earlier manuscript in the project, \S\S13--17, 21--22, 25, 27--38.

\bibitem{Barez}
S.~Barez,
\href{https://hexagonmath.org/2701.00129v1}{\emph{Stable cancellation and the Russell cubic}},
Hexagon 2701.00129v1, 1 January 2027.
\end{thebibliography}
\end{document}